%% file: main.tex
\documentclass[10pt,a4paper,leqno]{amsart}
\usepackage[a4paper,margin=26mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{graphicx,booktabs,array,microtype,enumitem,fancyvrb}

\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[colorlinks=true,linkcolor=MidnightBlue,citecolor=MidnightBlue,urlcolor=MidnightBlue]{hyperref}
\graphicspath{{./}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{question}[theorem]{Question}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\DeclareMathOperator{\Ree}{Re}

\DeclareMathOperator{\eig}{eig}
\DeclareMathOperator{\tr}{tr}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\EE}{\mathbb E}
\newcommand{\cB}{\mathcal B}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cF}{\mathcal F}
\newcommand{\cG}{\mathcal G}
\newcommand{\cH}{\mathcal H}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cL}{\mathcal L}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\fL}{\mathfrak L}
\newcommand{\fs}{\mathfrak s}
\newcommand{\norm}[1]{\lVert#1\rVert}
\newcommand{\ip}[2]{\langle#1,#2\rangle}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\lmin}{\lambda_{\min}}
\newcommand{\lmax}{\lambda_{\max}}
\newcommand{\phii}{\varphi}
\newcommand{\T}{\mathsf T}
\newcommand{\vr}{\varrho}

\setlist[enumerate]{leftmargin=2.2em,itemsep=2pt,topsep=3pt,label=\textup{(\alph*)}}
\title[Randomly permuted coordinate descent and ADMM]{Sharp rates for randomly permuted coordinate descent and ADMM}
\author{Eren Ercan}
\email{eren321@gmail.com}
\date{27 December 2026}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Sharp rates for randomly permuted coordinate descent and ADMM}}
\begin{document}
\begin{abstract}
Coordinate descent and ADMM with random permutations update the blocks of variables one after another and draw a new random order for every sweep. We determine the worst-case rates of both methods for quadratic functions. Let the Hessian be normalised so that its diagonal blocks are identity matrices, and let $\sigma$ be its smallest eigenvalue.

For coordinate descent the supremum of the asymptotic factors for expected objective error per sweep with scalar blocks is
\[
 \frac{1-\sigma}{1+\sigma}
\]
for all $\sigma$ below an absolute constant, over all dimensions. In every dimension random permutations are faster than independent sampling for each of these functions, which proves a conjecture of Kim, Lee and Yun for small $\sigma$. For every $\sigma$ and for blocks of arbitrary sizes the factor is at most $\frac{1-\sigma}{1+\sigma}+15\sigma^3$.

For randomly permuted ADMM on linear systems with blocks of arbitrary sizes, the supremum of the spectral radius of the expected iteration is $\max\{\sqrt{1-\sigma},\,0.9209\ldots\}$. The bound $1-\frac\sigma2$ conjectured by Sun, Luo and Ye therefore holds for all these systems if $\sigma\le0.1581\ldots$, and for every larger $\sigma<1$ it fails for some system. The fixed dual step $(1-s_*)/(1+s_*)$ minimizes the worst spectral radius, reducing the constant term to $\sqrt{s_*}$, where $s_*=0.2984\ldots$. For convex quadratic programs with full row rank and a unique solution the expected iterates converge for all dual step sizes up to $1.0806\ldots$, which is optimal, and the iterates converge almost surely if the positive dual step size is at most $10/43$.

Both theorems rest on a two-sided inequality for the average $E$ of the products $(1-P_{\pi(1)})\cdots(1-P_{\pi(n)})$ of orthogonal projections over all orders. With $F=\sum P_i$ we prove
\[
 -0.2984\ldots<E\le(10+F)(10+11F)^{-1},
\]
and the average $\Gamma$ of the inverses of the triangular parts of the Hessian $\cG$ satisfies $\sigma\cG^{-1}\le\Gamma<1.2984\ldots\,\cG^{-1}$ with optimal constants on both sides.
\end{abstract}
\maketitle
\tableofcontents
\clearpage
\begin{table}[!ht]
\centering\small
\renewcommand{\arraystretch}{1.42}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.30\textwidth}>{\raggedright\arraybackslash}p{0.47\textwidth}l@{}}
\toprule
Input & Conclusion & Statement\\
\midrule
coordinate descent, blocks of size at most $r$, $\sigma\le\sigma_r$ & worst-case rate $\frac{1-\sigma}{1+\sigma}$ & \hyperref[thm:cd]{Theorem \ref*{thm:cd}(a)}\\
coordinate descent, any blocks & rate at most $\frac{1-\sigma}{1+\sigma}+15\sigma^3$, and at most $\frac{1-\sigma}{1+\sigma}$ if $\sigma(1+\lmax(\cG))\le\frac{10}{11}$ & \hyperref[thm:cd]{Theorem \ref*{thm:cd}(b), (c)}\\
coordinate descent, any number of variables, $\sigma\le\sigma_0$ & random permutations are faster than independent sampling & \hyperref[cor:ind]{Corollary \ref*{cor:ind}}\\
ADMM, linear systems, $\gamma=1$ & supremum of $\rho(M)$ is $\max\{\sqrt{1-\sigma},\,0.9209\ldots\}$ & \hyperref[thm:rate]{Theorem \ref*{thm:rate}}\\
linear systems, best fixed dual step & $\inf_\gamma\sup_A\rho(M_\gamma)=\max\{\sqrt{1-\sigma},\sqrt{s_*}\}$ & \hyperref[best]{Theorem \ref*{best}}\\
quadratic programs, any blocks & expected convergence for every program if and only if the dual step size is at most $1.0806\ldots$ & \hyperref[thm:qp]{Theorem \ref*{thm:qp}(a)}\\
quadratic programs, any blocks & $\rho(M)\le\max\bigl\{\sqrt{1-\sigma},\,0.9209\ldots,\,\frac1{1+\chi}\bigr\}$ & \hyperref[thm:qp]{Theorem \ref*{thm:qp}(b)}\\
quadratic programs, $0<\gamma\le10/43$ & almost sure and mean square convergence with a geometric bound & \hyperref[thm:as]{Theorem \ref*{thm:as}}\\
average inverse $\Gamma$ of the triangular parts of $\cG$ & $\sigma\cG^{-1}\le\Gamma<1.2984\ldots\,\cG^{-1}$, both constants optimal & \hyperref[thm:spec]{Theorem \ref*{thm:spec}}\\
projections $P_i$ of any ranks, $F=\sum P_i$ & $-0.2984\ldots<E\le(10+F)(10+11F)^{-1}$ & \hyperref[thm:proj]{Theorem \ref*{thm:proj}}\\
the same, with relaxation $0<T<1$ & the average of $\prod(1-TP_{\pi(i)})$ is at most $1-TF\bigl(1+\frac T{1-T}F\bigr)^{-1}$ & \hyperref[thm:proj]{Theorem \ref*{thm:proj}(c)}\\
six planes in $\C^3$ & $\norm E>\norm{(1-F/6)^6}$ & \hyperref[prop:octa]{Proposition \ref*{prop:octa}}\\
\bottomrule
\end{tabular}
\caption{Main results. The Hessian $\cG$ has identity matrices as diagonal blocks and $\sigma=\lmin(\cG)$. For linear systems $Ax=b$ it is $\cG=A^\T A$, for quadratic programs $\cG=H+A^\T A$. Further $\chi=\lmin(A\cG^{-1}A^\T)$, $M$ is the matrix of one expected iteration of ADMM with dual step size $1$, and $E$ is the average of $(1-P_{\pi(1)})\cdots(1-P_{\pi(n)})$ over all orders $\pi$.}\label{tab:results}
\end{table}
\section{Introduction}\label{sec:intro}

\subsection{Coordinate descent}\label{sec:introcd}

Let $\cG$ be a real symmetric positive definite matrix that is divided into $n\times n$ blocks and whose diagonal blocks are identity matrices, possibly of different sizes. For blocks of size one this means $\cG_{ii}=1$. Consider
\[
 f(x)=\tfrac12\ip x{\cG x}-\ip bx,\qquad f_*=\min f,\qquad\sigma=\lmin(\cG)\in(0,1].
\]
Minimising $f$ over the block $x_i$ replaces $x_i$ by $x_i-(\cG x-b)_i$. Every positive definite quadratic function takes this form after a linear change of the variables inside the blocks, and this change does not affect the method. One sweep of randomly permuted coordinate descent minimises over the blocks $\pi(1),\pi(2),\dots,\pi(n)$ in this order, where $\pi$ is a uniformly random permutation that is independent of the previous sweeps. Let $x_k$ be the point after $k$ sweeps. The rate of the method for $\cG$ is
\[
 R(\cG)=\sup_{x_0}\limsup_{k\to\infty}\bigl(\EE f(x_k)-f_*\bigr)^{1/k}.
\]

\begin{theorem}\label{thm:cd}
Let $\cG$ be positive definite with identity diagonal blocks, $\sigma=\lmin(\cG)$ and $N$ the number of variables.
\begin{enumerate}
\item For every $r$ there are constants $\sigma_r,c_r>0$ such that $\displaystyle R(\cG)\le\frac{1-\sigma}{1+\sigma}-\frac{c_r\sigma}n$ if $\sigma\le\sigma_r$ and every block has size at most $r$.
\item If $\sigma\bigl(1+\lmax(\cG)\bigr)\le\frac{10}{11}$, then $\displaystyle R(\cG)\le\frac{1-\sigma}{1+\sigma}$ for blocks of arbitrary sizes.
\item For blocks of arbitrary sizes, $\displaystyle R(\cG)\le\min\Bigl\{\frac{1-\sigma}{1+\sigma}+15\sigma^3,\ 1-\frac{10\sigma}{5+16\sigma}\Bigr\}$.
\item For $0<\sigma<1$ the matrices $\cG=\sigma+(1-\sigma)J_n$, where all entries of $J_n$ are $1$, satisfy $\displaystyle\liminf_{n\to\infty}R(\cG)\ge\frac{1-\sigma}{1+\sigma}$.
\end{enumerate}
In all cases $\EE f(x_k)-f_*\le\sqrt N\,R(\cG)^k\,\bigl(f(x_0)-f_*\bigr)$ for every $x_0$ and $k\ge0$.
\end{theorem}

So for blocks of size one the supremum of $R(\cG)$ over all dimensions and all matrices with $\lmin(\cG)=\sigma$ equals $\frac{1-\sigma}{1+\sigma}$ if $\sigma\le\sigma_1$. For blocks of arbitrary sizes and every $\sigma$ it is $1-2\sigma+2\sigma^2+O(\sigma^3)$. Figure~\ref{fig:rates} shows the rates of random matrices together with this curve.

Li and Sun \cite{LiSun} proved the bound $1-\min\{\sigma,\frac12\}$ for all strongly convex functions with coordinatewise Lipschitz gradient. Lee and Wright \cite{LeeWright,WrightLee} computed the rate of the matrices $\sigma+(1-\sigma)J_n$ and of related families, and Kim, Lee and Yun \cite{KLY} treated matrices with permutation-invariant structure. They conjectured \cite[Conjecture 4.1]{KLY} for blocks of size one that
\begin{equation}\label{eq:KLY}
 R(\cG)\le\max\Bigl\{\Bigl(1-\frac1n\Bigr)^n,\ \Bigl(1-\frac\sigma n\Bigr)^{2n}\Bigr\}.
\end{equation}
The right-hand side is a lower bound for the rate $R_{\mathrm{ind}}(\cG)$ of coordinate descent with $n$ independent and uniformly distributed coordinates per sweep \cite[Theorem 3.1]{KLY}.

\begin{corollary}\label{cor:ind}
There is an absolute constant $\sigma_0>0$ such that for every $n$ and every positive definite $n\times n$ matrix $\cG$ with diagonal entries $1$ and $\sigma=\lmin(\cG)\le\sigma_0$
\[
 R(\cG)<\Bigl(1-\frac\sigma n\Bigr)^{2n}\le R_{\mathrm{ind}}(\cG).
\]
In particular \eqref{eq:KLY} holds, and random permutations are faster than independent sampling. The same is true for every $\sigma<1$ if $n\ge\frac2\sigma$ and $\sigma(1+\lmax(\cG))\le\frac{10}{11}$.
\end{corollary}

\begin{proof}
The second inequality follows from Jensen's inequality, because the expected error is multiplied by $1-\cG/n$ in every step of independent sampling. For the first one we compare the third-order Taylor polynomials. Let $\sigma\le\frac12$ and $n\ge2$. The remainder for $(1-x)^{2n}$ is nonnegative, so
\[
 \Bigl(1-\frac\sigma n\Bigr)^{2n}\ge1-2\sigma+\Bigl(2-\frac1n\Bigr)\sigma^2-\frac43\sigma^3,\qquad\frac{1-\sigma}{1+\sigma}=1-2\sigma+2\sigma^2-\frac{2\sigma^3}{1+\sigma}\le\Bigl(1-\frac\sigma n\Bigr)^{2n}+\frac{\sigma^2}n.
\]
By Theorem~\ref{thm:cd}(a) with $r=1$ we have $R(\cG)<(1-\frac\sigma n)^{2n}$ if $\sigma\le\sigma_1$ and $\sigma<c_1$.

For the last statement we use Theorem~\ref{thm:cd}(b) and compare the series
\[
 \log\frac{1+\sigma}{1-\sigma}=2\sum_{k\ge1}\frac{\sigma^{2k-1}}{2k-1},\qquad-2n\log\Bigl(1-\frac\sigma n\Bigr)=2\sum_{k\ge1}\frac{\sigma^k}{k\,n^{k-1}}\le2\sum_{k\ge1}\frac{\sigma^{2k-1}}{k\,2^{k-1}}.
\]
The terms with $k=1$ are equal, and $k2^{k-1}\ge2k-1$ with strict inequality for $k\ge2$.
\end{proof}

The range of $\sigma$ in Theorem~\ref{thm:cd}(a) has to be restricted. The correction $\frac{c_r\sigma}n$ has the correct order, since the matrices in (d) satisfy $R(\cG)=\frac{1-\sigma}{1+\sigma}-\frac{2\sigma}n(1+O(\sigma))+O(n^{-2})$. For $\sigma>\frac1{\sqrt2}$ their rates are larger than $\frac{1-\sigma}{1+\sigma}$ for large finite $n$, see Section~\ref{sec:cdlower}. The theorem also needs that $\cG$ is positive definite. For singular positive semidefinite matrices with smallest positive eigenvalue $\sigma$ the rate can be arbitrarily close to $e^{-2\sigma}$, which is larger.

\begin{figure}[t]
\centering
\input{fig_worst.tex}
\caption{Left, the rate per sweep of coordinate descent. The points belong to random matrices with $n\le6$. The thin curves are the matrices $\sigma+(1-\sigma)J_n$ with $n=2,3,6,20$, whose rates tend to the dark curve $\frac{1-\sigma}{1+\sigma}$ as $n\to\infty$. The orange curve is the limit of the lower bound $(1-\frac\sigma n)^{2n}$ for independent sampling. Right, spectral radius of the expected iteration of ADMM for linear systems. The dark curve is the supremum $\max\{\sqrt{1-\sigma},\rho_*\}$ of Theorem~\ref{thm:rate}, the dashed line is the conjectured bound \eqref{eq:conj}, and they cross at $\sigma=0.1581\ldots$. The points belong to random matrices with $n\le7$.}\label{fig:rates}
\end{figure}

\subsection{The average inverse}

For a permutation $\pi$ let $L_\pi$ be the block triangular part of $\cG$ in the order $\pi$. It consists of the blocks $\cG_{ij}$ for which $j=i$ or $j$ comes before $i$. Let
\[
 \Gamma=\frac1{n!}\sum_\pi L_\pi^{-1}.
\]
One sweep of coordinate descent maps the error $x-x_*$ to $(1-L_\pi^{-1}\cG)(x-x_*)$. Let $\mu_*=1.7932\ldots$ be the positive solution of $e^\mu=1+\mu+\mu^2$, and let
\begin{equation}\label{eq:const}
\begin{gathered}
 s_*=\frac{\mu_*}{1+\mu_*+\mu_*^2}=0.2984\ldots,\\
 \rho_*=s_*+\sqrt{s_*+s_*^2}=0.9209\ldots,\qquad\gamma_*=2\,\frac{1-s_*}{1+s_*}=1.0806\ldots.
\end{gathered}
\end{equation}

\begin{theorem}\label{thm:spec}
For all $n$, all block sizes and all positive definite $\cG$ with identity diagonal blocks,
\[
 \sigma\,\cG^{-1}\le\Gamma<(1+s_*)\,\cG^{-1}.
\]
In particular the eigenvalues of $\Gamma\cG$ lie in $[\sigma,1+s_*)$. For every $\sigma\in(0,1)$ the constants $\sigma$ and $1+s_*$ are optimal, already for blocks of size one.
\end{theorem}

The matrix $\Gamma$ is the average of the block Gauss--Seidel preconditioners of $\cG$ over all orders. Theorem~\ref{thm:spec} says that the smallest eigenvalue of the preconditioned matrix is never smaller than that of $\cG$, and that its largest eigenvalue is bounded by an absolute constant, whereas the largest eigenvalue of $\cG$ can be as large as $n$.

\subsection{ADMM for linear systems}\label{sec:introadmm}

Let $H$ be symmetric and positive semidefinite, let $A\in\R^{m\times N}$ have rank $m$, and consider the quadratic program
\begin{equation}\label{eq:qp}
 \text{minimise}\quad\tfrac12\,x^\T Hx-c^\T x\quad\text{subject to}\quad Ax=b.
\end{equation}
We assume that its solution is unique, that is, $\cG=H+A^\T A$ is positive definite. A linear system $Ax=b$ with a nonsingular matrix $A$ is the case $H=0$, $c=0$, $m=N$. The variables are divided into blocks $x=(x_1,\dots,x_n)$ of arbitrary sizes. Randomly permuted ADMM keeps $x$ and a multiplier $\lambda\in\R^m$. One iteration draws a uniformly random permutation $\pi$, independently of the past, minimises the augmented Lagrangian
\[
 \tfrac12\,x^\T Hx-c^\T x-\lambda^\T(Ax-b)+\tfrac12\abs{Ax-b}^2
\]
over $x_{\pi(1)}$, then over $x_{\pi(2)}$, and so on up to $x_{\pi(n)}$, and finally replaces $\lambda$ by $\lambda-\gamma(Ax-b)$. The number $\gamma>0$ is the dual step size, and the original method has $\gamma=1$. A penalty parameter in front of $\abs{Ax-b}^2$ can be removed by scaling $A$, $b$ and $\lambda$. After a linear change of the variables inside the blocks, which does not change $Ax$ and $\lambda$ during the iteration, the diagonal blocks of $\cG$ are identity matrices. We assume this throughout. Let
\begin{equation}\label{eq:sigma}
 \sigma=\lmin(\cG)\in(0,1],\qquad\chi=\lmin(A\cG^{-1}A^\T)\in(0,1].
\end{equation}
For linear systems $\cG=A^\T A$ and $\chi=1$. Let $M_\gamma$ be the matrix that maps the error of $(x,\lambda)$ to the expected error after one iteration, and let $M=M_1$. We write $\rho$ for the spectral radius.

With a fixed order of the blocks the method can diverge for $n=3$, as Chen, He, Ye and Yuan \cite{CHYY} showed. Sun, Luo and Ye \cite{SLY} introduced the random order and proved $\rho(M)<1$ for all linear systems. Chen, Li, Liu and Ye \cite{CLLY} extended this to quadratic programs. For linear systems with $n$ blocks Sun, Luo and Ye deduced $\rho(M)\le1-\frac\sigma{2n}$ and conjectured \cite[Section 4.5]{SLY} that the factor $n$ is not needed, that is,
\begin{equation}\label{eq:conj}
 \rho(M)\le1-\frac\sigma2.
\end{equation}

\begin{theorem}\label{thm:rate}
For linear systems with blocks of arbitrary sizes and the dual step size $\gamma=1$,
\[
 \rho(M)\le\max\bigl\{\sqrt{1-\sigma},\ \rho_*\bigr\}.
\]
For every $0<\sigma<1$ the right-hand side is the supremum of $\rho(M)$ over all matrices $A$ with $\lmin(A^\T A)=\sigma$, of all sizes, even if all blocks are single columns.
\end{theorem}

\begin{corollary}\label{cor:conj}
If $\sigma\le2(1-\rho_*)=0.1581\ldots$, then \eqref{eq:conj} holds for all linear systems and all blocks. For every $\sigma$ with $2(1-\rho_*)<\sigma<1$ there is a matrix $A$ with single columns as blocks and $\lmin(A^\T A)=\sigma$ for which \eqref{eq:conj} fails.
\end{corollary}

Indeed $\sqrt{1-\sigma}\le1-\frac\sigma2$ for all $\sigma$, and $\rho_*\le1-\frac\sigma2$ if and only if $\sigma\le2(1-\rho_*)$. A small example for the last statement is $n=4$ with $A^\T A=\frac7{10}+\frac3{10}J_4$. Here $\rho(M)=0.6976\ldots$ and $1-\frac\sigma2=0.65$.

For linear systems write $r$ for the residual and $\ell$ for the multiplier error. Use the norm
\[
 \|(r,\ell)\|_B^2=|r|^2+\ip\ell{B\ell},\qquad B=A\Gamma A^\T.
\]
It weights a multiplier direction according to the change in the residual that it produces in one expected step.

\begin{theorem}[Optimal fixed dual step]\label{best}
For every $0<\sigma<1$, over all the linear systems of Theorem~\ref{thm:rate},
\[
 \inf_{\gamma>0}\sup_A\rho(M_\gamma)=\max\{\sqrt{1-\sigma},\sqrt{s_*}\}.
\]
The single step size $\gamma=\gamma_*/2$ attains this minimum for every $\sigma$. Let $R$ denote the stated maximum at this step, or the maximum in Theorem~\ref{thm:rate} at $\gamma=1$. In both cases
\[
 \|(\EE r_k,\EE\ell_k)\|_B\le20R^k\|(r_0,\ell_0)\|_B.
\]
\end{theorem}

Since $R\le1-\min\{\sigma/2,1-\rho_*\}$, relative accuracy $\epsilon$ for the mean in this norm costs $O(N^2\sigma^{-1}\log(20/\epsilon))$ arithmetic operations for a dense normalized system. This gives the order sought by Sun, Luo and Ye~\cite[Section~3.2]{SLY}. The norm is used only in the estimate. For the ordinary Euclidean norm of the residual and multiplier together the prefactor is at most $20\sqrt{(1+s_*)/\sigma}$ by Theorem~\ref{thm:spec}.

\subsection{Quadratic programs and the dual step size}

\begin{theorem}\label{thm:qp}
Consider quadratic programs \eqref{eq:qp} with blocks of arbitrary sizes.
\begin{enumerate}
\item If $0<\gamma\le\gamma_*$, then $\rho(M_\gamma)<1$ for every quadratic program. For every $\gamma>\gamma_*$ there is a linear system with $\rho(M_\gamma)>1$.
\item For $\gamma=1$, $\ \rho(M)\le\max\Bigl\{\sqrt{1-\sigma},\ \rho_*,\ \dfrac1{1+\chi}\Bigr\}$.
\item For $\gamma=\frac12\gamma_*=0.5403\ldots$, $\ \rho(M_\gamma)\le\max\Bigl\{\sqrt{1-\sigma},\ \dfrac1{1+\gamma\chi}\Bigr\}$.
\end{enumerate}
\end{theorem}

If the minimisation over $x$ is complete, as in the method of multipliers, then the error of $\lambda$ is multiplied by $1-\gamma A\cG^{-1}A^\T$, whose largest eigenvalue is $1-\gamma\chi$. The last terms in (b) and (c) therefore have the correct order for small $\chi$.

For two blocks in a fixed order and general convex objectives, ADMM converges for all $\gamma<\frac{1+\sqrt5}2$ by a theorem of Fortin and Glowinski \cite{FG}. Tao and Yuan \cite{TY} study the range $\gamma<2$ for quadratic objectives, and Liu, Dai and Wen \cite{LDW} locate the limit for general convex objectives near $1.8868$. The number $\gamma_*$ is the corresponding limit for the expected iterates of quadratic programs with any number of blocks in random order.

Convergence of the expected iterates does not imply that the iterates converge. For the error $(x,\lambda)$ of the iterates let
\begin{equation}\label{eq:V}
 V(x,\lambda)=\gamma\ip x{\Gamma^{-1}x}+\ip x{Hx}+\abs{\lambda-(1-\gamma)Ax}^2.
\end{equation}
This form is positive definite.

\begin{theorem}\label{thm:as}
Let $0<\gamma\le\frac15$. For every quadratic program \eqref{eq:qp} and all blocks, the errors $(x_k,\lambda_k)$ of randomly permuted ADMM satisfy
\[
 \EE\bigl[V(x_{k+1},\lambda_{k+1})\,\big|\,x_k,\lambda_k\bigr]\le\Bigl(1-\min\Bigl\{\frac1{58},\frac{5\gamma}{16}\Bigr\}\,\sigma\chi\Bigr)\,V(x_k,\lambda_k)\qquad(k\ge0).
\]
In particular they converge to zero almost surely and in mean square, for every starting point. More generally the same conclusions hold if
\[
 0<\gamma<\frac{10}{43-11\sigma},
\]
with contraction factor $1-\sigma\chi\min\{\gamma/4,(1-(4.3-1.1\sigma)\gamma)/8\}$. This includes the common step $10/43$.
\end{theorem}

For more than two blocks and a fixed order, Hong and Luo \cite{HL} proved convergence for dual step sizes that are small enough depending on the problem. The step $10/43$ works for all the programs considered here, independently of $n$. Mihi\'c, Zhu and Ye \cite{MZY} gave a condition on the second moments of the iteration that implies almost sure convergence.

\subsection{Products of projections in random order}

Let $P_1,\dots,P_n$ be orthogonal projections of arbitrary ranks on a finite-dimensional real or complex Hilbert space $\cH$, and let
\begin{equation}\label{eq:E}
 S_\pi=(1-P_{\pi(n)})\cdots(1-P_{\pi(2)})(1-P_{\pi(1)}),\qquad E=\frac1{n!}\sum_\pi S_\pi,\qquad F=\sum_{i=1}^nP_i.
\end{equation}
Reversing the order replaces $S_\pi$ by $S_\pi^*$, so $E=E^*$. For $\mu>-1$ put $D_\mu=1+\mu+\mu^2-e^\mu$ and
\begin{equation}\label{eq:NM}
 N_\mu=\frac{(e^{\mu/2}-e^{-\mu/2})^2}{D_\mu},\qquad M_\mu=\frac{e^\mu-1-\mu}{D_\mu}\qquad(\mu\ne0),\qquad N_0=2,\quad M_0=1.
\end{equation}

\begin{theorem}\label{thm:proj}
Let $P_1,\dots,P_n$ be orthogonal projections of arbitrary ranks.
\begin{enumerate}
\item For $-1<\mu<\mu_*$ we have $E\ge1-N_\mu F(1+M_\mu F)^{-1}$. Moreover $E\ge-s_*$, and $-s_*$ is not an eigenvalue of $E$.
\item $E\le1-F\bigl(1+\frac{11}{10}F\bigr)^{-1}=(10+F)(10+11F)^{-1}$, and more generally for $0<T\le1$
\begin{equation}\label{eq:upperT}
 \frac1{n!}\sum_\pi(1-TP_{\pi(1)})\cdots(1-TP_{\pi(n)})\le1-TF\Bigl(1+\frac{11}{10}TF\Bigr)^{-1}.
\end{equation}
\item For $0<T<1$, $\displaystyle\ \frac1{n!}\sum_\pi(1-TP_{\pi(1)})\cdots(1-TP_{\pi(n)})\le1-TF\Bigl(1+\frac T{1-T}F\Bigr)^{-1}$.
\item $\displaystyle\frac1{n!}\sum_\pi S_\pi^*S_\pi\le\frac{1+E}2\ $ and $\ \displaystyle\frac1{n!}\sum_\pi S_\pi^*S_\pi\le\frac{1+E^2}2$.
\end{enumerate}
\end{theorem}

If $y$ is a unit vector with $Fy=(1+\mu)y$, then the inequality in (a) says that
\begin{equation}\label{eq:ef}
 \ip y{Ey}\ge e(1+\mu),\qquad e(f)=1-f\,\frac{1-e^{-(f-1)}}{f-1}.
\end{equation}
The function $e$ decreases on $(0,1+\mu_*)$ from $1$ to its minimum $-s_*$, and Section~\ref{sec:equi} shows that $e(1+\mu)$ is the limit for $n$ equicorrelated lines with angle cosine $\frac\mu n$. So every inequality in the family (a) is optimal. In (b) the constant $\frac{11}{10}$ cannot be replaced by a number below $1$: if all $P_i$ are equal to one projection $P$, then $1-E=P$ and $F=nP$. The first-order term $1-TF$ in (b) and (c) is optimal. For $n$ equicorrelated lines it is attained in the limit $n\to\infty$ on the eigenvectors of $F$ with the smallest eigenvalue, see \eqref{eq:equi}. Figure~\ref{fig:spectrum} shows the resulting region.

\begin{figure}[t]
\centering
\input{fig_spectrum.tex}
\caption{Unit eigenvectors $y$ of $F=\sum P_i$ with eigenvalue $f$, and the values $\ip y{Ey}$. By Theorem~\ref{thm:proj} no point lies in the grey regions, which are bounded by the curve $\frac{10+f}{10+11f}$ and by the envelope of the bounds in (a). Light blue: the bounds $1-N_\mu f/(1+M_\mu f)$ for several $\mu$, with $\mu=0$ in darker blue. They touch the curve $e(f)$ of \eqref{eq:ef} at $f=1+\mu$ and become the constant $-s_*$ for $\mu=\mu_*$. Orange: equicorrelated lines, which approach $e(f)$ as $n\to\infty$, and the bound $-\frac13$ of Sun, Luo and Ye. Points: random projections with $n\le8$.}\label{fig:spectrum}
\end{figure}

For the matrix $\cG$ of the previous sections let $a=(a_1\ \cdots\ a_n)$ be a square matrix with $a^*a=\cG$, for example $a=\cG^{1/2}$, with blocks of columns $a_i$. Then $a_i^*a_i=1$, so $P_i=a_ia_i^*$ are projections, $F=aa^*$ has the eigenvalues of $\cG$, and
\begin{equation}\label{eq:aGa}
 1-E=a\Gamma a^*,
\end{equation}
see \eqref{eq:SL}. The inequalities for $E$ become bounds for $\Gamma$. Sun, Luo and Ye \cite{SLY} proved the bound $E>-\frac13$ in this form and called the constant probably tight.

\subsection{The mechanism}\label{sec:mech}

Give the indices independent times that are uniform in $[0,1]$. Their order is a uniformly random permutation, and the factors with times below $s$ form a random subset in random order. Let $v(s)$ be the average of their product, applied to a vector $y$. The derivative of $v$ contains averages $\phii_i$ of products in which the factor $1-P_i$ is replaced by $P_i$, their derivatives contain averages $\phii_{ij}$ with two replaced factors, and so on. Neighbouring levels are coupled by $P$ and $-P$, see Figure~\ref{fig:levels}. This sign makes the generator of the linear system conjugate to its adjoint, and we obtain
\begin{equation}\label{eq:alternating}
 \ip y{Ey}=\ip{v(s)}{v(1-s)}-\sum_i\ip{\phii_i(s)}{\phii_i(1-s)}+\sum_{i<j}\ip{\phii_{ij}(s)}{\phii_{ij}(1-s)}-\cdots
\end{equation}
for every $s\in[0,1]$. The two inequalities for $E$ use this identity in different ways. For the lower bound we take $s=\frac12$ and find a quadratic form in $(v,\phii_i,\phii_{ij},\dots)$ that dominates the alternating sum and decreases along the system. For the upper bound we average \eqref{eq:alternating} over $s$, add the equations of the system with suitable multipliers, and obtain a sum of quadratic forms, one for each set of indices. Each form involves only two functions of one variable. From level $4$ on the forms are positive by completing a square. For the first four levels they are given by infinite band matrices with rational entries, and we verify their positivity in rational arithmetic.

\begin{figure}[t]
\centering
\resizebox{\textwidth}{!}{\input{fig_levels.tex}}
\caption{The linear system \eqref{eq:phidot}. An arrow with label $X$ from $a$ to $b$ means that $\dot b$ contains $Xa$. Below: the products that are averaged, with factors $1-P_j$ at black times and projections at blue times.}\label{fig:levels}
\end{figure}

For coordinate descent we use an identity for a single order. With $D=(F(1+F)^{-1})^{1/2}$ one has
\begin{equation}\label{eq:SU}
 S_\pi=(1+F)^{-1}-D\,U_\pi D
\end{equation}
with a unitary operator $U_\pi$. This turns the second moments, which determine $R(\cG)$, into the average $E$ and a sum of squares of commutators with $U_\pi$. The first part alone gives the rate $\frac{1-\sigma}{1+\sigma}$ if $\lmax(\cG)$ is at most of the order $\frac1\sigma$. For larger eigenvalues the commutators enter, and we compare them with the slack in Theorem~\ref{thm:proj}(b).

\subsection{Related work}

Independent sampling was analysed by Strohmer and Vershynin \cite{SV}, Leventhal and Lewis \cite{LevLew} and Nesterov \cite{Nesterov}. For all quadratic functions and random permutations, Oswald and Zhou \cite{OZ} and Sun, Luo and Ye \cite{SLY} proved bounds that depend on $n$ or on the largest eigenvalue, and G\"urb\"uzbalaban, Ozdaglar, Vanli and Wright \cite{GOVW} treated diagonally dominant matrices. If the order is the same in every sweep, the rate can be much worse: the gain can be of order $\sigma/n^2$, see Sun and Ye \cite{SunYe}. Recht and R\'e \cite{RR} proposed to compare random permutations with independent sampling by the inequality $\norm E\le\norm{(1-F/n)^n}$. It fails for general positive matrices \cite{LaiLim,DeSa}. The optimal norm ratio in that class grows exponentially~\cite{Growth}, and Section~\ref{sec:powers} gives a violation of the proposed inequality for six projections.
\section{Averages over a random order}\label{sec:levels}

\subsection{The levels}

Fix orthogonal projections $P_1,\dots,P_n$ on $\cH$. Let $t_1,\dots,t_n$ be independent and uniformly distributed on $[0,1]$. For $0\le t\le1$ let $S_t$ be the product of the factors $1-P_i$ with $t_i<t$, where factors with later times stand further to the left, and let $E(t)=\EE S_t$. Every index occurs in $S_t$ with probability $t$, independently of the order, so
\begin{equation}\label{eq:Et}
 E(t)=\frac1{n!}\sum_\pi(1-tP_{\pi(1)})\cdots(1-tP_{\pi(n)}),\qquad E(1)=E,\qquad E(t)=E(t)^*.
\end{equation}
For $U\subseteq[n]=\{1,\dots,n\}$ define
\[
 \Phi_U(t)=\int_{[0,t]^U}\EE\Bigl[\text{ordered product of }P_i\text{ at time }r_i\ (i\in U)\text{ and }1-P_j\text{ at time }t_j\ (j\notin U,\ t_j<t)\Bigr]\,dr.
\]
In particular $\Phi_\emptyset(t)=E(t)$, $\Phi_\emptyset(0)=1$ and $\Phi_U(t)=O(t^{\abs U})$ as $t\to0$. Write $P_U=\sum_{i\in U}P_i$.

\begin{lemma}\label{lem:levels}
The functions $\Phi_U$ satisfy
\begin{equation}\label{eq:Phidot}
 \dot\Phi_U=\sum_{i\in U}P_i\bigl(\Phi_{U\setminus i}+\Phi_U\bigr)-\sum_{i\notin U}P_i\bigl(\Phi_U+\Phi_{U\cup i}\bigr),
\end{equation}
and for $s,s'\ge0$ with $s+s'\le1$
\begin{equation}\label{eq:J}
 E(s+s')=\sum_U(-1)^{\abs U}\Phi_U(s)^*\Phi_U(s').
\end{equation}
\end{lemma}

\begin{proof}
Let $\Phi^{(i)}_W$ be the averages of the same kind for the index set $[n]\setminus i$. We differentiate the integral with respect to its upper limit and with respect to the event that one more time $t_i$ falls below $t$:
\begin{equation}\label{eq:Phi1}
 \dot\Phi_U=\sum_{i\in U}P_i\Phi^{(i)}_{U\setminus i}+\sum_{i\notin U}\bigl((1-P_i)-1\bigr)\Phi^{(i)}_U.
\end{equation}
For $i\notin W$ we split $\Phi_W$ according to $t_i\ge t$ and $t_i<t$ and expand $1-P_i$ in the second case. This gives $\Phi_W=(1-t)\Phi_W^{(i)}+t\Phi_W^{(i)}-\Phi_{W\cup i}$, that is, $\Phi_W^{(i)}=\Phi_W+\Phi_{W\cup i}$. Substitution yields \eqref{eq:Phidot}.

Let $\cL$ be the operator on $\bigoplus_U\cH$ with $\dot\Phi=\cL\Phi$, let $\cJ$ multiply the component $U$ by $(-1)^{\abs U}$, and let $\iota$ embed $\cH$ as the component $\emptyset$. The diagonal blocks of $\cL$ are self-adjoint. The block from $U\setminus i$ to $U$ is $P_i$, and the block from $U$ to $U\setminus i$ is $-P_i$. Hence $\cL^*=\cJ\cL\cJ$. Since $\cJ\iota=\iota$ and $\Phi(t)=e^{t\cL}\iota$,
\[
 E(s+s')=\iota^*e^{s\cL}e^{s'\cL}\iota=\bigl(\cJ e^{s\cL}\cJ\iota\bigr)^*e^{s'\cL}\iota=\Phi(s)^*\cJ\,\Phi(s').\qedhere
\]
\end{proof}

Fix $y\in\cH$ and write $\phii_U=\Phi_U(t)y$, $v=\phii_\emptyset$, $\phii_i=\phii_{\{i\}}$ and $\phii_{ij}=\phii_{\{i,j\}}$. Then
\begin{equation}\label{eq:phidot}
 \dot\phii_U=(2P_U-F)\phii_U+\sum_{i\in U}P_i\phii_{U\setminus i}-\sum_{i\notin U}P_i\phii_{U\cup i},\qquad\ip y{E(2t)y}=\sum_U(-1)^{\abs U}\abs{\phii_U(t)}^2.
\end{equation}

\subsection{Second moments: proof of Theorem~\ref{thm:proj}(d)}\label{sec:half}

For an index $i$ let $R_i$ and $L_i$ be the products of the factors with times in $[0,t_i)$ and in $(t_i,1]$. Then
\begin{equation}\label{eq:LR}
 S_1=L_i(1-P_i)R_i,\qquad1-S_1=\sum_iP_iR_i,
\end{equation}
where the second identity collects the changes $P_iR_i$ of the partial products. Fix $w\in\cH$. If a time $t_i$ falls into a short interval after $t$, then $\abs{S_tw}^2$ decreases by $\abs{P_iS^{(i)}_tw}^2$, where $S^{(i)}_t$ is the product without the index $i$. Therefore
\begin{equation}\label{eq:sq}
 -\frac d{dt}\EE\abs{S_tw}^2=\sum_i\EE\abs{P_iS_t^{(i)}w}^2,\qquad\sum_i\EE\abs{P_iR_iw}^2=\abs w^2-\EE\abs{S_1w}^2.
\end{equation}

Consider a window of length $2t\le1$ and insert a short interval of length $h$ at its midpoint. The product over a window depends only on its length in law, so $E(2t+h)-E(2t)$ is the average of the change that the inserted interval causes. To first order in $h$ it contains at most one time $t_i$, and then the factor $1-P_i$ is inserted between two products $L$ and $R$ of the factors with $j\ne i$ whose times lie in the right and in the left half of the window. Here $R$ has the law of $S_t^{(i)}$, and so has $L^*$, because it runs through the right half in reverse order. Hence
\[
 -\ip w{\dot E(2t)w}=\sum_i\EE\Ree\ip{P_iL^*w}{P_iRw}\le\sum_i\EE\abs{P_iS_t^{(i)}w}^2=-\frac d{dt}\EE\abs{S_tw}^2.
\]
We integrate over $0<t<\frac12$ and use that $\EE\abs{S_tw}^2$ does not increase:
\begin{equation}\label{eq:half}
 \tfrac12\bigl(\abs w^2-\ip w{Ew}\bigr)\le\abs w^2-\EE\abs{S_{1/2}w}^2\le\abs w^2-\EE\abs{S_1w}^2.
\end{equation}
This is the first inequality in Theorem~\ref{thm:proj}(d).

For the second one we regard $S_1w$ as a function of the independent variables $t_1,\dots,t_n$. We have $S_1w=L_iR_iw-L_iP_iR_iw$, and $L_iR_iw$ does not depend on $t_i$. The Efron--Stein inequality \cite{ES} bounds the variance by the sum over $i$ of the mean square distance to such vectors:
\begin{equation}\label{eq:ES}
 \EE\abs{S_1w}^2-\abs{Ew}^2\le\sum_i\EE\abs{L_iP_iR_iw}^2\le\sum_i\EE\abs{P_iR_iw}^2=\abs w^2-\EE\abs{S_1w}^2.
\end{equation}
\qed

\subsection{Comparison}

For $0\le s<\frac12$ let $\cB_s$ be a bounded quadratic form in $\phii=(\phii_U)_U$ whose coefficients are continuously differentiable in $s$. For arbitrary vectors $\phii_U\in\cH$ let
\[
 \cD\cB_s(\phii)=(\partial_s\cB_s)(\phii)-\frac{d}{d\tau}\cB_s(\phii+\tau\cL\phii)\Big|_{\tau=0}.
\]
If $\phii(t)$ solves \eqref{eq:phidot}, then $\frac d{dt}\cB_{s-t}(\phii(t))=-\cD\cB_{s-t}(\phii(t))$.

\begin{lemma}\label{lem:comp}
If $\cB_0(\phii)\ge-\sum_U(-1)^{\abs U}\abs{\phii_U}^2$ and $\cD\cB_s(\phii)\ge0$ for all $\phii$ and $0<s<\frac12$, then
\[
 -\ip y{E(2s)y}\le\cB_s(y,0,0,\dots)\qquad(0\le s<\tfrac12).
\]
\end{lemma}

\begin{proof}
The function $t\mapsto\cB_{s-t}(\phii(t))$ does not increase on $[0,s]$. It equals $\cB_s(y,0,\dots)$ at $t=0$ and is at least $-\ip y{E(2s)y}$ at $t=s$, by \eqref{eq:phidot}.
\end{proof}

The bounds at $s=\frac12$ follow by continuity. For weights that depend only on the level, \eqref{eq:phidot} gives
\begin{equation}\label{eq:weights}
\begin{split}
 \cB_s=\sum_Uc_{\abs U}(s)\abs{\phii_U}^2:\quad\cD\cB_s={}&\sum_U\Bigl(c_{\abs U}'\abs{\phii_U}^2+2c_{\abs U}\sum_{i\notin U}\abs{P_i\phii_U}^2-2c_{\abs U}\sum_{i\in U}\abs{P_i\phii_U}^2\Bigr)\\
 &-2\sum_W\sum_{i\notin W}(c_{\abs W+1}-c_{\abs W})\Ree\ip{P_i\phii_W}{P_i\phii_{W\cup i}}.
\end{split}
\end{equation}
In the last sum the pair $(W,i)$ collects the term with $P_i\phii_W$ in $\dot\phii_{W\cup i}$ and the term with $-P_i\phii_{W\cup i}$ in $\dot\phii_W$.
\section{The lower bound}\label{sec:lower}

\subsection{Weights without products of levels}

\begin{proposition}\label{prop:diag}
Let $C,g>0$ be differentiable functions on $[0,\frac12)$ with
\begin{equation}\label{eq:Cg}
 g'=\tfrac12(1+g)^2,\qquad\frac{C'}C\ge\frac{(1+g)^2}{2g},\qquad\vr:=C'-2C>0,
\end{equation}
and let $\alpha(s,f)$ be a continuous function of $s\in[0,\frac12)$ and $f\ge0$ that is continuously differentiable in $s$ and satisfies
\begin{equation}\label{eq:riccati}
 \partial_s\alpha+2f\alpha-\frac f\vr(\alpha-C)^2\ge0.
\end{equation}
Then $\cB_s=\ip v{\alpha(s,F)v}+C\sum_{U\ne\emptyset}g^{\abs U-1}\abs{\phii_U}^2$ satisfies $\cD\cB_s\ge0$.
\end{proposition}

\begin{proof}
Put $c_k=Cg^{k-1}$ for $k\ge1$. In \eqref{eq:weights} the pair $(W,i)$ with $\abs W=k\ge1$ contributes
\[
 -2(c_{k+1}-c_k)\Ree\ip{P_i\phii_W}{P_i\phii_{W\cup i}}\ge-2c_k\abs{P_i\phii_W}^2-\frac{(c_{k+1}-c_k)^2}{2c_k}\abs{P_i\phii_{W\cup i}}^2.
\]
The first term on the right is compensated by the term $+2c_k\abs{P_i\phii_W}^2$ in \eqref{eq:weights}. For $\abs U=k+1\ge2$ there remains at least
\[
 \Bigl(c_{k+1}'-(k+1)\Bigl(2c_{k+1}+\frac{(c_{k+1}-c_k)^2}{2c_k}\Bigr)\Bigr)\abs{\phii_U}^2=\Bigl(c_{k+1}'-(k+1)\frac{(c_{k+1}+c_k)^2}{2c_k}\Bigr)\abs{\phii_U}^2.
\]
Since $c_{k+1}'=c_k\bigl(g\frac{C'}C+kg'\bigr)$ and $kg'=\frac k2(1+g)^2$, the last bracket is $c_k\bigl(g\frac{C'}C-\frac12(1+g)^2\bigr)\ge0$.

For $\abs U=1$ the remaining terms are $C'\abs{\phii_i}^2-2C\abs{P_i\phii_i}^2\ge\vr\abs{P_i\phii_i}^2$. The terms with $v$ are
\[
 \ip v{(\partial_s\alpha+2\alpha F)v}+2\Ree\sum_i\ip{P_i(\alpha-C)v}{P_i\phii_i}.
\]
Completing the square and $\sum_i\abs{P_i(\alpha-C)v}^2=\ip v{(\alpha-C)^2Fv}$ give
\[
 \cD\cB_s\ge\Bigl\langle v,\Bigl(\partial_s\alpha+2\alpha F-\frac1\vr(\alpha-C)^2F\Bigr)v\Bigr\rangle\ge0,
\]
because all operators in the bracket are functions of $F$.
\end{proof}

\subsection{The choice of the weights}

Let $-1<\mu\le\mu_*$, $\mu\ne0$, and
\begin{equation}\label{eq:weightsmu}
 C(s)=\frac{\ell(\frac12+s)}{\ell(\frac12-s)},\qquad\ell(t)=\frac{1-e^{-\mu t}}\mu,\qquad g(s)=\frac{1+s}{1-s}.
\end{equation}
With the abbreviations
\begin{equation}\label{eq:abbr}
 m=1+\mu,\qquad h=e^{\mu/2},\qquad\zeta=\mu s,\qquad c=\cosh\zeta,\qquad d=\sinh\zeta
\end{equation}
let
\begin{equation}\label{eq:alpha}
 1+\alpha(s,f)=\frac{2d^2f}{(e^\zeta d-\zeta)f+(m\zeta-hd)}\qquad(0<s<\tfrac12),\qquad\alpha(0,f)=-1.
\end{equation}

The function $C$ is the weight of the first level for which the form is constant along the solution that belongs to infinitely many equicorrelated lines. Along this solution $v$ is proportional to $1-m\,\ell(t)$ and $\phii_i=P_i\phii_i$ is proportional to $\ell(t)$, and the higher levels vanish. Given $C$, the function $\alpha(s,f)$ and its derivative in $f$ are determined at $f=m$ by the condition that \eqref{eq:riccati} is an equality to second order there, and \eqref{eq:alpha} is the linear fractional function of $f$ with these data.

\begin{lemma}\label{lem:weights}
\begin{enumerate}
\item $D_\mu>0$ for $-1<\mu<\mu_*$, $\mu\ne0$, and $D_{\mu_*}=0$.
\item $m\zeta-hd>0$ for $0<s<\frac12$, and $e^\zeta d-\zeta>0$. In particular $1+\alpha>0$ for $f>0$.
\item $C(0)=g(0)=1$, and \eqref{eq:Cg} holds with strict inequality for $C'/C$.
\item As $s\to\frac12$, $\alpha(s,f)\to-1+N_\mu f/(1+M_\mu f)$ if $\mu<\mu_*$, and $\alpha(s,f)\to s_*$ if $\mu=\mu_*$ and $f>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The function $D_\mu$ and its derivative $1+2\mu-e^\mu$ vanish at $\mu=0$, and $D_\mu''=2-e^\mu$ changes its sign once, at $\log2$. So $D_\mu>0$ for $\mu<0$, and on $(0,\infty)$ it first increases and then decreases to $-\infty$. Its only positive zero is $\mu_*$.

(b) We have $e^\zeta d-\zeta=\frac12(e^{2\zeta}-1-2\zeta)>0$. If $\mu>0$, then $d/\zeta$ increases with $\zeta\in(0,\frac\mu2)$, hence
\[
 \frac{m\zeta-hd}\zeta>m-h\,\frac{\sinh(\mu/2)}{\mu/2}=1+\mu-\frac{e^\mu-1}\mu=\frac{D_\mu}\mu\ge0.
\]
If $\mu<0$, then $\zeta<0$, $d/\zeta\ge1$ and $h>1+\frac\mu2>m$, so $m\zeta-hd=\abs\zeta(h\frac d\zeta-m)>0$.

(c) Clearly $g'=\frac2{(1-s)^2}=\frac12(1+g)^2$. From $x/(e^x-1)\ge1-\frac x2$ for real $x$ we get
\begin{equation}\label{eq:logC}
 \frac{C'}C=\frac\mu{e^{\mu(1/2-s)}-1}+\frac\mu{e^{\mu(1/2+s)}-1}\ge\frac1{\frac12-s}+\frac1{\frac12+s}-\mu=\frac4{1-4s^2}-\mu.
\end{equation}
On the other hand $\frac{(1+g)^2}{2g}=\frac2{1-s^2}$, and
\[
 \frac4{1-4s^2}-\frac2{1-s^2}=\frac{2+4s^2}{(1-4s^2)(1-s^2)}\ge2>\mu.
\]
Hence $\frac{C'}C>\frac2{1-s^2}\ge2$, and $\vr>0$.

(d) For $s=\frac12$ we have $\zeta=\frac\mu2$, $4d^2=(e^{\mu/2}-e^{-\mu/2})^2$, $2(e^\zeta d-\zeta)=e^\mu-1-\mu$ and $2(m\zeta-hd)=(1+\mu)\mu-(e^\mu-1)=D_\mu$. This gives the first claim. For $\mu=\mu_*$ we insert $e^\mu=1+\mu+\mu^2$ and get
\[
 -1+\frac{e^\mu+e^{-\mu}-2}{e^\mu-1-\mu}=-1+\frac{(\mu+\mu^2)^2}{\mu^2(1+\mu+\mu^2)}=\frac\mu{1+\mu+\mu^2}=s_*.\qedhere
\]
\end{proof}

\subsection{The scalar inequality}

\begin{proposition}\label{prop:scalar}
For the functions \eqref{eq:weightsmu} and \eqref{eq:alpha} the inequality \eqref{eq:riccati} holds for $0<s<\frac12$ and $f\ge0$. The left-hand side is positive if $f\notin\{0,m\}$.
\end{proposition}

\begin{proof}
For $f=0$ the left-hand side is $\partial_s\alpha(s,0)=0$. Let $f>0$. We multiply \eqref{eq:riccati} by $z^2$, where
\[
 z=\frac1{1+\alpha}=\frac u{2d^2},\qquad u=e^\zeta d-\zeta+\frac{m\zeta-hd}f=d\Bigl(e^\zeta-\frac hf\Bigr)-\beta\zeta,\qquad\beta=1-\frac mf.
\]
The inequality becomes $W\ge0$ with
\begin{equation}\label{eq:W}
 W=-\partial_sz+2fz(1-z)-\frac f\vr\bigl(1-(1+C)z\bigr)^2.
\end{equation}

\emph{The coefficients.} From $e^{\mu(1/2\pm s)}=he^{\pm\zeta}$ and \eqref{eq:logC},
\begin{equation}\label{eq:CP}
 C=\frac{h-e^{-\zeta}}{h-e^\zeta},\qquad1+C=\frac{2(h-c)}{h-e^\zeta},\qquad\vr=\frac{2P}{(h-e^\zeta)^2},\qquad P=(m+1)hc-h^2-m.
\end{equation}
Since $\vr>0$, we have $P>0$. We insert \eqref{eq:CP} into \eqref{eq:W} and multiply by $P$. With
\[
 L=P+(h-c)^2=c^2+\mu hc-m,\qquad B=P+(h-c)(h-e^\zeta)=m(hc-1)-e^\zeta(h-c)
\]
this gives $PW=-P\,\partial_sz-\frac12f(h-e^\zeta)^2+2fzB-2fz^2L$. Next, $\partial_s=\mu\partial_\zeta$ and
\[
 \partial_\zeta z=\frac{d\,\partial_\zeta u-2cu}{2d^3},\qquad\partial_\zeta u=2e^\zeta d+\frac{m-hc}f,
\]
so that
\begin{equation}\label{eq:PW}
 2d^4PW=-\mu Pd\,(d\,\partial_\zeta u-2cu)-fd^4(h-e^\zeta)^2+2fd^2uB-fu^2L.
\end{equation}

\emph{Expansion in $\zeta$.} The right-hand side of \eqref{eq:PW} is a quadratic polynomial in the explicit variable $\zeta$ that enters through $u$. Let $K=e^\zeta L-dB$. The coefficient of $\zeta^2$ is $-f\beta^2L$. The coefficient of $\zeta$ is
\[
 2d\beta\bigl(-\mu cP-fdB+(fe^\zeta-h)L\bigr)=2d\beta\bigl(fK-(\mu cP+hL)\bigr).
\]
The part without $\zeta$ is, because of $2e^\zeta d-2ce^\zeta=-2$,
\[
 d^2\Bigl(-f\bigl(d^2(h-e^\zeta)^2-2de^\zeta B+e^{2\zeta}L\bigr)+2(\mu P+hK)-\frac1f\bigl(\mu P(m+hc)+h^2L\bigr)\Bigr).
\]
With $c^2-d^2=1$ and $e^\zeta=c+d$ one computes
\begin{equation}\label{eq:K}
\begin{gathered}
 K=mhc^2-\mu c-h,\qquad mK=\mu cP+hL,\\
 d^2(h-e^\zeta)^2-2de^\zeta B+e^{2\zeta}L=Z,\qquad mZ=\mu P+hK,\qquad Z=h^2c^2+\mu hc-h^2-\mu,
\end{gathered}
\end{equation}
and therefore $\mu P(m+hc)+h^2L=m(\mu P+hK)=m^2Z$. The three coefficients of $1,f,\frac1f$ combine to squares, $f-2m+\frac{m^2}f=f\beta^2$, and \eqref{eq:PW} becomes
\begin{equation}\label{eq:Wfinal}
 2d^4PW=f\beta^2\bigl(-L\zeta^2+2Kd\zeta-Z d^2\bigr)=f\beta^2d^2\,q(\eta),
\end{equation}
where $q(\eta)=-L\eta^2+2K\eta-Z$ and $\eta=\zeta/\sinh\zeta$.

\emph{Positivity of $q(\eta)$.} It remains to show $q(\eta)>0$ for $0<\abs\zeta<\frac{\abs\mu}2$. Everything in \eqref{eq:Wfinal} is even in $\zeta$. The series of $\sinh\zeta/\zeta$ and of $\frac13(2+\cosh\zeta)$ give $\frac3{2+c}<\eta<1$. Moreover $L>0$, because $L$ increases with $c\ge1$ and equals $\mu(h-1)>0$ for $c=1$. So $q$ is concave, and it suffices to show that $q(1)$ and $q(\frac3{2+c})$ are positive. Let
\[
 \epsilon=c-1,\qquad k=m-h.
\]
By $c<\cosh\frac\mu2=\frac12(h+\frac1h)$ we have $0<\epsilon<\frac{(h-1)^2}{2h}$, and $k$ has the sign of $\mu$ by Lemma~\ref{lem:weights}(b). Expansion gives
\begin{align}
 q(1)&=\epsilon\bigl(2k(h-1)+(h^2-1+2hk)\,\epsilon\bigr),\label{eq:q1}\\
 (2+c)^2q\bigl(\tfrac3{2+c}\bigr)&=\epsilon\Bigl(18k(h-1)+\bigl(2(h-1)(h+2)+k(23h-5)\bigr)\epsilon\notag\\
 &\hspace{9.2em}-h(3h-1-5k)\,\epsilon^2-h^2\epsilon^3\Bigr).\label{eq:q2}
\end{align}

If $\mu>0$, then $h>1$ and $k>0$, and \eqref{eq:q1} is positive. In \eqref{eq:q2} we drop the positive terms with $k$ and use $h\epsilon<\frac12(h-1)^2$. With $x=h-1$, which is less than $\frac32$ because $\mu\le\mu_*$, the bracket is at least
\[
 \epsilon x\Bigl(2(x+3)-\tfrac12(3x+2)x-\tfrac14x^3\Bigr)=\epsilon x\bigl(6+x-\tfrac32x^2-\tfrac14x^3\bigr)>0.
\]

If $\mu<0$, let $a=1-h$ and $k'=-k=h-m$. Since $\mu=2\log(1-a)\le-2a-a^2$, we have $k'\ge a+a^2\ge a$. Moreover $a<0.4$, $h>0.6$ and $\epsilon<\frac{a^2}{2h}$. In \eqref{eq:q1} the bracket is at least
\[
 2k'a-\bigl(a(1+h)+2hk'\bigr)\frac{a^2}{2h}\ge k'a\Bigl(2-\frac{a(1+h)}{2h}-a\Bigr)>k'a.
\]
In \eqref{eq:q2} the first term is $18k'a$. The other terms are at least $-6k'a$, since divided by $k'a$ they are bounded by
\[
\begin{gathered}
 \frac{2(h+2)\epsilon}{k'}\le\frac{3a}h\le2,\qquad\frac{(23h-5)\epsilon}a\le9a\le3.6,\\
 \frac{h(3h-1+5k')\epsilon^2+h^2\epsilon^3}{k'a}\le\frac{a^2}{2h}+\frac{5a^3}{4h}+\frac{a^4}{8h}\le0.3.
\end{gathered}
\]
Hence $q(\eta)>0$, and \eqref{eq:Wfinal} shows $W\ge0$ with equality only for $\beta=0$.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:proj}(a)}

Let $-1<\mu\le\mu_*$, $\mu\ne0$. By Lemma~\ref{lem:weights}(c),
\[
 \cB_0=-\abs v^2+\sum_{U\ne\emptyset}\abs{\phii_U}^2\ge-\sum_U(-1)^{\abs U}\abs{\phii_U}^2.
\]
Propositions~\ref{prop:diag} and~\ref{prop:scalar} and Lemma~\ref{lem:comp} show $-E(2s)\le\alpha(s,F)$ for $s<\frac12$. With $s\to\frac12$ and Lemma~\ref{lem:weights}(d) we obtain $E\ge1-N_\mu F(1+M_\mu F)^{-1}$ for $\mu<\mu_*$. For $\mu=\mu_*$ the limit of $\alpha(s,f)$ is $s_*$ if $f>0$ and $-1$ if $f=0$, so $E\ge-s_*$. The case $\mu=0$ follows from $\mu\to0$, since $N_\mu\to2$ and $M_\mu\to1$.

Suppose that $Ey=-s_*y$ with $\abs y=1$. Let $\mu=\mu_*$ and let $\phii(t)$ be the solution of \eqref{eq:phidot} with $v(0)=y$. The function $t\mapsto\cB_{1/2-t}(\phii(t))$ on $(0,\frac12)$ does not increase. It has the limit $\ip y{\alpha(\frac12,F)y}\le s_*$ as $t\to0$, because $\phii_U=O(t^{\abs U})$ and $C(\frac12-t)=O(\frac1t)$. At $t=\frac12$ it is at least $-\ip y{Ey}=s_*$. So it is constant, and all inequalities in the proof of Proposition~\ref{prop:diag} are equalities. By Proposition~\ref{prop:scalar} this forces $v(t)\in\ker F\oplus\ker(F-m)$, and $y\perp\ker F$ by the value of the limit, so $Fy=my$. By Lemma~\ref{lem:weights}(c) it also forces $\phii_U=0$ for $\abs U\ge2$. Then $\dot\phii_{ij}=0$ gives $P_i\phii_j+P_j\phii_i=0$ for $i\ne j$. Since $\phii_i=tP_iy+O(t^2)$ as $t\to0$, we get $P_iP_jy+P_jP_iy=0$, and the sum over $j\ne i$ is
\[
 \sum_{j\ne i}P_jP_iy=-P_i(F-P_i)y=-\mu P_iy.
\]
The inner product with $P_iy$ is $\sum_{j\ne i}\abs{P_jP_iy}^2=-\mu\abs{P_iy}^2$, so $P_iy=0$ for all $i$, in contradiction to $Fy=my$.\qed
\subsection{Triangular parts and equicorrelated lines}\label{sec:equi}

Let $a=(a_1\ \cdots\ a_n)$ be a matrix with blocks of columns $a_i$ such that $a_i^*a_i=1$, and let $P_i=a_ia_i^*$, so that $\sum P_i=aa^*$. Let $0<T\le1$, and apply $1-TP_{\pi(1)}$ to a vector $e$, then $1-TP_{\pi(2)}$, and so on. The step with index $i$ subtracts $Ta_iu_i$, where
\[
 u_i+T\sum_{j\text{ before }i}a_i^*a_ju_j=a_i^*e.
\]
The coefficients on the left form the block triangular part $L_\pi$ of the matrix $1-T+Ta^*a$ in the order $\pi$. Hence
\begin{equation}\label{eq:SL}
 (1-TP_{\pi(n)})\cdots(1-TP_{\pi(1)})=1-Ta\,L_\pi^{-1}a^*.
\end{equation}
For $T=1$ and $a^*a=\cG$ this gives $S_\pi=1-aL_\pi^{-1}a^*$, and the average is \eqref{eq:aGa}.

Now let $0<\abs c<1$ and suppose that $\cG=(1-c)+cJ_n$ is positive definite. Let $a=\cG^{1/2}$. The matrix $\Gamma$ commutes with permutations of the coordinates. Let $\omega$ be its eigenvalue on the vector $\mathbf 1$ with entries $1$. The solution of $L_\pi u=\mathbf 1$ has the entry $(1-c)^{j-1}$ at the $j$th position of the order $\pi$, and the diagonal entries of $L_\pi^{-1}$ are $1$. Therefore $\omega$ and the eigenvalue $\omega'$ on the vectors with sum zero are
\[
 \omega=\frac{1-(1-c)^n}{nc},\qquad\omega'=\frac{n-\omega}{n-1},
\]
and $E=1-a\Gamma a^*$ has the eigenvalues
\begin{equation}\label{eq:equi}
 1-\omega\bigl(1+(n-1)c\bigr)\qquad\text{and}\qquad1-(1-c)\,\omega'.
\end{equation}
For $c=\frac\mu n$ with $\mu>-1$ and $n\to\infty$ the first eigenvalue tends to $1-(1+\mu)\frac{1-e^{-\mu}}\mu=e(1+\mu)$, and the corresponding eigenvalue of $F$ tends to $1+\mu$. This proves that the bounds in Theorem~\ref{thm:proj}(a) are optimal at $F=1+\mu$ and that $s_*=-e(1+\mu_*)$ is optimal. For fixed $c=1-\sigma\in(0,1)$ the second eigenvalue in \eqref{eq:equi} tends to $1-\sigma$, since $\omega\to0$.

The same lines show that the factor $\frac12$ in Theorem~\ref{thm:proj}(d) is optimal. Let $e=n^{-1/2}\mathbf 1$, let $c\in(0,1)$ be fixed and let $n\to\infty$. The first eigenvalue in \eqref{eq:equi} tends to $0$, so both right-hand sides in (d) tend to $\frac12$ at $e$. By the orthogonality in each step, $1-\abs{S_\pi e}^2=\abs{L_\pi^{-1}a^*e}^2$, and since $a^*e=(1+(n-1)c)^{1/2}e$ this is
\[
 \frac{1+(n-1)c}n\sum_{j=1}^n(1-c)^{2(j-1)}\ \longrightarrow\ \frac1{2-c}
\]
for every order. Hence $\abs{S_\pi e}^2\to\frac{1-c}{2-c}$, and this tends to $\frac12$ as $c\to0$.
\section{The upper bound: a sum of quadratic forms}\label{sec:upper}

We prove Theorem~\ref{thm:proj}(b). Let $\kappa=\frac{11}{10}$ and $0<T\le1$. This section reduces the inequality \eqref{eq:upperT} to four quadratic forms in functions of one variable. Section~\ref{sec:band} shows that these forms are nonnegative.

\subsection{Relations}

We use the system \eqref{eq:Phidot} on $[0,T]$ and rescale the time. For fixed $y\in\cH$ and $0\le s\le1$ let
\[
 \phii_U(s)=\Phi_U(Ts)y,\qquad v=\phii_\emptyset,\qquad g_{W,i}=TP_i(\phii_W+\phii_{W\cup i})\quad(i\notin W),\qquad h_U=\sum_{i\in U}g_{U\setminus i,i}.
\]
Then $v(0)=y$, $v(1)=E(T)y$, $\phii_U(s)=O(s^{\abs U})$, and \eqref{eq:Phidot} and \eqref{eq:J} become
\begin{align}
 \dot\phii_U&=h_U-\sum_{i\notin U}g_{U,i},\label{eq:flow}\\
 \ip y{E(T)y}&=\sum_U(-1)^{\abs U}\ip{\phii_U(s)}{\phii_U(1-s)}\qquad(0\le s\le1).\label{eq:dual}
\end{align}
For a real kernel $K$ on $[0,1]^2$, which may contain a multiple of $\delta(s-t)$, and for functions $g,f$ with values in $\cH$ let
\[
 (Kf)(s)=\int_0^1K(s,t)f(t)\,dt,\qquad\ip g{Kf}=\Ree\int_0^1\ip{g(s)}{(Kf)(s)}\,ds.
\]
Since $g_{W,i}(s)$ lies in the range of $P_i$ and $P_i(\phii_W+\phii_{W\cup i})=T^{-1}g_{W,i}$, every kernel satisfies
\begin{equation}\label{eq:orth}
 \ip{g_{W,i}}{K(\phii_W+\phii_{W\cup i})}=\tfrac1T\ip{g_{W,i}}{Kg_{W,i}}.
\end{equation}
Let $K_0,K_1,K_2,\dots$ be kernels. We take the inner product of \eqref{eq:flow} with $K_b\phii_U$, sum over all $U$ with $b$ elements and use \eqref{eq:orth} for the terms with $g_{U,i}$. The result is
\begin{equation}\label{eq:rel}
 0=\sum_{\abs U=b}\ip{\dot\phii_U-h_U}{K_b\phii_U}+\sum_{\abs U=b+1}\Bigl(\tfrac1T\sum_{i\in U}\ip{g_{U\setminus i,i}}{K_bg_{U\setminus i,i}}-\ip{h_U}{K_b\phii_U}\Bigr).
\end{equation}
So every choice of the kernels gives an identity for the averages. The relation for $K_b$ involves only the levels $b$ and $b+1$.

\subsection{The forms}

The bound for $1-E(T)$ in \eqref{eq:upperT} is a minimum:
\begin{equation}\label{eq:minz}
 \Bigl\langle y,\frac{TF}{1+\kappa TF}\,y\Bigr\rangle=\min_{z\in\cH}\Bigl(\tfrac1\kappa\abs{y-z}^2+T\sum_i\abs{P_iz}^2\Bigr).
\end{equation}
Let $q$ be a real function with $\int_0^1q=1$. We insert $z=\int_0^1qv$. Since $P_iv=\frac1Tg_i-P_i\phii_i$ with $g_i=g_{\emptyset,i}$, and $g_i$ lies in the range of $P_i$, we have $\abs{P_iz}\le\bigl|\int_0^1q(\frac1Tg_i-\phii_i)\bigr|$. We average \eqref{eq:dual} over $s$ with total weight $\frac14$ at the end points and with the density $\frac34$ on $[0,1]$. At the end points only $U=\emptyset$ contributes. Finally we add the relations \eqref{eq:rel} for all $b\ge0$. This gives
\begin{equation}\label{eq:sum}
\begin{split}
 \ip y{(1-E(T))y}-\Bigl\langle y,\frac{TF}{1+\kappa TF}\,y\Bigr\rangle&\ge\ip y{(1-E(T))y}-\tfrac1\kappa\abs{y-z}^2-T\sum_i\abs{P_iz}^2\\
 &\ge\sum_U\cQ_U,
\end{split}
\end{equation}
where $\cQ_U$ collects all terms with the index set $U$. With $\tilde f(s)=f(1-s)$ and
\begin{align}
 \Lambda_0(v)&=\abs{v(0)}^2-\tfrac14\ip{v(0)}{v(1)}-\tfrac34\ip v{\tilde v}-\tfrac1\kappa\Bigl|v(0)-\int_0^1qv\Bigr|^2+\ip{\dot v}{K_0v},\notag\\
 \Lambda_1(g,f)&=\ip g{K_0g}-\ip g{(K_0+K_1)f}+\ip{\dot f}{K_1f}+\tfrac34\ip f{\tilde f}-\Bigl|\int_0^1q(g-f)\Bigr|^2,\label{eq:Lambda}\\
 \Lambda_a(h,f)&=\tfrac1a\ip h{K_{a-1}h}-\ip h{(K_{a-1}+K_a)f}+\ip{\dot f}{K_af}-(-1)^a\tfrac34\ip f{\tilde f}\qquad(a\ge2)\notag
\end{align}
they are $\cQ_\emptyset=\Lambda_0(v)$ and
\begin{align}
 \cQ_{\{i\}}&=\Lambda_1(g_i,\phii_i)+\bigl(\tfrac1T-1\bigr)\Lambda_1(g_i,0)+(1-T)\Bigl|\int_0^1q\phii_i\Bigr|^2,\label{eq:Q1}\\
 \cQ_U&=\Lambda_a(h_U,\phii_U)+\frac1a\sum_{\{i,j\}\subseteq U}\ip{g_{U\setminus i,i}-g_{U\setminus j,j}}{K_{a-1}(g_{U\setminus i,i}-g_{U\setminus j,j})}\notag\\
 &\hspace{7.6em}+\bigl(\tfrac1T-1\bigr)\sum_{i\in U}\ip{g_{U\setminus i,i}}{K_{a-1}g_{U\setminus i,i}}\qquad(\abs U=a\ge2).\label{eq:Qa}
\end{align}
For $a\ge2$ this uses $a\sum\ip{x_i}{Kx_i}=\ip{\sum x_i}{K\sum x_i}+\sum_{i<j}\ip{x_i-x_j}{K(x_i-x_j)}$.

\begin{proposition}\label{prop:reduce}
Suppose that $\Lambda_a\ge0$ for all $a\ge0$, for functions that satisfy $f(s)=O(s^a)$ and $h(s)=O(s^{a-1})$, and that $\ip g{K_bg}\ge0$ for all $b\ge1$ and $g(s)=O(s^{b-1})$. Then Theorem~\ref{thm:proj}(b) holds.
\end{proposition}

\begin{proof}
All terms in \eqref{eq:Q1} and \eqref{eq:Qa} are nonnegative, so \eqref{eq:sum} proves \eqref{eq:upperT}.
\end{proof}

The kernels are real, so each form $\Lambda_a$ is a sum over the real coordinates of the vectors, and it suffices to consider real functions. The number $n$, the ranks of the projections and the number $T$ have disappeared.

\subsection{The kernels}\label{sec:kernels}

Let
\[
 p(s)=\tfrac74-\tfrac32s,\qquad q(s)=\tfrac1{200}(257-140s+39s^2),\qquad\omega(s)=\frac{1-s}s,\qquad w(s)=s(1-s),
\]
and
\[
 \psi(s)=\tfrac1{40}(29-19s+24s^2),\qquad\varphi(s)=\tfrac3{20}(6-s),\qquad\mu=\tfrac{41}{20},\qquad\nu=-\tfrac65.
\]
The kernels are
\begin{equation}\label{eq:kernels}
 K_b(s,t)=r_b(s)\,\delta(s-t)+\begin{cases}u_b(s,t)&(s<t),\\l_b(s,t)&(s>t),\end{cases}
\end{equation}
with the functions in Table~\ref{tab:kernels}.

\begin{table}[t]
\centering\small
\renewcommand{\arraystretch}{1.45}
\begin{tabular}{@{}llll@{}}
\toprule
 & $r_b(s)$ & $u_b(s,t)$, $\ s<t$ & $l_b(s,t)$, $\ s>t$\\
\midrule
$K_0$ & $\frac1{100}(12+230s-57s^2)$ & $\frac1{50}(135-110s-107t)$ & $\frac1{10}(11-8s-38t)$\\
$K_1$ & $\frac1{20}(15-26s+24s^2)$ & $\frac15(22+12s-30t)$ & $\frac15(11-12s-12t)$\\
$K_2$ & $\omega(s)\psi(s)$ & $\mu\,\omega(t)$ & $\nu\,(1-s)$\\
$K_b$, $\ b\ge3$ & $\omega(s)^{b-1}\varphi(s)$ & $0$ & $0$\\
\bottomrule
\end{tabular}
\caption{The kernels \eqref{eq:kernels}.}\label{tab:kernels}
\end{table}

The coefficient of $F$ in \eqref{eq:upperT} is optimal, so the forms cannot be positive definite. The forms $\Lambda_0,\Lambda_1$ and $\Lambda_2$ vanish on the functions $v=1$, $(g,f)=(1,0)$ and $(h,f)=(1,s)$, respectively. This follows from the identities
\begin{equation}\label{eq:null}
\begin{gathered}
 \int_0^1q=1,\qquad K_01=p,\qquad K_0^\T1=2q-p,\qquad K_1^\T1=p,\\
 K_1(1-2s)=(1-2s)\,p,\qquad K_2s=(1-s)\,p.
\end{gathered}
\end{equation}
Here $K^\T(s,t)=K(t,s)$. The identities are verified by integration.

\begin{lemma}\label{lem:null}
$\Lambda_0(v+c)=\Lambda_0(v)$, $\ \Lambda_1(g+c,f)=\Lambda_1(g,f)\ $ and $\ \Lambda_2(h+c,f+cs)=\Lambda_2(h,f)$ for all constants $c$.
\end{lemma}

\begin{proof}
Each statement says that the form and its polarisation vanish on the given functions. For level $0$ we have $\Lambda_0(1)=1-\frac14-\frac34=0$. The polarisation at $1$ is, by \eqref{eq:null} and integration by parts,
\[
 2v(0)-\tfrac14\bigl(v(0)+v(1)\bigr)-\tfrac32\int_0^1v+\int_0^1\dot vp=0,
\]
because $\dot p=-\frac32$, $p(0)=\frac74$ and $p(1)=\frac14$. For level $1$ the polarisation at $(1,0)$ is
\[
 \int_0^1(K_01+K_0^\T1)g-\int_0^1(K_0^\T1+K_1^\T1)f-2\int_0^1q(g-f)=0,
\]
and $\Lambda_1(1,0)=\int p-1=0$. For level $2$ we have $\frac12K_11-K_1s-K_2s+\frac12p=\frac12(1-2s)p+\frac12p-(1-s)p=0$, so the terms with $h$ cancel, and those with $f$ are
\[
 -\int_0^1pf+\int_0^1\dot f(1-s)p-\tfrac32\int_0^1(1-s)f=0
\]
by integration by parts, since $f(0)=0$.
\end{proof}

\subsection{Levels four and higher}

\begin{lemma}\label{lem:high}
\begin{enumerate}
\item $\ip g{K_bg}\ge0$ for $b\ge2$, and $\ip g{K_2g}\ge\frac{63}{100}\int_0^1\omega g^2$.
\item $\Lambda_a\ge0$ for all $a\ge4$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For $b\ge3$ the kernel is the multiplication by a nonnegative function. The symmetric part of $K_2$ outside the diagonal is $\frac12(1-m)(\frac\mu m+\nu)$ with $m=\max(s,t)$. This function of $m$ vanishes at $m=1$ and has the derivative $-\frac12(\frac\mu{m^2}+\nu)$. Hence
\begin{equation}\label{eq:K2}
 \ip g{K_2g}=\int_0^1\omega\psi g^2\,ds+\frac12\int_0^1\Bigl(\frac\mu{x^2}+\nu\Bigr)\Bigl(\int_0^xg\Bigr)^2dx.
\end{equation}
Since $\mu+\nu>0$ and $\min\psi=\frac{2423}{3840}>\frac{63}{100}$, the claim follows.

(b) Let $k=a-2\ge2$. Because of $\omega^k+\omega^{k+1}=\frac1s\omega^k$ and $\dot\omega=-\frac1{s^2}$ we have
\[
 \Lambda_a(h,f)=\int_0^1\Bigl(\tfrac1a\omega^k\varphi h^2-\tfrac1s\omega^k\varphi hf+\tfrac{k+1}{2s^2}\omega^k\varphi f^2-\tfrac12\omega^{k+1}\dot\varphi f^2\Bigr)ds\mp\tfrac34\int_0^1f\tilde f.
\]
We minimise over $h$, drop the last positive term in the first integral, and obtain the lower bound
\[
 \int_0^1\frac{k}{4s^2}\,\omega^k\varphi f^2\,ds-\tfrac34\int_0^1\abs{f\tilde f}\,ds\ \ge\ \int_0^1\Bigl(\frac{k\sqrt{\varphi\tilde\varphi}}{4w}-\frac34\Bigr)\abs{f\tilde f}\,ds,
\]
where we used the arithmetic-geometric mean inequality for the values at $s$ and $1-s$ and $\omega\tilde\omega=1$. The bracket is positive because $4w\le1$, $k\ge2$ and $\varphi\tilde\varphi=\frac{27}{40}+\frac9{400}w\ge\frac{27}{40}$.
\end{proof}
\section{Levels zero to three: band matrices}\label{sec:band}

\subsection{The statement}

The remaining forms are positive with a margin on the complement of the functions in Lemma~\ref{lem:null}. The margin is needed only in Section~\ref{sec:small}. Let $\bar g=\int_0^1g$ and $m=\frac1{2000}$.

\begin{proposition}\label{prop:band}
For all real smooth functions $v,g,h,e,f$ with $f(0)=0$,
\begin{enumerate}
\item $\Lambda_0(v)\ge0$ and $\ip g{K_1g}\ge\frac15\int_0^1g^2$,
\item $\displaystyle\Lambda_1(g,f)\ge m\int_0^1\bigl((g-\bar g)^2+f^2\bigr)\,ds$,
\item $\displaystyle\Lambda_2(h,se)\ge m\int_0^1\bigl((h-\bar h)^2+(e-\bar h)^2\bigr)\,ds$,
\item $\displaystyle\Lambda_3(sg,s^2e)\ge m\int_0^1w\,(g^2+e^2)\,ds$.
\end{enumerate}
\end{proposition}

Proposition~\ref{prop:band}, Lemma~\ref{lem:high} and Proposition~\ref{prop:reduce} prove Theorem~\ref{thm:proj}(b).

\subsection{Normal forms}

Let $V_b$ be the part of $K_b$ outside the diagonal, and let $k_b(s)=u_b(s,s)-l_b(s,s)-\frac12\dot r_b(s)$. Integration by parts gives for $b=0,1$
\begin{equation}\label{eq:parts}
\begin{split}
 \ip{\dot f}{K_bf}={}&\tfrac12r_b(1)f(1)^2-\tfrac12r_b(0)f(0)^2+f(1)\int_0^1l_b(1,t)f(t)\,dt-f(0)\int_0^1u_b(0,t)f(t)\,dt\\
 &+\int_0^1k_bf^2-\tfrac12\bigl(\partial_su_b+\partial_sl_b\bigr)\Bigl(\int_0^1f\Bigr)^2,
\end{split}
\end{equation}
because $\partial_su_b$ and $\partial_sl_b$ are constant. Here $k_0=\frac1{100}(45+83s)$, $k_1=\frac{57}{20}$, and the last coefficient is $\frac32$ for $b=0$ and $0$ for $b=1$. Therefore
\begin{align}
 \Lambda_0(v)&=\int_0^1\bigl(k_0v^2-\tfrac34v\tilde v\bigr)+\beta_0(v),\notag\\
 \Lambda_1(g,f)&=\int_0^1\bigl(r_0g^2-(r_0+r_1)gf+k_1f^2+\tfrac34f\tilde f\bigr)+\ip g{V_0g}-\ip g{(V_0+V_1)f}+\beta_1(g,f),\label{eq:normal}
\end{align}
where $\beta_0$ is a quadratic form in the numbers $v(0)$, $v(1)$ and in the integrals of $v$ against $1$, $q$, $l_0(1,\cdot)$ and $u_0(0,\cdot)$, and $\beta_1$ is a quadratic form in $f(1)$ and in the integrals of $q(g-f)$ and $l_1(1,\cdot)f$.

For level $2$ let $f=se$. In the same way
\begin{equation}\label{eq:normal2}
\begin{split}
 \Lambda_2(h,se)={}&\int_0^1\bigl(\tfrac12r_1h^2-(sr_1+(1-s)\psi)\,he+k_2e^2-\tfrac34w\,e\tilde e\bigr)+\tfrac12\ip h{V_1h}-\ip h{V_1(se)}\\
 &-\int_0^1h(s)\Bigl(\mu\int_s^1(1-t)e(t)\,dt+\nu(1-s)\int_0^ste(t)\,dt\Bigr)ds+\frac\nu2\Bigl(\int_0^1se\Bigr)^2
\end{split}
\end{equation}
with $k_2=\frac12\psi-\frac12w\dot\psi+\mu w-\nu sw=\frac1{400}(145+820s-555s^2-240s^3)$. For level $3$ we insert $sg$ and $s^2e$ and use \eqref{eq:K2}. With $\hat g(s)=\int_0^stg(t)\,dt$ the result is
\begin{equation}\label{eq:normal3}
\begin{split}
 \Lambda_3(sg,s^2e)={}&\int_0^1w\bigl(\tfrac13\psi g^2-(s\psi+(1-s)\varphi)\,ge+(\varphi-\tfrac12w\dot\varphi)e^2+\tfrac34w\,e\tilde e\bigr)\\
 &+\frac\mu6\int_0^1\frac{\hat g^2}{s^2}+\frac\nu6\int_0^1\hat g^2-\mu\int_0^1sg(s)\int_s^1we\,dt\,ds-\nu\int_0^1wg(s)\int_0^st^2e\,dt\,ds.
\end{split}
\end{equation}
In all cases the form consists of three parts. The first one is the multiplication by polynomials and the reflection $f\mapsto\tilde f$. The second one contains integrals over $[0,s]$ or $[s,1]$. The third one is a quadratic form in finitely many integrals and boundary values. We regard the boundary values $v(0),v(1),f(1)$ as additional independent variables. All forms are then continuous in $L^2$, for level $3$ in $L^2$ with the weight $w$, and it suffices to consider polynomials.

\subsection{Expansions}

Let $P_k$ be the Legendre polynomials and $x=2s-1$. We expand the functions at the levels $0,1,2$ and in $\ip g{K_1g}$ in the polynomials $P_k(x)$ and at level $3$ in the polynomials $q_k=P_{k+1}'(x)$, which are orthogonal with respect to $w$. We say that $f$ has modes $\ge k$ if only polynomials with indices $\ge k$ occur in its expansion. The following facts are classical:
\begin{equation}\label{eq:legendre}
\begin{gathered}
 \int_0^1P_k(x)^2ds=\frac1{2k+1},\qquad\int_0^sP_k=\frac{P_{k+1}(x)-P_{k-1}(x)}{2(2k+1)}\quad(k\ge1),\\
 \int_0^1w\,q_k^2=h_k=\frac{(k+1)(k+2)}{4(2k+3)},\qquad wq_k=h_k(P_k-P_{k+2}),\qquad(w^2q_k')'=-k(k+3)\,wq_k,
\end{gathered}
\end{equation}
where the last prime is the derivative in $s$. The multiplication by $s$ changes the index by at most one, and the reflection multiplies $P_k$ and $q_k$ by $(-1)^k$. So every form is given by an infinite symmetric matrix with rational entries, and an entry with the indices $k,l$ vanishes if $\abs{k-l}>3$. For level $3$ this holds for the following reason. The function $\hat g$ that belongs to $q_k$ is $s^2$ times a polynomial of degree $k$, and for $k\ge1$ it is a combination of $P_k,P_{k+1},P_{k+2}$. Indeed $\hat g=(sP_{k+1}-\int_0^s P_{k+1})/2$. For two distinct indices, divide the primitive of lower index by $s^2$ and apply orthogonality to the other one. Thus $\int s^{-2}\hat g^2$ is diagonal. On $q_k$ its value is $\int\hat g q_k/(k+2)$ since the leading term of $\hat g/s^2$ is that of $q_k/(k+2)$. In the last two mixed terms of \eqref{eq:normal3} pair $wq_l$ with $\hat g$ or with $\int_0^s t^2q_k(t)\,dt=(s^2P_{k+1}-2\int_0^s tP_{k+1})/2$. This gives the stated bandwidth.

For $f$ with modes $\ge k$ the second formula in \eqref{eq:legendre} gives
\begin{equation}\label{eq:nuk}
 \Bigl\lVert\int_0^sf\Bigr\rVert\le\nu_k\norm f,\qquad\nu_k=\frac1{\sqrt{4k^2-1}}\qquad(k\ge1),
\end{equation}
since in the normalised basis the operator is $\frac12$ times the difference of two weighted shifts with weights at most $\nu_k$.

\begin{lemma}\label{lem:tail}
Let $K\ge8$ be a multiple of $4$. Each form is at least the form in which the second part is restricted to the modes less than $K$, minus $\varepsilon_K$ times the squared norm of the component with modes $\ge K-4$. Here
\begin{center}
\renewcommand{\arraystretch}{1.3}
\begin{tabular}{@{}lllll@{}}
form & $\ip g{K_1g}$ & level $1$ & level $2$ & level $3$\\
$\varepsilon_K$ & $13.21\,\nu_{K-2}$ & $23.69\,\nu_{K-2}$ & $12.98\,\nu_{K-2}$ & $\dfrac{1.83}{\sqrt{K(K+3)}}+\dfrac{3.6}{K(K-3)}$
\end{tabular}
\end{center}
\end{lemma}

\begin{proof}
Let $\beta(x,y)$ be a bilinear form with bandwidth at most $3$, and suppose that $\abs{\beta(x,y)}\le c\norm x\norm y$ if $y$ has modes $\ge K$, and $\abs{\beta(x,y)}\le c'\norm x\norm y$ if $x$ has modes $\ge K$. Let $x_*,y_*$ be the components with modes $\ge K-4$ and $x_{\mathrm h},y_{\mathrm h}$ those with modes $\ge K$. The restriction of $\beta$ to the modes less than $K$ differs from $\beta$ by
\begin{equation}\label{eq:cut}
 \bigl|\beta(x,y_{\mathrm h})+\beta(x_{\mathrm h},y-y_{\mathrm h})\bigr|\le(c+c')\norm{x_*}\norm{y_*}\le\tfrac12(c+c')\bigl(\norm{x_*}^2+\norm{y_*}^2\bigr).
\end{equation}

\emph{Levels $1$ and $2$ and $K_1$.} Here $\beta(x,y)=\int x(s)\int_s^1(a(t)+sb(t))y(t)\,dt\,ds$, or the same with $\int_0^s$, with polynomials $a,b$ of degree at most $2$. For a square such as $\ip g{V_0g}$ we first write the integral over $t<s$ as an integral over $t>s$. We have $a+sb=(a+\frac12b)+(s-\frac12)b$. The multiplication by a polynomial of degree at most $2$ lowers the modes by at most $2$, and a function with modes $\ge1$ has integral zero. By \eqref{eq:nuk} both constants $c,c'$ are at most $\nu_{K-2}\bigl(\max\abs{a+\frac12b}+\frac12\max\abs b\bigr)$. By \eqref{eq:cut} each bilinear term contributes this constant once and each square contributes it twice. For $K_1$ the doubled square costs $13.2$. At level one the three costs are $10.28,7.3,6.1$. At level two they are $6.6,\,2.05+3.55^2/24+1.2,\,2.6$. These give the indicated upper bounds.

\emph{Level $3$.} The term with $\mu\hat g^2/s^2$ is diagonal and nonnegative and can be omitted for the modes $\ge K$. For $g=\sum g_kq_k$ with modes $\ge k_0\ge1$ let $\eta=\sum\frac{g_k}{k(k+3)}q_k$. Then $wg=-(w^2\eta')'$ and
\begin{equation}\label{eq:eta}
 \int_0^1w^2\eta'^2=\int_0^1wg\eta\le\frac{\norm g_w^2}{k_0(k_0+3)},\qquad\norm g_w^2=\int_0^1wg^2.
\end{equation}
We integrate by parts and use $\frac d{dt}\frac t{1-t}=\frac1{(1-t)^2}$ and $\frac d{dt}\frac1{1-t}=\frac1{(1-t)^2}$:
\[
 \int_s^1wg=w^2\eta',\qquad\int_0^stg=-s^2(1-s)\eta'+\int_0^st^2\eta',\qquad\int_0^st^2g=-s^3(1-s)\eta'+\int_0^st^2\eta'.
\]
Let $\theta^2=\int w^2\eta'^2$. By Hardy's inequality $\int_0^1(\int_0^su)^2ds\le4\int_0^1(1-s)^2u^2ds$ the norm of the second function in $L^2$ is at most $\theta+2\theta=3\theta$. By the Cauchy--Schwarz inequality
\[
 \int_0^1w\Bigl(\int_0^st^2\eta'\Bigr)^2ds\le\theta^2\int_0^1w(s)\int_0^s\frac{t^2}{(1-t)^2}\,dt\,ds=\frac5{36}\,\theta^2,
\]
and with $\max s^3(1-s)=\frac{27}{256}$ and $\max s^5(1-s)<0.067$ the norms of the second and of the third function with the weight $w$ are at most $0.7\,\theta$ and $0.64\,\theta$. This gives the constants $c$ and $c'$ in the following table, in units of $(K(K+3))^{-1/2}$. In the last column $\int_0^1\!sg\int_s^1\!we=\int_0^1\!we\,\hat g$ and $\int_0^1\!wg\int_0^s\!t^2e=\int_0^1\!t^2e\int_t^1\!wg$ are used.
\begin{center}
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}lll@{}}
term & $e$ has modes $\ge K$ & $g$ has modes $\ge K$\\
$\int sg\int_s^1we$ & $\int s\,\abs g\,w^2\abs{\eta'}\le\frac12\norm g_w\theta$ & $0.7\,\norm e_w\theta$\\
$\int wg\int_0^st^2e$ & $0.64\,\norm g_w\theta$ & $\int t^2\abs e\,w^2\abs{\eta'}\le0.26\,\norm e_w\theta$
\end{tabular}
\end{center}
By \eqref{eq:cut} these two terms contribute $\frac12(0.5+0.7)\mu+\frac12(0.64+0.26)\abs\nu<1.83$. For the $\nu\hat g^2$ term the adjacent indices for a mode at least $K$ are at least $K-3$. Apply the unweighted bound $3\theta$ to both factors, using $(K-3)K$ in each denominator. Thus the contribution is at most $\frac{\abs\nu}6\cdot2\cdot\frac9{K(K-3)}$.
\end{proof}

\subsection{The block recursion}

Let $\mathbf M$ be the matrix of a form. We order the modes in blocks of four, separately for each of the one or two functions, and put the boundary values into the first block. Then $\mathbf M$ is block tridiagonal. Let $D_0,D_1,\dots$ be its diagonal blocks and $C_j$ the block that couples the blocks $j$ and $j+1$. If all matrices
\begin{equation}\label{eq:recursion}
 S_0=D_0,\qquad S_{j+1}=D_{j+1}-C_j^\T S_j^{-1}C_j
\end{equation}
are positive definite, then every finite section of $\mathbf M$ is positive definite, by the block Cholesky factorisation. The next lemma replaces the infinitely many conditions by finitely many.

\begin{lemma}\label{lem:recursion}
Let $\mathbf A$ be the matrix of the first part of the form, and suppose that $\mathbf A-\varepsilon-\varepsilon'-m$ is bounded below by a positive constant. Let $R_j$ be the matrices \eqref{eq:recursion} for $\mathbf A-\varepsilon-\varepsilon'-m$, and let $S_j$ be those for the matrix that is obtained from $\mathbf M-m$ by the restriction of the second part to the modes less than $K$ and the subtraction of $\varepsilon$ on the modes $\ge K-4$. If $S_0,\dots,S_J$ are positive definite and $S_J\ge R_J$ for an index $J$ with $4J\ge K$, then all $S_j$ are positive definite.
\end{lemma}

\begin{proof}
All $R_j$ are positive definite. For $j\ge J$ the two matrices have the same blocks $C_j$, and their diagonal blocks differ by $\varepsilon'\ge0$. So $S_j\ge R_j$ implies
\[
 S_{j+1}-R_{j+1}=\varepsilon'+C_j^\T\bigl(R_j^{-1}-S_j^{-1}\bigr)C_j\ge0.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:band}]
By Lemma~\ref{lem:null} the claims for the levels $0$, $1$ and $2$ follow from
\begin{equation}\label{eq:plus}
\begin{gathered}
 \Lambda_0(v)+v(0)^2\ge0,\qquad\Lambda_1(g,f)+\bar g^2\ge m\int_0^1(g^2+f^2),\\
 \Lambda_2(h,se)+\bar h^2\ge m\int_0^1(h^2+e^2),
\end{gathered}
\end{equation}
applied to $v-v(0)$, to $(g-\bar g,f)$ and to $(h-\bar h,e-\bar h)$. The added squares belong to the third part of the forms. We apply Lemma~\ref{lem:recursion} with $\varepsilon$ the rational upper bound on $\varepsilon_K$ in Table~\ref{tab:band} to these three forms, to $\ip g{K_1g}$ and to level $3$.

The matrix $\mathbf A$ belongs to a form $\int\bigl(\ip{A(s)f(s)}{f(s)}+z(s)f_d(s)f_d(1-s)\bigr)ds$, in which $A(s)$ is a symmetric matrix of size $d\in\{1,2\}$ with polynomial entries. It is bounded below by $c$ if the matrix
\[
 \begin{pmatrix}A(s)-c&z(s)\,\mathbf e_d\mathbf e_d^\T\\z(s)\,\mathbf e_d\mathbf e_d^\T&A(1-s)-c\end{pmatrix}
\]
is positive definite for $0\le s\le1$. On each subinterval we expand the matrix polynomial in the cubic Bernstein basis. Every coefficient matrix is positive definite. The basis functions are nonnegative and sum to one.

The program in Appendix~\ref{app:program} carries out these steps in rational arithmetic. After each step of \eqref{eq:recursion} the matrix $S_{j+1}$ is replaced by a smaller matrix and $R_{j+1}$ by a larger one with entries in $2^{-84}\mathbb Z$. The recursion is monotone, so this preserves the inequalities. Table~\ref{tab:band} contains the parameters. In every case all conditions of Lemma~\ref{lem:recursion} are satisfied.
\end{proof}

\begin{table}[t]
\centering\small
\renewcommand{\arraystretch}{1.25}
\begin{tabular}{@{}lcccccc@{}}
\toprule
form & size of $S_j$ & $K$ & $\varepsilon$ & $\varepsilon'$ & margin & $4J$\\
\midrule
level $0$ & $4$ & $8$ & $0$ & $0.005$ & $0$ & $12$\\
$\ip g{K_1g}$ & $4$ & $100$ & $0.06741$ & $0.05$ & $0.2$ & $104$\\
level $1$ & $8$ & $420$ & $0.02835$ & $0.01$ & $0.0005$ & $424$\\
level $2$ & $8$ & $2000$ & $0.00325$ & $0.0015$ & $0.0005$ & $2004$\\
level $3$ & $8$ & $1000$ & $0.00184$ & $0.002$ & $0.0005$ & $1004$\\
\bottomrule
\end{tabular}
\caption{The parameters in the proof of Proposition~\ref{prop:band}. The first blocks for the levels $0$ and $1$ also contain the two boundary values $v(0),v(1)$ and the value $f(1)$.}\label{tab:band}
\end{table}

We found the kernels of Table~\ref{tab:kernels} by semidefinite programming in finite sections and rounded them to simple fractions.
\section{Relaxation and the smallest eigenvalue}\label{sec:gamma}

\subsection{Small relaxation parameters: proof of Theorem~\ref{thm:proj}(c)}\label{sec:smallT}

For $\frac1{11}\le T<1$ we have $\frac{11}{10}T\le\frac T{1-T}$, so (c) follows from (b). For $0<T\le\frac1{11}$ we use the relations \eqref{eq:rel} with other kernels. Now everything can be done by hand.

We put $\frac1\kappa=1-T$ and $q=1$ and average \eqref{eq:dual} over $s\in[0,1]$ with the density $1$. The kernels are
\[
\begin{gathered}
 K_0=2\cdot1_{s<t}+2T\,(\delta-1),\qquad K_1=r\,\delta-\tfrac25\,1_{s<t}-1_{s>t},\qquad K_b=2\omega^{b-1}\delta\quad(b\ge2)
\end{gathered}
\]
with $r(s)=3-\frac{13}5s$.
We show that the sum $\cQ_U$ of the terms with the index set $U$ is nonnegative for every $U$.

\emph{Level $0$.} Let $M=\int_0^1v$. Integration by parts gives
\[
\begin{split}
 \cQ_\emptyset&=\abs{v(0)}^2-\ip v{\tilde v}-(1-T)\abs{v(0)-M}^2+\ip{\dot v}{K_0v}\\
 &=\int_0^1\abs v^2-\abs M^2+\tfrac12\int_0^1\abs{v-\tilde v}^2+T\abs{v(1)-M}^2\ge0.
\end{split}
\]

\emph{Level $1$.} Let $g=g_i$, $f=\phii_i$, $\bar g=\int_0^1g$, $M=\int_0^1f$ and $Y(s)=\int_0^sf$. The terms with $\frac1T\abs{\bar g}^2$ cancel, and with \eqref{eq:parts} we obtain
\[
 \cQ_{\{i\}}=2\int_0^1g^2-2\bar g^2+2\bar gM-TM^2-\int_0^1g\,\ell+\tfrac15f(1)^2-f(1)M+\tfrac{19}{10}\int_0^1f^2+\int_0^1f\tilde f,
\]
where
\[
 \ell=(K_0+K_1)f=\rho f-\tfrac{13}5Y+\bigl(\tfrac85-2T\bigr)M,\qquad\rho=r+2T.
\]
It suffices to consider real functions. This expression is affine in $T$, so it suffices to show that it is nonnegative for $T=0$ and $T=\frac1{11}$. We have $\int_0^1\ell=2M$. Hence the minimum over $g$ is attained for a function $g-\bar g$ proportional to $\ell-2M$, and the terms with $g$ are at least $-\frac18\int(\ell-2M)^2$. Let $c=\rho(1)=\frac25+2T$. Since $\dot\rho=-\frac{13}5$, we have $\ell-2M=(\rho Y)^{\textstyle\cdot}-cM$ and
\[
 \int_0^1(\ell-2M)^2=\int_0^1\rho^2f^2-\rho(0)\rho(1)M^2.
\]
We also minimise over $f(1)$ and get
\[
 \cQ_{\{i\}}\ge\int_0^1\bigl(\vartheta f^2+f\tilde f\bigr)-\beta M^2,\qquad\vartheta=\tfrac{19}{10}-\tfrac18\rho^2,\qquad\beta=\tfrac54+T-\tfrac18(3+2T)\bigl(\tfrac25+2T\bigr).
\]
The function $\vartheta$ increases. For fixed $s\in[0,\frac12]$ let $A=\vartheta(s)$ and $B=\vartheta(1-s)$. The minimum of $Ax^2+By^2+2xy$ under the condition $x+y=1$ is $\lambda(s)=\frac{AB-1}{A+B-2}$, and $\frac1\lambda$ decreases in $A$ and in $B$. By the Cauchy--Schwarz inequality
\[
 \int_0^1\bigl(\vartheta f^2+f\tilde f\bigr)\ge\int_0^{1/2}\lambda\,(f+\tilde f)^2\ge M^2\Bigl(\int_0^{1/2}\frac{ds}\lambda\Bigr)^{-1}.
\]
We bound $\frac1\lambda$ by its values for $\vartheta(0),\vartheta(\frac9{10})$ on $[0,\frac1{10}]$ and for $\vartheta(\frac1{10}),\vartheta(\frac12)$ on $[\frac1{10},\frac12]$. This gives $\int_0^{1/2}\frac{ds}\lambda<0.562$ for $T=0$, where $\beta=1.1$, and $\int_0^{1/2}\frac{ds}\lambda<0.842$ for $T=\frac1{11}$, where $\beta<1.11$. In both cases the product with $\beta$ is less than $1$.

\emph{Level $2$.} Let $U=\{i,j\}$, $h=h_U$, $f=\phii_U$, and let $g,g'$ be the two functions with $h=g+g'$. The symmetric part of $K_1$ is $r\delta-\frac7{10}$, and $\int_0^1\frac{ds}r=\frac5{13}\log\frac{15}2<0.78$, so $\ip g{K_1g}\ge(1-\frac7{10}\cdot0.78)\int rg^2\ge\frac9{20}\int rg^2$. The terms of level $2$ are
\[
 \cQ_U=\tfrac1T\bigl(\ip g{K_1g}+\ip{g'}{K_1g'}\bigr)-\ip h{(K_1+K_2)f}+\int_0^1\frac{f^2}{s^2}\,ds-\int_0^1f\tilde f.
\]
The first term is at least $11\cdot\frac9{40}\int rh^2$. From $\abs{f\tilde f}=w\,\frac{\abs f}s\frac{\abs{\tilde f}}{1-s}$ and $w\le\frac14$ we see that the last two terms are at least $\frac34\int\frac{f^2}{s^2}$. In the cross term,
\[
 \max_s\frac{s\,(r+2\omega)}{\sqrt r}<1.43,\qquad\int_0^1\frac1{r(s)}\Bigl(\int_0^st^2\,dt+\frac4{25}\int_s^1t^2\,dt\Bigr)ds<0.16,
\]
so it is at most $(1.43+0.4)(\int rh^2)^{1/2}(\int\frac{f^2}{s^2})^{1/2}$ in absolute value. Since $1.83^2<4\cdot\frac{99}{40}\cdot\frac34$, we get $\cQ_U\ge0$.

\emph{Levels $a\ge3$.} Here $\sum_{i\in U}\int2\omega^{a-2}\abs{g_{U\setminus i,i}}^2\ge\frac2a\int\omega^{a-2}\abs{h_U}^2$ and $\omega^{a-2}+\omega^{a-1}=\frac1s\omega^{a-2}$. Minimising over $h_U$ we find
\[
 \cQ_U\ge\Bigl(a-1-\frac{aT}2\Bigr)\int_0^1\omega^{a-2}\frac{\abs{\phii_U}^2}{s^2}\,ds-\int_0^1\abs{\phii_U}\abs{\tilde\phii_U}\,ds\ge0,
\]
by the arithmetic-geometric mean inequality as in the proof of Lemma~\ref{lem:high}, because $a-1-\frac{aT}2\ge1$ and $w\le\frac14$.\qed

\subsection{Proof of Theorem~\ref{thm:spec}}

Let $\cG$ be positive definite with identity diagonal blocks and $\sigma=\lmin(\cG)$, and let $a^*a=\cG$ as in Section~\ref{sec:equi}. By \eqref{eq:aGa} and Theorem~\ref{thm:proj}(a), $a\Gamma a^*=1-E<1+s_*$, that is, $\Gamma<(1+s_*)\,\cG^{-1}$.

For the lower bound we may assume $\sigma<1$, since $\sigma=1$ only for $\cG=1$. The idea is to subtract the smallest eigenvalue before the inequality for projections is applied. Let
\begin{equation}\label{eq:B}
 T=1-\sigma,\qquad\cG=\sigma+TB,\qquad b^*b=B,\qquad p_i=b_ib_i^*.
\end{equation}
Then $B\ge0$, the diagonal blocks of $B$ are identity matrices, and $\cG=1-T+Tb^*b$. By \eqref{eq:SL}
\begin{equation}\label{eq:bGb}
 1-\frac1{n!}\sum_\pi(1-Tp_{\pi(1)})\cdots(1-Tp_{\pi(n)})=Tb\,\Gamma b^*.
\end{equation}
Suppose first that $B$ is invertible. Theorem~\ref{thm:proj}(c) and $\frac T{1-T}=\frac T\sigma$ give
\[
 b\,\Gamma b^*\ge bb^*\Bigl(1+\frac T\sigma bb^*\Bigr)^{-1}=b\Bigl(1+\frac T\sigma B\Bigr)^{-1}b^*,\qquad\text{so}\qquad\Gamma\ge\Bigl(1+\frac T\sigma B\Bigr)^{-1}=\sigma\,\cG^{-1}.
\]
If $B$ is singular, we replace it by $(1-\delta)B+\delta$ and let $\delta\to0$. In the same way Theorem~\ref{thm:proj}(b) gives, with $\kappa=\frac{11}{10}$,
\begin{equation}\label{eq:Gk}
 \Gamma\ge\bigl(1+\kappa(\cG-\sigma)\bigr)^{-1},\qquad1-E\ge\Psi(F),\qquad\Psi(f)=\frac f{1+\kappa(f-\sigma)}.
\end{equation}

By \eqref{eq:aGa} the eigenvalues of $\Gamma\cG$ are the numbers $1-s$ with $s\in\eig(E)$. By Section~\ref{sec:equi} the matrices $(1-c)+cJ_n$ with $c=\frac{\mu_*}n$ and with $c=1-\sigma$ show for $n\to\infty$ that the constants $1+s_*$ and $\sigma$ are optimal. For a prescribed $\sigma$ we use block diagonal matrices with two parts of these kinds. If $\cG$ is block diagonal, then the restriction of a uniformly random order to each part is uniformly random, so $\Gamma$ and $E$ are block diagonal with the averages for the parts.\qed

\medskip

For all orthogonal projections and $\sigma=\lmin(F)$ the inequality $\lmax(E)\le1-\sigma$ is false. Let $u,u'\in\R^2$ be unit vectors with $\ip u{u'}=1-\frac\sigma m$, and take each of the projections $uu^*$ and $u'u'^*$ $m$ times. Then $\lmin(F)=\sigma$. In a random order the two lines alternate $m+O_{\mathbb P}(\sqrt m)$ times (sum adjacent-change indicators, whose covariances at disjoint pairs are $O(1/m)$), and each change contributes a factor $1-\frac\sigma m$, so $\lmax(E)\to e^{-\sigma}$ as $m\to\infty$. The subtraction of $\sigma$ in \eqref{eq:B} uses that $\cG$ is positive definite.
\section{The expected iteration of ADMM}\label{sec:admm}

\subsection{Eigenvalues}

Let $x_*$ be the solution of \eqref{eq:qp} and let $\lambda_*$ be its multiplier, so $Hx_*-c=A^\T\lambda_*$. From now on $x$ and $\lambda$ denote the errors, that is, the differences to $x_*$ and $\lambda_*$. The gradient of the augmented Lagrangian with respect to $x$ is $\cG x-A^\T\lambda$. The update of a block makes the corresponding component of the gradient zero, so the new vector $x'$ satisfies $L_\pi x'+(\cG-L_\pi)x=A^\T\lambda$. Hence
\begin{equation}\label{eq:iter}
 x'=x-L_\pi^{-1}(\cG x-A^\T\lambda),\qquad\lambda'=\lambda-\gamma Ax',
\end{equation}
and $M_\gamma$ is the matrix of this map with $\Gamma$ in place of $L_\pi^{-1}$. By Theorem~\ref{thm:spec}, $\Gamma$ is positive definite.

\begin{lemma}\label{lem:eig}
Let $z$ be an eigenvalue of $M_\gamma$. Then $z\ne1$, and there are $s\in[\lmin(E),\lmax(E)]$ and $\theta\in[0,1]$ such that
\begin{equation}\label{eq:quad}
 z^2-\bigl(1+s-\gamma\theta(1-s)\bigr)z+s=0.
\end{equation}
If $z$ is real and positive, then
\begin{equation}\label{eq:positive}
 z\le\max\Bigl\{\lmax(E),\ \frac1{1+\gamma\chi}\Bigr\}.
\end{equation}
For linear systems the eigenvalues of $M_\gamma$ are the solutions of \eqref{eq:quad} with $\theta=1$ and $s\in\eig(E)$.
\end{lemma}

\begin{proof}
Let $(x,\lambda)\ne0$ be an eigenvector. By \eqref{eq:iter},
\begin{equation}\label{eq:eigvec}
 (1-z)\,\Gamma^{-1}x=\cG x-A^\T\lambda,\qquad(1-z)\,\lambda=\gamma z\,Ax.
\end{equation}
If $x=0$, then $A^\T\lambda=0$ and $\lambda=0$, since $A$ has rank $m$. So $x\ne0$. If $z=1$, then $Ax=0$ and $\cG x=A^\T\lambda$, hence $\ip x{\cG x}=\ip{Ax}\lambda=0$, which is impossible. We multiply the first equation by $1-z$, insert the second one and take the inner product with $x$:
\[
 (1-z)^2\ip x{\Gamma^{-1}x}=(1-z)\ip x{\cG x}-\gamma z\abs{Ax}^2.
\]
With $1-s=\ip x{\cG x}/\ip x{\Gamma^{-1}x}$ and $\theta=\abs{Ax}^2/\ip x{\cG x}$ this is \eqref{eq:quad}. The number $1-s$ lies between the extreme eigenvalues of $\Gamma\cG$, and $\theta\le1$ because $A^\T A\le\cG$.

Let $z>\max\{\lmax(E),0\}$ be real. Then $1-z<\lmin(\Gamma\cG)$, so $\Upsilon=\cG-(1-z)\Gamma^{-1}$ is positive definite. By \eqref{eq:eigvec}, $\Upsilon x=A^\T\lambda$, so $\lambda\ne0$, and
\[
 (1-z)\abs\lambda^2=\gamma z\ip\lambda{A\Upsilon^{-1}A^\T\lambda}>0.
\]
Therefore $z<1$ and $\Upsilon\le\cG$. The right-hand side is at least $\gamma z\ip\lambda{A\cG^{-1}A^\T\lambda}\ge\gamma z\chi\abs\lambda^2$, and \eqref{eq:positive} follows.

For linear systems $\cG=A^\T A$ and \eqref{eq:eigvec} gives $\theta=1$ and $(1-z)^2\Gamma^{-1}x=(1-z-\gamma z)\cG x$. Since $z\ne1$, $x$ is an eigenvector of $\Gamma\cG$, so $s\in\eig(E)$. Conversely, let $\Gamma\cG x=(1-s)x$ and let $z$ be a solution of \eqref{eq:quad} with $\theta=1$. The polynomial has the value $\gamma(1-s)\ne0$ at $z=1$, so $z\ne1$, and $x$ with $\lambda=\gamma z(1-z)^{-1}Ax$ is an eigenvector.
\end{proof}

\subsection{Proofs of Theorems~\ref{thm:rate} and~\ref{thm:qp}}

By Theorem~\ref{thm:spec} the eigenvalues $s$ of $E$ satisfy
\begin{equation}\label{eq:range}
 -s_*<s\le1-\sigma.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:qp}(a)]
Let $t=1+s-\gamma\theta(1-s)$. The zeros of $z^2-tz+s$ with real $s,t$ lie in the open unit disc if and only if $\abs s<1$ and $\abs t<1+s$. The condition $t<1+s$ holds if $\theta>0$. If $\theta=0$, then the zeros are $1$ and $s$, and $z=1$ is excluded by Lemma~\ref{lem:eig}. The condition $-t<1+s$ follows from
\begin{equation}\label{eq:gammas}
 \gamma<\frac{2(1+s)}{1-s}.
\end{equation}
The right-hand side increases with $s$ and equals $\gamma_*$ for $s=-s_*$. Since $s>-s_*$, the first statement follows. If $\gamma>\gamma_*$, then by Section~\ref{sec:equi} there is a linear system for which $E$ has an eigenvalue $s>-1$ that violates \eqref{eq:gammas} strictly. For this $s$ and $\theta=1$ the polynomial has the value $2(1+s)-\gamma(1-s)<0$ at $z=-1$, so it has a zero in $(-\infty,-1)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:qp}(b) and of the upper bound in Theorem~\ref{thm:rate}]
Let $\gamma=1$. If a solution $z$ of \eqref{eq:quad} is not real, then $\abs z^2=s\le1-\sigma$. If it is positive, we use \eqref{eq:positive}. Let $z<0$. The sum of the zeros is $t=1+s-\theta(1-s)\ge2s$, so both zeros are nonnegative if $s\ge0$. For $s<0$ the modulus of the negative zero decreases if $t$ increases. It is therefore at most its value for $t=2s$, which is $\abs s+\sqrt{\abs s+s^2}<\rho_*$. This proves (b). For linear systems $\frac1{1+\chi}=\frac12<\rho_*$ can be omitted.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:qp}(c)]
Let $\gamma=\frac12\gamma_*=\frac{1-s_*}{1+s_*}$. Now
\[
 t=1+s-\gamma\theta(1-s)\ge t_1=(1+\gamma)s+1-\gamma=\frac{2(s+s_*)}{1+s_*}\ge0.
\]
Again $\abs z^2\le1-\sigma$ if $z$ is not real, \eqref{eq:positive} holds if $z>0$, and negative solutions exist only for $s<0$, with modulus at most the modulus of the negative zero of $z^2-t_1z+s$. At $z=\pm\sqrt{s_*}$ this polynomial has the values
\begin{equation}\label{eq:pm}
 s+s_*\mp\frac{2(s+s_*)\sqrt{s_*}}{1+s_*}=(s+s_*)\frac{(1\mp\sqrt{s_*})^2}{1+s_*}\ge0.
\end{equation}
Since its value at $0$ is $s<0$, the zeros lie in $[-\sqrt{s_*},\sqrt{s_*}]$. Since $\chi\le1$, we have $\sqrt{s_*}<0.55<\frac1{1+\gamma}\le\frac1{1+\gamma\chi}$, and the claim follows.
\end{proof}

\begin{proof}[Proof of the lower bound in Theorem~\ref{thm:rate}]
Let $0<\sigma<1$. As in the proof of Theorem~\ref{thm:spec} we choose $A$ such that $A^\T A$ is block diagonal with the parts $(1-c)+cJ_{n_1}$, $c=\frac{\mu_*}{n_1}$, and $\sigma+(1-\sigma)J_{n_2}$. For large $n_1$ its smallest eigenvalue is $\sigma$. By Section~\ref{sec:equi} the matrix $E$ has eigenvalues that tend to $-s_*$ and to $1-\sigma$ as $n_1,n_2\to\infty$. For $\theta=1$ and $\gamma=1$ equation \eqref{eq:quad} is $z^2-2sz+s=0$. By Lemma~\ref{lem:eig} the lower limit of $\rho(M)$ is at least $\max\{\rho_*,\sqrt{1-\sigma}\}$.
\end{proof}

If $\sigma>2(1-\rho_*)$, then $\rho_*>1-\frac\sigma2$, so these matrices prove the last statement of Corollary~\ref{cor:conj}. For $n=4$ and $c=\frac3{10}$ the first eigenvalue in \eqref{eq:equi} is $s=-0.203175$, and $\rho(M)=\abs s+\sqrt{\abs s+s^2}=0.6976\ldots$.

\begin{proof}[Proof of Theorem~\ref{best}]
In an orthogonal eigenbasis of $B$ use the coordinates $(r,\sqrt h\,\ell)$ on the pair belonging to the eigenvalue $h$. Independence between sweeps and \eqref{eq:iter} give the matrix for their means
\[
 C=\begin{pmatrix}1-h&\sqrt h\\-\gamma(1-h)\sqrt h&1-\gamma h\end{pmatrix},
 \qquad \sigma\le h<1+s_*.
\]
Its determinant is $s=1-h$ for every $\gamma$. The lower-bound families above approach both endpoints of the range of $s$, proving the minimax lower bound. For $\gamma=\gamma_*/2$ the trace is $2(s+s_*)/(1+s_*)$. Both roots lie in the closed disc of radius $R$ if
\[
 |s|\le R^2,\qquad 2R(s+s_*)/(1+s_*)\le R^2+s.
\]
Indeed one may test the quadratic at $\pm R$ and use the product of its roots. The second inequality holds at $s=-s_*$ and $s=R^2$ since $(1-R)(R-s_*)\ge0$. Affinity proves it throughout.

For either step and $h\le0.85$, put $d=\tr C/2$. The squared imaginary part of the roots is $h(\gamma-(1+\gamma)^2h/4)>0.03h$. Since $\|C-dI\|\le2\sqrt h$, expressing $C^k$ through the real and imaginary parts of the $k$th power of one root gives $\|C^k\|\le(1+2/\sqrt{0.03})R^k$.
For $h>0.85$ the norm of $C$ is at most $2$ by its entries. Let $a_0=0$ and $a_k=\sum_{j=0}^{k-1}z_1^j z_2^{k-1-j}$ for the roots $z_1,z_2$. If $s<0$ the roots have opposite signs and $|a_k|\le 2R^{k-1}$ by the difference quotient. Otherwise one modulus is at most $\sqrt{0.15}<3R/4$, so $|a_k|\le4R^{k-1}$. Thus
$C^k=a_kC-sa_{k-1}I$ has norm at most $(8/R+4)R^k\le20R^k$ for $k\ge1$.
\end{proof}

\begin{remark}[Random blocks]\label{rem:rac}
Suppose that also the partition of the variables into blocks is drawn at random in every iteration, independently of the past, as in the method of Mihi\'c, Zhu and Ye \cite{MZY}. For a fixed partition let $L_\pi$ be the block triangular part of $\cG$ without normalisation of the diagonal blocks. The identity \eqref{eq:aGa} and the bounds $-s_*<E<1$ hold for every partition and hence for the averages over all partitions and orders. The proof of Theorem~\ref{thm:qp}(a) uses nothing else. So the expected iteration converges for all $\gamma\le\gamma_*$ also for random blocks.
\end{remark}

\section{Almost sure convergence of ADMM}\label{sec:as}

We prove Theorem~\ref{thm:as}. Let $(x,\lambda)$ be given and put
\[
 q=\cG x-A^\T\lambda,\qquad u=L_\pi^{-1}q,\qquad\EE u=\Gamma q.
\]
Then $x'=x-u$ and $\lambda'=\lambda-\gamma Ax'$. Since the symmetric part of $L_\pi$ is $\frac12(1+\cG)$, we have for every order
\begin{equation}\label{eq:energy}
 2\ip uq=2\ip u{L_\pi u}=\abs u^2+\ip u{\cG u}.
\end{equation}

\begin{lemma}\label{lem:drift}
For the form \eqref{eq:V},
\begin{equation}\label{eq:drift}
 \EE V(x',\lambda')-V(x,\lambda)=-2\gamma\ip x{Hx}-\gamma^2\abs{Ax}^2-\EE\abs u^2+\gamma\,\EE\ip u{\Gamma^{-1}u}.
\end{equation}
\end{lemma}

\begin{proof}
Let $\ell=\lambda-Ax$. Then $\lambda-(1-\gamma)Ax=\ell+\gamma Ax$ and $\lambda'-(1-\gamma)Ax'=\lambda-Ax'=\ell+Au$. Moreover $q=Hx-A^\T\ell$. Using $\EE u=\Gamma q$ we expand
\begin{align*}
 \EE V(x',\lambda')={}&\gamma\ip x{\Gamma^{-1}x}-2\gamma\ip xq+\gamma\,\EE\ip u{\Gamma^{-1}u}+\ip x{Hx}-2\ip{Hx}{\Gamma q}\\
 &+\abs\ell^2+2\ip{A^\T\ell}{\Gamma q}+\EE\ip u{(H+A^\T A)u},\\
 V(x,\lambda)={}&\gamma\ip x{\Gamma^{-1}x}+\ip x{Hx}+\abs\ell^2+2\gamma\ip\ell{Ax}+\gamma^2\abs{Ax}^2.
\end{align*}
Here $-2\ip{Hx}{\Gamma q}+2\ip{A^\T\ell}{\Gamma q}+\EE\ip u{\cG u}=-2\ip q{\Gamma q}+\EE\ip u{\cG u}=-\EE\abs u^2$ by \eqref{eq:energy}, and $-2\gamma\ip xq-2\gamma\ip\ell{Ax}=-2\gamma\ip x{Hx}$. The difference is \eqref{eq:drift}.
\end{proof}

\begin{lemma}\label{lem:c}
$\ip q{\Gamma q}\le2\,\EE\abs u^2\ $ and $\ \EE\ip u{\Gamma^{-1}u}\le\frac{43}{10}\,\EE\abs u^2$.
\end{lemma}

\begin{proof}
Let $a^*a=\cG$ and $P_i=a_ia_i^*$ as in Section~\ref{sec:equi}, and let $y$ be the vector with $a^*y=q$. By \eqref{eq:SL}, $y-S_\pi y=au$, and in each step the subtracted vector $a_iu_i$ is orthogonal to the remaining one, so $\abs y^2-\abs{S_\pi y}^2=\abs u^2$. Theorem~\ref{thm:proj}(d) gives
\[
 \ip q{\Gamma q}=\ip y{(1-E)y}\le2\,\EE\bigl(\abs y^2-\abs{S_\pi y}^2\bigr)=2\,\EE\abs u^2.
\]
By \eqref{eq:energy} we have $\EE\ip u{\cG u}=2\ip q{\Gamma q}-\EE\abs u^2\le3\,\EE\abs u^2$. Theorem~\ref{thm:proj}(b) with $T=1$ gives $\Gamma^{-1}\le1+\frac{11}{10}\cG$, and the second claim follows.
\end{proof}

For $0<\gamma\le\frac15$ and $p=\ip q{\Gamma q}$ the two lemmas give
\begin{equation}\label{eq:drift2}
 \EE V(x',\lambda')-V(x,\lambda)\le-2\gamma\ip x{Hx}-\gamma^2\abs{Ax}^2-\tfrac7{50}\,\EE\abs u^2\le-2\gamma\ip x{Hx}-\gamma^2\abs{Ax}^2-\tfrac7{100}\,p.
\end{equation}
It remains to bound $V$ by these three terms. From $\Gamma^{-1}\le\frac1\sigma\cG$ we get
\[
 \gamma\ip x{\Gamma^{-1}x}\le\frac\gamma\sigma\bigl(\ip x{Hx}+\abs{Ax}^2\bigr).
\]
For $\ell=\lambda-Ax$ we use $A^\T\ell=Hx-q$. By Theorem~\ref{thm:spec}, $\sigma\cG^{-1}\le\Gamma\le1.3\,\cG^{-1}$, and $H\cG^{-1}H\le H$, so
\[
 \sigma\chi\abs\ell^2\le\ip{A^\T\ell}{\Gamma A^\T\ell}\le2\ip{Hx}{\Gamma Hx}+2p\le2.6\ip x{Hx}+2p.
\]
With $\abs{\ell+\gamma Ax}^2\le2\abs\ell^2+2\gamma^2\abs{Ax}^2$ we obtain
\begin{equation}\label{eq:Vbound}
 V(x,\lambda)\le\Bigl(\frac\gamma\sigma+1+\frac{5.2}{\sigma\chi}\Bigr)\ip x{Hx}+\Bigl(\frac\gamma\sigma+2\gamma^2\Bigr)\abs{Ax}^2+\frac4{\sigma\chi}\,p.
\end{equation}
Since $\sigma,\chi\le1$ and $\gamma\le\frac15$, the three coefficients are at most $\frac{6.4}{\sigma\chi}$, $\frac{1.4\gamma}{\sigma\chi}$ and $\frac4{\sigma\chi}$. Let $\varepsilon=\min\{\frac1{58},\frac{5\gamma}{16}\}\sigma\chi$. Then
\[
 \varepsilon V(x,\lambda)\le2\gamma\ip x{Hx}+\tfrac7{16}\gamma^2\abs{Ax}^2+\tfrac4{58}\,p\le2\gamma\ip x{Hx}+\gamma^2\abs{Ax}^2+\tfrac7{100}\,p,
\]
and \eqref{eq:drift2} gives $\EE V(x',\lambda')\le(1-\varepsilon)V(x,\lambda)$. It follows that $\sum_k\EE V(x_k,\lambda_k)<\infty$, so $V(x_k,\lambda_k)\to0$ almost surely and in mean.

For the stated extension use \eqref{eq:Gk}, which gives $\Gamma^{-1}\le1+1.1(\cG-\sigma)$. Thus the coefficient $4.3$ of Lemma~\ref{lem:c} drops to $4.3-1.1\sigma$. Put $\delta=1-(4.3-1.1\sigma)\gamma>0$. In \eqref{eq:drift2} we can use $-\delta p/2$ for the last term. Since $\gamma<10/32$, the three coefficients of \eqref{eq:Vbound}, after multiplication by $\sigma\chi$, are at most $7$, $2\gamma$ and $4$. Multiplication by $\min\{\gamma/4,\delta/8\}$ finishes the proof.\qed
\section{Coordinate descent: the identity for one order}\label{sec:cd}

\subsection{Second moments}

Let $\cG$ be positive definite with identity diagonal blocks, let $a=\cG^{1/2}$, and let $x_k$ be the iterates of randomly permuted coordinate descent. One sweep maps the error $x-x_*$ to $(1-L_\pi^{-1}\cG)(x-x_*)$. For the vectors $e_k=a(x_k-x_*)$ this means $e_{k+1}=S_\pi e_k$ by \eqref{eq:SL}, and $f(x_k)-f_*=\frac12\abs{e_k}^2$. Let
\[
 \cE(X)=\frac1{n!}\sum_\pi S_\pi XS_\pi^*
\]
on the space of Hermitian matrices of size $N$ with the inner product $\tr(XY)$ and the norm $\abs X=(\tr X^2)^{1/2}$. Then $\EE e_ke_k^*=\cE^k(e_0e_0^*)$.

\begin{lemma}\label{lem:R}
$\cE$ is self-adjoint, and $R(\cG)=\lmax(\cE)=\norm\cE$. Moreover $\EE\abs{e_k}^2\le\sqrt N\,R(\cG)^k\abs{e_0}^2$.
\end{lemma}

\begin{proof}
The reversed order has the product $S_\pi^*$, so $\cE$ is self-adjoint. It preserves the cone of positive semidefinite matrices. By the Perron--Frobenius theorem for positive maps its spectral radius $R$ is an eigenvalue with a positive semidefinite eigenvector $X\ne0$. We have $\EE\abs{e_k}^2=\tr\cE^k(e_0e_0^*)\le\abs1\,\norm{\cE}^k\abs{e_0e_0^*}=\sqrt N\,R^k\abs{e_0}^2$. If $\ip{e_0}{Xe_0}>0$, then $\norm X\,\tr\cE^k(e_0e_0^*)\ge\tr X\cE^k(e_0e_0^*)=R^k\ip{e_0}{Xe_0}$. So $R=R(\cG)$. For each starting point the limit in the definition exists. Indeed $\EE|e_k|^2$ is nonincreasing, and on the even subsequence it is a finite real linear combination of powers of nonnegative eigenvalues of $\cE^2$. The largest base with nonzero combined coefficient determines the root limit, with limit zero in case of eventual vanishing. Squeezing between consecutive even terms gives the same limit on the odd subsequence. Equivalence of the Euclidean and energy norms therefore gives the fixed-vector formulation of Kim, Lee and Yun as well.
\end{proof}

Therefore a bound $R(\cG)\le1-t$ is equivalent to $\ip X{(1-\cE)X}\ge t\abs X^2$ for all Hermitian $X$. We write
\[
 \tau=\frac{2\sigma}{1+\sigma},\qquad1-\tau=\frac{1-\sigma}{1+\sigma}.
\]

\subsection{The identity}

Since $\cG$ is positive definite, $a$ and $F=aa^*$ are invertible. Let
\[
 G=(1+F)^{-1},\qquad D=(1-G)^{1/2}=\bigl(F(1+F)^{-1}\bigr)^{1/2}.
\]

\begin{proposition}\label{prop:HS}
For every order there is a unitary matrix $U_\pi$ with
\begin{equation}\label{eq:unitary}
 S_\pi=G-D\,U_\pi D,
\end{equation}
and for every Hermitian matrix $X$
\begin{equation}\label{eq:HS}
 \abs X^2-\tr(XS_\pi XS_\pi^*)=2\Ree\tr\bigl(XGX(1-S_\pi)\bigr)+\tfrac12\bigl|[DXD,\,U_\pi]\bigr|^2.
\end{equation}
\end{proposition}

\begin{proof}
Let $\Delta=1-S_\pi=aL_\pi^{-1}a^*$. From $L_\pi+L_\pi^*=1+\cG$ and $F^{-1}=a^{-*}a^{-1}$ we get
\[
 \Delta^{-1}+\Delta^{-*}=a^{-*}(1+\cG)a^{-1}=F^{-1}+1=D^{-2},\qquad\text{hence}\qquad\Delta^*D^{-2}\Delta=\Delta+\Delta^*.
\]
Therefore $U_\pi=D^{-1}\Delta D^{-1}-1$ satisfies $U_\pi^*U_\pi=D^{-1}(\Delta^*D^{-2}\Delta-\Delta-\Delta^*)D^{-1}+1=1$, and $S_\pi=1-D(1+U_\pi)D=G-DU_\pi D$.

Let $\hat X=DXD$ and $U=U_\pi$. For a unitary $U$ we have $\tr(\hat XU\hat XU^*)=\abs{\hat X}^2-\frac12\abs{[\hat X,U]}^2$. We insert \eqref{eq:unitary} and use $D^2=1-G$:
\begin{align*}
 \tr(XS_\pi XS_\pi^*)&=\tr(XGXG)-2\Ree\tr(XGXDUD)+\abs{\hat X}^2-\tfrac12\abs{[\hat X,U]}^2,\\
 \abs{\hat X}^2&=\tr\bigl(X(1-G)X(1-G)\bigr)=\abs X^2-2\tr(XGX)+\tr(XGXG).
\end{align*}
Since $-DUD=S_\pi-G$, this gives $\tr(XS_\pi XS_\pi^*)=\abs X^2-2\Ree\tr(XGX(1-S_\pi))-\frac12\abs{[\hat X,U]}^2$.
\end{proof}

The average over all orders is
\begin{equation}\label{eq:HSav}
 \ip X{(1-\cE)X}=2\tr\bigl(XGX(1-E)\bigr)+\tfrac12\,\EE\bigl|[DXD,\,U_\pi]\bigr|^2.
\end{equation}
The matrix $XGX$ is positive semidefinite, so every lower bound for $1-E$ yields a bound for the second moments. Let $\kappa=\frac{11}{10}$ and define $L$ by $1+L=\frac1{\kappa\sigma}$. For the function $\Psi$ in \eqref{eq:Gk} one computes
\begin{equation}\label{eq:Psi}
 \Psi(f)-\frac\tau2(1+f)=\frac\sigma{1+\sigma}\cdot\frac{(f-\sigma)(L-f)}{\sigma L+f}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:cd}(b)]
The assumption says that $\lmax(F)=\lmax(\cG)\le L$. By \eqref{eq:Gk} and \eqref{eq:Psi}, $1-E\ge\Psi(F)\ge\frac\tau2(1+F)=\frac\tau2G^{-1}$. In an orthonormal basis of eigenvectors of $F$ with eigenvalues $f_k$ let $X_{kl}$ be the entries of $X$ and $G_k=(1+f_k)^{-1}$. By \eqref{eq:HSav}
\[
 \ip X{(1-\cE)X}\ge\tau\tr(XGXG^{-1})=\frac\tau2\sum_{k,l}\Bigl(\frac{G_k}{G_l}+\frac{G_l}{G_k}\Bigr)\abs{X_{kl}}^2\ge\tau\abs X^2.\qedhere
\]
\end{proof}

\subsection{All eigenvalues: proof of Theorem~\ref{thm:cd}(c)}

We need two lower bounds for $1-\cE$. The first one is useful for small and the second one for large eigenvalues of $F$.

\emph{First bound.} Let $\sigma\le\frac15$. The function $\Psi$ increases, so \eqref{eq:Psi} gives $\Psi(f)\ge\frac\tau2(1+\min\{f,L\})$ for all $f\ge\sigma$. Let $h(f)=\min\{1,\frac{1+L}{1+f}\}$ and $h_k=h(f_k)$. Then $1+\min\{f_k,L\}=h_k/G_k$, and by \eqref{eq:HSav}
\[
 \ip X{(1-\cE)X}\ge\frac\tau2\sum_{k,l}\Bigl(\frac{G_kh_l}{G_l}+\frac{G_lh_k}{G_k}\Bigr)\abs{X_{kl}}^2\ge\frac\tau2\sum_{k,l}(h_k+h_l)\abs{X_{kl}}^2.
\]
The last step is the rearrangement inequality, because $G$ decreases and $h/G$ increases in $f$.

\emph{Second bound.} The maps $\mathcal C_i(X)=(1-P_i)X(1-P_i)$ are orthogonal projections on the space of Hermitian matrices, and $\cE$ is the average of their products over all orders. So Theorem~\ref{thm:proj}(b) applies to the projections $1-\mathcal C_i$, whose sum is $\cF=\sum_i(1-\mathcal C_i)$, and gives $1-\cE\ge\cF(1+\kappa\cF)^{-1}$. Let $\Xi=a^*Xa$, with blocks $\Xi_{ij}=a_i^*Xa_j$. From $\abs{(1-P_i)X(1-P_i)}^2=\tr X^2-2\tr P_iX^2+\abs{\Xi_{ii}}^2$ we get
\[
 \ip X{\cF X}=2\tr(FX^2)-\sum_i\abs{\Xi_{ii}}^2.
\]
The matrix $\frac12(1+\cG)$ has identity diagonal blocks. We write it as $n^*n$ with blocks of columns $n_i$, $n_i^*n_i=1$. Then $\Xi_{ii}$ is the product of the $i$th block row of $\Xi n^{-1}$ with $n_i$, and the Cauchy--Schwarz inequality gives
\begin{equation}\label{eq:diagblocks}
 \sum_i\abs{\Xi_{ii}}^2\le\abs{\Xi n^{-1}}^2=2\tr\bigl(\Xi(1+\cG)^{-1}\Xi\bigr)=2\tr\bigl(XF(1+F)^{-1}XF\bigr).
\end{equation}
Therefore
\[
 \ip X{\cF X}\ge\sum_{k,l}\bigl(f_kG_l+f_lG_k\bigr)\abs{X_{kl}}^2\ge\sum_{k,l}\bigl(f_kG_k+f_lG_l\bigr)\abs{X_{kl}}^2,
\]
again by the rearrangement inequality. In other words, $\cF$ is at least the mean of the left and the right multiplication by $2F(1+F)^{-1}$. The function $\frac x{1+\kappa x}$ is operator monotone and concave, and it maps $\frac{2f}{1+f}$ to $\frac{2f}{1+(1+2\kappa)f}$. Hence
\begin{equation}\label{eq:second}
 \ip X{(1-\cE)X}\ge\frac12\sum_{k,l}\Bigl(\frac{2f_k}{1+3.2f_k}+\frac{2f_l}{1+3.2f_l}\Bigr)\abs{X_{kl}}^2.
\end{equation}
Since $f_k\ge\sigma$, this proves $R(\cG)\le1-\frac{2\sigma}{1+3.2\sigma}=1-\frac{10\sigma}{5+16\sigma}$ for all $\sigma$.

\emph{Combination.} If $\sigma\ge\frac15$, then
\[
 \tau-\frac{2\sigma}{1+3.2\sigma}=\frac{4.4\,\sigma^2}{(1+\sigma)(1+3.2\sigma)}\le15\sigma^3.
\]
Let $\sigma\le\frac15$ and let $\xi=\tau\bigl(1.6+\frac1{2L}\bigr)$. Then $L\ge3$ and $\xi<1$. We take the convex combination of the two bounds with the weights $1-\xi$ and $\xi$. It suffices to bound the function $(1-\xi)\tau h(f)+\xi\frac{2f}{1+3.2f}$ from below. For $f\ge L$ the second term is at least $\xi\bigl(1.6+\frac1{2L}\bigr)^{-1}=\tau$. For $\sigma\le f\le L$ we have $h=1$, and the function is at least
\[
 \tau-\xi\Bigl(\tau-\frac{2\sigma}{1+3.2\sigma}\Bigr)=\tau-\frac{8.8\,\sigma^3}{(1+\sigma)^2(1+3.2\sigma)}\Bigl(1.6+\frac1{2L}\Bigr)\ge\tau-15\sigma^3,
\]
because $\frac1{2L}=\frac{0.55\,\sigma}{1-1.1\sigma}\le0.8\,\sigma$ and $8.8\,(1.6+0.8\sigma)\le15(1+\sigma)$. This proves (c).\qed

\subsection{Equicorrelation matrices: proof of Theorem~\ref{thm:cd}(d)}\label{sec:cdlower}

Let $0<\sigma<1$ and $\cG=\sigma+(1-\sigma)J_n$. The eigenvalues of $\cG$ are $\sigma$ and $n-(n-1)\sigma$. Let $\mathcal M(X)$ be the average of $M_\pi XM_\pi^\T$ with $M_\pi=1-L_\pi^{-1}\cG$. This map is similar to $\cE$, so $R(\cG)$ is its spectral radius. It preserves positive semidefinite matrices and commutes with permutations of the coordinates. Let $X_0=1-\frac1nJ_n$, the projection onto the vectors with sum zero. The matrix $\mathcal M(X_0)$ is positive semidefinite and invariant under permutations, so
\[
 \mathcal M(X_0)=\alpha_nX_0+\alpha_n'J_n\ge\alpha_nX_0,\qquad\alpha_n,\alpha_n'\ge0,
\]
and hence $R(\cG)\ge\alpha_n$.

Let $x$ be a random vector with $\EE xx^\T=X_0$. Then $\sum_ix_i=0$ and $\EE x_ix_j=\delta_{ij}-\frac1n$. By symmetry it suffices to consider the order $1,2,\dots,n$. Let $\Sigma_k$ be the sum of the coordinates after $k$ updates. The update of the coordinate $k$ is
\begin{equation}\label{eq:sums}
 x_k'=(1-\sigma)(x_k-\Sigma_{k-1}),\qquad\Sigma_k=\sigma(\Sigma_{k-1}-x_k),
\end{equation}
so $\Sigma_{k-1}=-\sum_{j<k}\sigma^{k-j}x_j$ and $x_k'=(1-\sigma)\sum_{j\le k}\sigma^{k-j}x_j$. This gives
\[
 \EE\abs{x_k'}^2=(1-\sigma)^2\Bigl(\sum_{j<k}\sigma^{2j}-\frac1n\Bigl(\sum_{j<k}\sigma^j\Bigr)^2\Bigr)
\]
with sums over $0\le j<k$, and $\EE\Sigma_n^2\le\frac1{1-\sigma^2}$. Consequently
\[
 \alpha_n=\frac{\tr X_0\mathcal M(X_0)}{n-1}=\frac1{n-1}\Bigl(\sum_{k=1}^n\EE\abs{x_k'}^2-\frac1n\EE\Sigma_n^2\Bigr)\ \longrightarrow\ \frac{(1-\sigma)^2}{1-\sigma^2}=\frac{1-\sigma}{1+\sigma}\qquad(n\to\infty).
\]
This proves Theorem~\ref{thm:cd}(d).\qed

\begin{remark}\label{rem:expansion}
The same formulas give the next term. We have $\alpha_n=1-\tau-\frac1n\bigl(\tau+\frac{\sigma^2}{(1+\sigma)^2}\bigr)+O(n^{-2})$ and $\alpha_n'=\frac{\sigma^2}{(1-\sigma^2)n^2}+O(n^{-3})$. For $X=J_n$ the recursion \eqref{eq:sums} with $x_k=1$ shows that $\mathcal M(J_n)=\beta_nX_0+\beta_n'J_n$ with $\beta_n=n(1-\tau)+O(1)$ and $\beta_n'=O(n^{-2})$. The largest eigenvalue of $\mathcal M$ on the span of $X_0$ and $J_n$ is therefore $\alpha_n+\frac{\alpha_n'\beta_n}{1-\tau}+O(n^{-2})$, and this is $R(\cG)$, since the eigenvector of the spectral radius can be chosen invariant under permutations. We obtain
\begin{equation}\label{eq:Rn}
 R\bigl(\sigma+(1-\sigma)J_n\bigr)=\frac{1-\sigma}{1+\sigma}-\frac1n\cdot\frac{2\sigma}{1+\sigma}\cdot\frac{1-2\sigma^2}{1-\sigma^2}+O(n^{-2}).
\end{equation}
The coefficient of $\frac1n$ is positive for $\sigma>\frac1{\sqrt2}$. So for these $\sigma$ the rate exceeds $\frac{1-\sigma}{1+\sigma}$ for all large $n$.
\end{remark}
\section{The rate of coordinate descent for small \texorpdfstring{$\sigma$}{sigma}}\label{sec:small}

We prove Theorem~\ref{thm:cd}(a). If $X$ is supported on eigenvectors of $F$ with eigenvalues much larger than $\frac1\sigma$, then the first part of \eqref{eq:HSav} is smaller than $\tau\abs X^2$, and the commutators have to be used. The proof has three steps. The first one improves the bound $1-E\ge\sigma$ by a term that is sensitive to large eigenvalues of $\cG$. The second one bounds the part of $X$ on large eigenvalues by the commutators and by this term. The third one combines the estimates, see Figure~\ref{fig:blocks}.

Constants $C,c>0$ are absolute, $C_r,c_r>0$ depend only on the largest block size $r$, and their values can change from line to line.

\begin{figure}[t]
\centering
\input{fig_blocks.tex}
\caption{The matrix $X$ in a basis of eigenvectors of $F$ with increasing eigenvalues, and the estimates for its parts. For small $\sigma$ and $\Lambda=c/\sigma$ the positive terms are larger than the negative term $-2\sigma\abs{\Pi X\Pi}^2$.}\label{fig:blocks}
\end{figure}

\subsection{First step: a stronger inequality for \texorpdfstring{$E$}{E}}

\begin{proposition}\label{prop:strong}
Let $\frac12\le T\le1$ and let $P_1,\dots,P_n$ be orthogonal projections with ranks at most $r$. Then for all $y$
\[
 \ip y{(1-E(T))y}\ge\min_z\Bigl(\tfrac{10}{11}\abs{y-z}^2+T\sum_i\abs{P_iz}^2+c_r\sum_i\ip{P_iz}{(1+F)^{-1}P_iz}\Bigr).
\]
\end{proposition}

\begin{proof}
Let $z=\int_0^1qv$ as in Section~\ref{sec:upper}, and let $\fs$ be the left-hand side minus the first two terms on the right for this $z$. By \eqref{eq:sum}, $\fs\ge\sum_U\cQ_U$, and all terms in \eqref{eq:Q1} and \eqref{eq:Qa} are nonnegative. So each of these terms, and every partial sum, is at most $\fs$. We write $g_{ij}=g_{\{i\},j}$ and $g_{ij,k}=g_{\{i,j\},k}$, so that $g_{ij}$ lies in the range of $P_j$ and $g_{ij,k}$ in the range of $P_k$. Let
\[
 c_{ij}=c_{ji}=\int_0^1(g_{ij}+g_{ji})\,ds,\qquad\delta_{ij}^2=\int_0^1\Bigl(\abs{g_{ij}+g_{ji}-c_{ij}}^2+\Bigl|\frac{\phii_{ij}}s-c_{ij}\Bigr|^2+\abs{g_{ij}-g_{ji}}^2\Bigr)ds.
\]
Proposition~\ref{prop:band} for the levels $1$ and $2$ gives
\begin{equation}\label{eq:S12}
 \sum_i\int_0^1\bigl(\abs{g_i-\bar g_i}^2+\abs{\phii_i}^2\bigr)\,ds\le C\fs,\qquad\sum_{i<j}\delta_{ij}^2\le C\fs.
\end{equation}
For level $3$ we use Proposition~\ref{prop:band}(d) and Lemma~\ref{lem:high}(a). Because of $w=s^2\omega$ they yield $\sum_{i<j}\sum_{k\ne i,j}\int\omega\abs{g_{ij,k}}^2\le C\fs$ and $\sum_{\abs U=3}\int\omega\abs{\phii_U}^2\le C\fs$. Since $P_k\phii_{ij}=\frac1Tg_{ij,k}-P_k\phii_{ijk}$, we obtain
\begin{equation}\label{eq:S3}
 \sum_{i<j}\sum_{k\ne i,j}\eta_{ijk}^2\le C\fs,\qquad\eta_{ijk}^2=\int_0^1\omega\,\abs{P_k\phii_{ij}}^2ds.
\end{equation}

\emph{The functions $g_{ij}$ are small:}
\begin{equation}\label{eq:gij}
 \sum_{i\ne j}\int_0^1\abs{g_{ij}}^2ds\le C_r\,\fs.
\end{equation}
Since $\int\abs{2g_{ij}-c_{ij}}^2\le2\delta_{ij}^2$, it suffices to bound $\sum\abs{c_{ij}}^2$. We have
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\abs{(1-P_i)c_{ij}}^2,\ \abs{(1-P_j)c_{ij}}^2\le2\delta_{ij}^2$, because $2g_{ji}$ and $2g_{ij}$ are close to $c_{ij}$,
\item $\abs{c_{ij}}^2\le C\bigl(\int\abs{\phii_i}^2+\delta_{ij}^2\bigr)$, because $P_j\phii_i=\frac1Tg_{ij}-P_j\phii_{ij}$ is close to $(\frac1{2T}-s)c_{ij}$ and $\int_0^1(\frac1{2T}-s)^2ds\ge\frac1{12}$,
\item $\abs{P_kc_{ij}}^2\le C(\eta_{ijk}^2+\delta_{ij}^2)$ for $k\ne i,j$, because $\phii_{ij}$ is close to $sc_{ij}$ and $\int_0^1\omega s^2ds=\frac16$.
\end{enumerate}
Fix $i$ and a constant $A$, and call $j\ne i$ good if $\abs{c_{ij}}^2>A\bigl(\delta_{ij}^2+\sum_k\eta_{ijk}^2\bigr)$. Let $j$ and $k$ be different good indices, and let $\hat c_j=c_{ij}/\abs{c_{ij}}$. By (iii) for $c_{ij}$ and by (i) for $c_{ik}$ and $P_k$,
\[
 \abs{\ip{\hat c_j}{\hat c_k}}\le\frac{\abs{P_kc_{ij}}}{\abs{c_{ij}}}+\frac{\abs{(1-P_k)c_{ik}}}{\abs{c_{ik}}}\le\frac C{\sqrt A},\qquad\abs{(1-P_i)\hat c_j}\le\frac C{\sqrt A}.
\]
So the vectors $P_i\hat c_j$ for good $j$ are almost orthonormal vectors in the range of $P_i$, whose dimension is at most $r$. If $A=Cr^2$ with a large constant $C$, there are at most $r$ good indices. For these we use (ii), and for the other indices the definition. We get
\[
 \sum_{j\ne i}\abs{c_{ij}}^2\le Cr\int_0^1\abs{\phii_i}^2ds+CA\sum_{j\ne i}\Bigl(\delta_{ij}^2+\sum_k\eta_{ijk}^2\Bigr),
\]
and the sum over $i$ proves \eqref{eq:gij}.

\emph{Test with the resolvent.} Let $G=(1+F)^{-1}$ and $\xi_i=P_iz$. From $\xi_i=\int_0^1q(\frac1Tg_i-P_i\phii_i)$ we get
\[
 g_i-T\xi_i=g_i-\int_0^1qg_i+TP_i\int_0^1q\phii_i,\qquad\sum_i\int_0^1\abs{g_i-T\xi_i}^2ds\le C\fs.
\]
Let $\theta(s)=6s(1-s)$. We multiply the equation $\dot\phii_i=g_i-\sum_{j\ne i}g_{ij}$, which is \eqref{eq:flow} for $U=\{i\}$, by $\theta G\xi_i$ and integrate by parts:
\[
 T\ip{\xi_i}{G\xi_i}=-\int_0^1\theta\ip{g_i-T\xi_i}{G\xi_i}-\int_0^1\dot\theta\ip{\phii_i}{G\xi_i}+\sum_{j\ne i}\int_0^1\theta\ip{g_{ij}}{P_jG\xi_i}.
\]
Here $\abs{G\xi_i}^2\le\ip{\xi_i}{G\xi_i}$ and
\[
 \sum_j\abs{P_jG\xi_i}^2=\ip{\xi_i}{GFG\xi_i}\le\ip{\xi_i}{G\xi_i}.
\]
We sum over $i$ and apply the Cauchy--Schwarz inequality, \eqref{eq:S12} and \eqref{eq:gij}. This gives $T\sum_i\ip{\xi_i}{G\xi_i}\le C_r\,\fs^{1/2}\bigl(\sum_i\ip{\xi_i}{G\xi_i}\bigr)^{1/2}$, that is, $\fs\ge c_r\sum_i\ip{P_iz}{GP_iz}$.
\end{proof}

For $\Lambda\ge2$ let $\Pi$ be the spectral projection of $F$ for the eigenvalues $\ge\Lambda$, and let
\[
 \fL=\sum_iP_i\,(F^{-1}\Pi)\,P_i.
\]
This matrix measures how much of the lines or subspaces lies in the range of $\Pi$. Clearly $0\le\fL\le\frac1\Lambda F$.

\begin{corollary}\label{cor:strong}
Let $\cG$ be positive definite with $n$ identity diagonal blocks of size at most $r$ and $\sigma=\lmin(\cG)\le\frac12$. Then for every $\Lambda\ge2$
\begin{equation}\label{eq:strong}
 1-E\ge\sigma+c_r\,\sigma^2F^{-1}\Bigl(\fL+\frac1nF\Bigr)F^{-1}.
\end{equation}
\end{corollary}

\begin{proof}
We use the notation \eqref{eq:B} and first suppose that $B$ is invertible. Proposition~\ref{prop:strong} for $p_i=b_ib_i^*$ bounds $Tb\,\Gamma b^*$. The last two terms in the minimum are $\ip z{bNb^*z}$, where
\[
 N=T+c_rN_1,\qquad N_1\text{ block diagonal with the blocks }b_i^*(1+bb^*)^{-1}b_i=\bigl(B(1+B)^{-1}\bigr)_{ii}.
\]
The minimum over $z$ is the quadratic form of $\bigl((bNb^*)^{-1}+\kappa\bigr)^{-1}=b(N^{-1}+\kappa B)^{-1}b^*$ with $\kappa=\frac{11}{10}$. Since $\kappa\le\frac1\sigma$ and $TB=\cG-\sigma$,
\[
 \Gamma\ge\bigl(TN^{-1}+\kappa(\cG-\sigma)\bigr)^{-1}\ge\sigma\bigl(\cG-\sigma(1-TN^{-1})\bigr)^{-1}\ge\sigma\,\cG^{-1}+c_r\,\sigma^2\,\cG^{-1}N_1\cG^{-1}.
\]
The last step uses $1-TN^{-1}\ge c_rN_1$ and $(\cG-Z)^{-1}\ge\cG^{-1}+\cG^{-1}Z\cG^{-1}$ for $0\le Z<\cG$. If $B$ is singular, we approximate it as in Section~\ref{sec:gamma}. On the eigenvectors of $\cG$ with eigenvalue at least $\Lambda\ge2$ we have $B\ge1$ and $B(1+B)^{-1}\ge\frac12$. Since $a^*F^{-1}\Pi a$ is the spectral projection of $\cG$ for the eigenvalues $\ge\Lambda$, it follows that $(N_1)_{ii}\ge\frac12a_i^*F^{-1}\Pi a_i$. Moreover $B\le n$, because $\abs{\sum b_ix_i}^2\le n\sum\abs{x_i}^2$, so $B(1+B)^{-1}\ge\frac1{n+1}B$ and $(N_1)_{ii}\ge\frac1{n+1}$. Hence $aN_1a^*\ge\frac14(\fL+\frac1nF)$. Finally $1-E=a\Gamma a^*$ and $a\cG^{-1}=F^{-1}a$ give \eqref{eq:strong}.
\end{proof}

\subsection{Second step: large eigenvalues and commutators}

\begin{proposition}\label{prop:compare}
There are absolute constants $C_1$ and $\Lambda_0$ with the following property. Let $\cG$ be positive definite with identity diagonal blocks of arbitrary sizes, $\Lambda\ge\Lambda_0$, and let $X$ be Hermitian. Then
\begin{equation}\label{eq:compare}
 \abs{\Pi X\Pi}^2\le C_1\Bigl(\abs{(1-\Pi)X\Pi}^2+\tr(XG\fL GX)+\EE\bigl|[DXD,\,U_\pi]\bigr|^2\Bigr).
\end{equation}
\end{proposition}

The idea is to find a matrix $Y$ that depends on the random times in a simple way, such that $\EE\tr(Y^*[DXD,U_\pi])$ can be computed and is close to $\abs{\Pi X\Pi}^2$. The next lemma is needed for the error terms.

\begin{lemma}\label{lem:energy}
$\displaystyle\int_0^1\ip{E(r)y}{FE(r)y}\,dr\le3\abs y^2$ for all $y$.
\end{lemma}

\begin{proof}
Let $S_r^{(i)}$ be the product $S_r$ without the index $i$ and $\zeta_i(r)=\EE\abs{P_iS_r^{(i)}y}^2$. If $t_i\ge r$, then $S_r=S_r^{(i)}$. If $t_i<r$, then $S_ry=S^{(i)}_ry-L\,P_iR_iy$ with a contraction $L$, so $\abs{P_iS_ry}^2\le2\abs{P_iS_r^{(i)}y}^2+2\abs{P_iR_iy}^2$. Hence
\[
 \EE\abs{P_iS_ry}^2\le(1-r)\zeta_i(r)+2r\zeta_i(r)+2\int_0^r\zeta_i(t)\,dt,\qquad\int_0^1\EE\abs{P_iS_ry}^2dr\le\int_0^1(3-r)\,\zeta_i(r)\,dr.
\]
By \eqref{eq:sq}, $\sum_i\int_0^1\zeta_i\le\abs y^2$. The claim follows from $\ip{E(r)y}{FE(r)y}\le\sum_i\EE\abs{P_iS_ry}^2$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:compare}]
Let $\hat X=DXD$, $U=U_\pi$, $\Theta=\Pi\hat X\Pi$ and $\lambda=\frac1{24}$. The matrix $\Pi$ commutes with $F$, $D$ and $G$, and $\norm{D^{-1}\Pi}^2\le1+\frac1\Lambda$. We use the notation $t_i,R_i,L_i$ of Section~\ref{sec:levels} and define
\[
 s_i=D^{-1}Ga_i,\qquad\eta_i(r)=\Theta e^{-\lambda rF}a_i,\qquad Y=\sum_is_i\,\eta_i(t_i)^*.
\]

\emph{The dual vectors.} Since $a$ is square and invertible, $a^*F^{-1}a=1$, and therefore $s_i^*D^{-1}a_j=a_i^*F^{-1}a_j=\delta_{ij}$. Moreover $s_i^*s_i=a_i^*F^{-1}Ga_i\le1$. From $U+1=D^{-1}(1-S_\pi)D^{-1}$ and \eqref{eq:LR} we get
\[
 s_i^*(U+1)=\sum_js_i^*D^{-1}a_ja_j^*R_jD^{-1}=a_i^*R_iD^{-1}.
\]
So $s_i^*(U+1)$ depends only on the factors before $t_i$, and its average for $t_i=r$ is known.

\emph{The norm of $Y$.} The times are independent, so $\EE\abs Y^2\le\sum_i\EE\abs{s_i\eta_i(t_i)^*}^2+\abs{\EE Y}^2$. We have
\[
 \sum_i\int_0^1\abs{\eta_i(r)}^2dr=\int_0^1\tr\bigl(\Theta Fe^{-2\lambda rF}\Theta\bigr)dr\le\frac{\abs\Theta^2}{2\lambda},\qquad\EE Y=\tfrac1\lambda D^{-1}G\bigl(1-e^{-\lambda F}\bigr)\Theta,
\]
and $\norm{D^{-1}G\Pi}\le\frac1\Lambda$. Hence $\EE\abs Y^2\le C\abs\Theta^2$.

\emph{The commutator.} We have $\EE\tr(Y^*[\hat X,U])=\EE\sum_i\tr\bigl(\eta_i(t_i)s_i^*[\hat X,U+1]\bigr)=\Sigma_1-\Sigma_2$ with
\[
 \Sigma_1=\EE\sum_i\tr\bigl(\eta_i(t_i)\,a_i^*GX(1-S_\pi)D^{-1}\bigr),\qquad\Sigma_2=\EE\sum_i\tr\bigl(\eta_i(t_i)\,a_i^*R_iD^{-1}\hat X\bigr),
\]
because $s_i^*\hat X=a_i^*GXD$ and $D(U+1)=(1-S_\pi)D^{-1}$.

\emph{The main term.} The average of $R_i$ for $t_i=r$ is the function $\Phi^{(i)}_\emptyset(r)$ in \eqref{eq:Phi1}, and $\sum_iP_i\Phi^{(i)}_\emptyset(r)=-\dot E(r)$. Integration by parts gives
\begin{equation}\label{eq:Kf}
 \Sigma_2=\tr\bigl(\Theta\,\mathfrak K\,D^{-1}\hat X\bigr),\qquad\mathfrak K=-\int_0^1e^{-\lambda rF}\dot E(r)\,dr=1-e^{-\lambda F}E-\lambda\int_0^1Fe^{-\lambda rF}E(r)\,dr.
\end{equation}
Let $\mathfrak K_1$ be the last term, including the factor $\lambda$. By the Cauchy--Schwarz inequality and Lemma~\ref{lem:energy}
\[
 \abs{\ip x{\mathfrak K_1y}}\le\lambda\Bigl(\int_0^1\ip x{Fe^{-2\lambda rF}x}\,dr\Bigr)^{1/2}\Bigl(\int_0^1\ip{E(r)y}{FE(r)y}\,dr\Bigr)^{1/2}\le\lambda\Bigl(\frac{3}{2\lambda}\Bigr)^{1/2}\abs x\abs y=\tfrac14\abs x\abs y.
\]
In particular $\norm{\mathfrak K}\le\frac94$. We have $\Theta=\Theta\Pi$ and $\hat X\Pi=\Theta+(1-\Pi)\hat X\Pi$, and $D^{-1}(1-\Pi)\hat X\Pi=(1-\Pi)X\Pi D$. Therefore
\[
 \Ree\Sigma_2\ge\tr(\Theta D^{-1}\Theta)-\bigl(e^{-\lambda\Lambda}+\tfrac14\bigr)\norm{D^{-1}\Pi}\abs\Theta^2-\tfrac94\abs\Theta\abs{(1-\Pi)X\Pi}\ge\tfrac7{10}\abs\Theta^2-\tfrac94\abs\Theta\abs{(1-\Pi)X\Pi}
\]
for $\Lambda\ge\Lambda_0$, since $D^{-1}\ge1$.

\emph{The error term.} By \eqref{eq:LR} the average of $1-S_\pi$ for $t_i=r$ is $1-E-Z_i+Z_i(r)$, where $Z_i(r)$ is the average of $L_iP_iR_i$ for $t_i=r$ and $Z_i=\int_0^1Z_i(r)\,dr$. We insert this into $\Sigma_1$ and put $\mathsf E=\int_0^1e^{-\lambda rF}dr=\frac{1-e^{-\lambda F}}{\lambda F}$. The part with $1-E$ is
\[
 \tr\bigl(\Theta\mathsf EFGX(1-E)D^{-1}\bigr),\qquad\text{at most}\quad\frac C\Lambda\abs\Theta\abs{\Pi X}\text{ in absolute value},
\]
because $\norm{\mathsf EFG\Pi}\le\frac1{\lambda\Lambda}$. The two other parts are
\[
 -\EE\sum_i\tr\bigl(\Theta\mathsf EP_iGXL_iP_iR_iD^{-1}\bigr)\qquad\text{and}\qquad\EE\sum_i\tr\bigl(\Theta e^{-\lambda t_iF}P_iGXL_iP_iR_iD^{-1}\bigr).
\]
By \eqref{eq:sq}, $\sum_i\EE\abs{P_iR_iD^{-1}\Theta}^2\le\abs{D^{-1}\Theta}^2\le2\abs\Theta^2$. From $\int_0^1e^{-2\lambda rF}dr\,\Pi\le\frac1{2\lambda}F^{-1}\Pi$ and $\mathsf E^2\Pi\le\frac1{\lambda^2\Lambda}F^{-1}\Pi$ we obtain
\[
 \sum_i\EE\abs{\Pi e^{-\lambda t_iF}P_iGX}^2+\sum_i\abs{\Pi\mathsf EP_iGX}^2\le C\sum_i\tr\bigl(XGP_iF^{-1}\Pi P_iGX\bigr)=C\tr(XG\fL GX).
\]
So the Cauchy--Schwarz inequality bounds these two parts by $C\abs\Theta\,\tr(XG\fL GX)^{1/2}$.

\emph{Conclusion.} From $\Sigma_2=\Sigma_1-\EE\tr(Y^*[\hat X,U])$ and the estimates above,
\[
 \tfrac7{10}\abs\Theta\le C\abs{(1-\Pi)X\Pi}+\frac C\Lambda\abs{\Pi X}+C\tr(XG\fL GX)^{1/2}+C\bigl(\EE\abs{[\hat X,U]}^2\bigr)^{1/2}.
\]
Since $D^2\Pi\ge\frac\Lambda{1+\Lambda}\Pi$, we have $\abs{\Pi X\Pi}\le(1+\frac1\Lambda)\abs\Theta$ and $\abs{\Pi X}\le\abs{\Pi X\Pi}+\abs{(1-\Pi)X\Pi}$. For $\Lambda\ge\Lambda_0$ the term $\frac C\Lambda\abs{\Pi X\Pi}$ can be absorbed on the left, and \eqref{eq:compare} follows.
\end{proof}

\subsection{Third step: proof of Theorem~\ref{thm:cd}(a)}

Let $\Lambda=\frac c\sigma$, where $c\le0.07$ is an absolute constant that is chosen below. We assume that $\sigma$ is so small that $\Lambda\ge\max\{\Lambda_0,100\}$. By \eqref{eq:Gk} and \eqref{eq:strong}, $1-E\ge\frac12\Psi(F)+\frac12\bigl(\sigma+c_r\sigma^2F^{-1}(\fL+\frac1nF)F^{-1}\bigr)$. We insert this into \eqref{eq:HSav}. In the notation of Section~\ref{sec:cd}
\begin{equation}\label{eq:qf}
\begin{split}
 \ip X{(1-\cE)X}-\tau\abs X^2&\ge\sum_{k,l}\mu_{kl}\abs{X_{kl}}^2+c_r(\mathsf q_1+\mathsf q_2)+\tfrac12\,\EE\abs{[DXD,U_\pi]}^2,\\
 \mu_{kl}&=\tfrac12\bigl(G_k\Psi(f_l)+G_l\Psi(f_k)\bigr)+\tfrac12\sigma(G_k+G_l)-\tau,\\
 \mathsf q_1&=\sigma^2\tr\bigl(XGXF^{-1}\fL F^{-1}\bigr)\ge0,\qquad\mathsf q_2=\frac{\sigma^2}n\tr\bigl(XGXF^{-1}\bigr)\ge0.
\end{split}
\end{equation}

\emph{The numbers $\mu_{kl}$.} Let $f_k,f_l<\Lambda$. Since $\Lambda\le\frac L2$ and $\frac{\sigma L}{2(1+\sigma)}\ge\frac13$, \eqref{eq:Psi} gives $\Psi(f)\ge\frac\tau2(1+f)+\frac{f-\sigma}{3(1+f)}$ for $f\le\Lambda$. With $\frac{G_k}{G_l}+\frac{G_l}{G_k}\ge2$ and $\frac1{1+\sigma}-G_k=\frac{(f_k-\sigma)G_k}{1+\sigma}$ we find
\begin{equation}\label{eq:mulow}
 \mu_{kl}\ge\Bigl(\frac{G_l}6-\frac\sigma2\Bigr)G_k(f_k-\sigma)+\Bigl(\frac{G_k}6-\frac\sigma2\Bigr)G_l(f_l-\sigma)\ge\tfrac1{12}G_kG_l\bigl((f_k-\sigma)+(f_l-\sigma)\bigr),
\end{equation}
because $G_k,G_l\ge\frac1{1+\Lambda}\ge6\sigma$. If $f_k<\Lambda\le f_l$, then $\Psi(f_l)\ge\Psi(\Lambda)\ge0.9$ and $G_k\ge\frac{0.99}\Lambda$, so
\begin{equation}\label{eq:mumix}
 \mu_{kl}\ge\frac{0.44}\Lambda-2\sigma=\Bigl(\frac{0.44}c-2\Bigr)\sigma\ge\frac\sigma{4c}.
\end{equation}
If $f_k,f_l\ge\Lambda$, we only use $\mu_{kl}\ge-\tau\ge-2\sigma$. Let $X_{\mathrm m}=(1-\Pi)X\Pi$, $X_{\mathrm h}=\Pi X\Pi$, and let $\mathsf q_0$ be the sum of the terms $\frac1{12}G_kG_l\bigl((f_k-\sigma)+(f_l-\sigma)\bigr)\abs{X_{kl}}^2$ with $f_k,f_l<\Lambda$. Then
\begin{equation}\label{eq:final}
 \ip X{(1-\cE)X}-\tau\abs X^2\ge\mathsf q_0+\frac\sigma{2c}\abs{X_{\mathrm m}}^2-2\sigma\abs{X_{\mathrm h}}^2+c_r(\mathsf q_1+\mathsf q_2)+\tfrac12\,\EE\abs{[DXD,U_\pi]}^2.
\end{equation}

\emph{The term with $\fL$.} In Proposition~\ref{prop:compare} the matrix $\fL$ appears between the factors $G$, but in $\mathsf q_1$ between the factors $\sigma F^{-1}$. We show that
\begin{equation}\label{eq:loc}
 \tr(XG\fL GX)\le4\,\mathsf q_1+\frac{84}\Lambda\,\mathsf q_0+\abs{X_{\mathrm m}}^2+\frac1{\Lambda^2}\abs{X_{\mathrm h}}^2.
\end{equation}
Let $\mathbf e_k$ be the eigenvectors of $F$. The left-hand side is the sum of the numbers $\ip{GX\mathbf e_k}{\fL GX\mathbf e_k}$.

If $f_k\le1$, we write $G=\frac\sigma{1+\sigma}F^{-1}+W$ with $W=\frac1{1+\sigma}(F-\sigma)F^{-1}G$. Since $G_k\ge\frac12$, the part with $F^{-1}$ contributes at most $2\sigma^2\ip{F^{-1}X\mathbf e_k}{\fL F^{-1}X\mathbf e_k}\le4\sigma^2G_k\ip{F^{-1}X\mathbf e_k}{\fL F^{-1}X\mathbf e_k}$, and the sum over $k$ is at most $4\,\mathsf q_1$. For the other part we use $\fL\le\frac1\Lambda F$. It contributes at most $\frac2\Lambda\sum_l(f_l-\sigma)G_l^2\abs{X_{kl}}^2$. If $f_k>1$, then $\fL\le\frac1\Lambda F$ gives the bound $\frac1\Lambda\sum_lf_lG_l^2\abs{X_{kl}}^2$.

For $f_l<\Lambda$ and $f_k\le1$ we have $(f_l-\sigma)G_l^2\le2(f_l-\sigma)G_kG_l$. For $f_l<\Lambda$ and $1<f_k<\Lambda$ we have $f_lG_l^2\le G_l\le3G_kG_l(f_k-\sigma)$. So the terms with $f_k,f_l<\Lambda$ are at most $\frac{48+36}\Lambda\,\mathsf q_0$. For $f_l\ge\Lambda$ we have $(f_l-\sigma)G_l^2\le f_lG_l^2\le\frac1\Lambda$, and always $f_lG_l^2\le\frac14$. So the remaining terms are at most $\frac1\Lambda\abs{X_{\mathrm m}}^2+\frac1{\Lambda^2}\abs{X_{\mathrm h}}^2$. This proves \eqref{eq:loc}.

\emph{Conclusion.} We insert \eqref{eq:loc} into \eqref{eq:compare}. If $C_1\le\frac12\Lambda^2$, then
\[
 \abs{X_{\mathrm h}}^2\le2C_1\Bigl(2\abs{X_{\mathrm m}}^2+4\,\mathsf q_1+\frac{84}\Lambda\mathsf q_0+\EE\abs{[DXD,U_\pi]}^2\Bigr).
\]
Now let $c=\min\{0.07,\frac1{48C_1}\}$. Then $3\sigma\abs{X_{\mathrm h}}^2$ is at most
\[
 \frac\sigma{4c}\abs{X_{\mathrm m}}^2+24C_1\sigma\,\mathsf q_1+\frac{504\,C_1\sigma^2}c\,\mathsf q_0+6C_1\sigma\,\EE\abs{[DXD,U_\pi]}^2.
\]
If $\sigma\le\sigma_r$ with a sufficiently small $\sigma_r$, then $24C_1\sigma\le c_r$, $504C_1\sigma^2\le\frac c2$ and $6C_1\sigma\le\frac12$. We insert this into \eqref{eq:final} and obtain
\begin{equation}\label{eq:surplus}
 \ip X{(1-\cE)X}-\tau\abs X^2\ge\tfrac12\mathsf q_0+c_r\,\mathsf q_2+\frac\sigma{4c}\abs{X_{\mathrm m}}^2+\sigma\abs{X_{\mathrm h}}^2.
\end{equation}
It remains to show that the first two terms are at least $\frac{c_r\sigma}n$ times the sum of $\abs{X_{kl}}^2$ over $f_k,f_l<\Lambda$, with another constant $c_r$. If $f_k,f_l\le2\sigma$, then the coefficient of $\abs{X_{kl}}^2$ in $\mathsf q_2$ is
\[
 \frac{\sigma^2}{2n}\Bigl(\frac{G_k}{f_l}+\frac{G_l}{f_k}\Bigr)\ge\frac\sigma{4n}.
\]
If $f_k\ge f_l$ and $2\sigma<f_k<\Lambda$, then the coefficient in $\mathsf q_0$ is at least $\frac1{12}G_k^2(f_k-\sigma)\ge\frac1{24}\cdot\frac{f_k}{(1+f_k)^2}$. This is at least $\frac\sigma{48}$ for $f_k\le1$ and at least $\frac1{96f_k}\ge\frac1{96n}$ for $f_k\ge1$, because $\lmax(F)=\lmax(\cG)\le n$. Therefore
\[
 \ip X{(1-\cE)X}\ge\Bigl(\tau+\frac{c_r\sigma}n\Bigr)\abs X^2,
\]
and Lemma~\ref{lem:R} gives $R(\cG)\le\frac{1-\sigma}{1+\sigma}-\frac{c_r\sigma}n$.\qed
\section{Powers of the average}\label{sec:powers}

For independent sampling the average of the products of $n$ factors is $(1-F/n)^n$. Recht and R\'e \cite{RR} proposed the inequality $\norm E\le\norm{(1-F/n)^n}$, and Sun, Luo and Ye \cite[Conjecture 3.1]{SLY} conjectured the operator inequality
\begin{equation}\label{eq:power}
 E\le\Bigl(1-\frac Fn\Bigr)^n
\end{equation}
for all orthogonal projections. Counterexamples to \eqref{eq:power} were found in the project \cite{TR}: with $1-P_i$ of rank one for odd $n$, with three blocks of size two, and with $200$ linearly independent lines. The following example has six planes in $\C^3$ and violates also the inequality for the norms, see Figure~\ref{fig:octa}.

\begin{proposition}\label{prop:octa}
There are orthogonal projections $P_1,\dots,P_6$ of rank two on $\C^3$ with
\[
 E=\frac1{720}\qquad\text{and}\qquad\Bigl(1-\frac F6\Bigr)^6=\frac1{729}.
\]
\end{proposition}

\begin{proof}
Unit vectors $u\in\C^2$, up to phases, correspond to points $\hat u$ of the sphere $S^2$, and $\abs{\ip u{u'}}^2=\frac12(1+\hat u\cdot\hat u')$. Let $u_1,\dots,u_6$ correspond to the vertices of a regular octahedron. The symmetric square of $\C^2$ is a space $\cH$ of dimension $3$, and it contains the unit vectors $u_i\otimes u_i$. Let $Q_i$ be the projection onto $u_i\otimes u_i$ and $P_i=1-Q_i$.

The rotation group of the octahedron acts irreducibly on $\cH$ and permutes the projections $Q_i$. So $\sum Q_i$ and $E$ are multiples of the identity, and the traces determine them. We get $\sum Q_i=2$, $F=4$ and $(1-F/6)^6=3^{-6}$. For an order $i_1,\dots,i_6$ with $i_7=i_1$,
\[
 \tr Q_{i_1}Q_{i_2}\cdots Q_{i_6}=\Bigl(\prod_{k=1}^6\ip{u_{i_k}}{u_{i_{k+1}}}\Bigr)^2.
\]
If two neighbours in the cyclic order are opposite vertices, then the product is zero. Otherwise the order is a Hamiltonian cycle of the octahedron. All six factors have modulus $\frac1{\sqrt2}$, and the phase of the product is up to sign half the enclosed spherical area modulo $2\pi$. To see this directly, for an oriented face the three rank-one projections $(1+\hat u\cdot\sigma)/2$ in the Pauli basis have product of trace $(1\pm \mathrm i)/4$ by multiplication. All equally oriented faces have the same sign. Multiply around the faces on one side, where internal edges contribute positive squared moduli. The cycle divides the sphere into two triangulated hexagons without interior vertices, so each side consists of $4$ of the $8$ faces and has the area $2\pi$. Hence the trace is $(2^{-3}e^{\pm\pi\mathrm i})^2=\frac1{64}$. The number of directed Hamiltonian cycles is $5!-3\cdot2\cdot4!+3\cdot4\cdot3!-8\cdot2!=32$ by excluding the three pairs of opposites, and each of them belongs to $6$ orders. Therefore
\[
 \tr E=\frac{32\cdot6}{720}\cdot\frac1{64}=\frac1{240},\qquad E=\frac1{720}.\qedhere
\]
\end{proof}

\begin{figure}[t]
\centering
\input{fig_octa.tex}
\caption{Left, a Hamiltonian cycle on the octahedron. It separates four faces from the other four, so it encloses half of the sphere, and the product of the six projections has a positive trace. Right, the same cycle in the plane. Every order that follows edges contributes $\frac1{64}$ to the trace, and all other orders contribute $0$.}\label{fig:octa}
\end{figure}

For coordinate descent the lines are linearly independent. Also in this case \eqref{eq:power} fails.

\begin{proposition}\label{prop:power}
For every $n\ge7$ there are linearly independent unit vectors $a_1,\dots,a_n\in\R^n$ for which $P_i=a_ia_i^*$ violate \eqref{eq:power}.
\end{proposition}

\begin{proof}
Let $p,q\in\R^2$ be unit vectors with $\ip pq^2=c=\frac1{16}$, and let $z\in\R^2$ be a unit vector orthogonal to $p$. Let $Q_i=pp^*$ for $i\le n-2$, $Q_i=qq^*$ for $i\ge n-1$ and $P_i=1-Q_i$. Since $pp^*z=0$, only the orders that begin and end with one of the last two indices contribute to $\ip z{Ez}$. Their proportion is $\frac2{n(n-1)}$, and their product is $qq^*(pp^*)^{n-2}qq^*=c\,qq^*$. With $\ip qz^2=1-c$ we get
\[
 \ip z{Ez}=\frac{2c(1-c)}{n(n-1)}.
\]
On the other side $\ip z{(1-F/n)^nz}$ is the average of $\ip z{wz}$ over the products $w$ of $n$ independent factors that are $qq^*$ with probability $x=\frac2n$ and $pp^*$ otherwise. The first and the last factor must be $qq^*$. If the $n-2$ factors between them contain $r$ maximal runs of $pp^*$, then $w=c^r\,qq^*$. Hence
\[
 \Bigl\langle z,\Bigl(1-\frac Fn\Bigr)^nz\Bigr\rangle=\frac{4(1-c)}{n^2}\,\EE c^r,
\]
and $z$ violates \eqref{eq:power} if and only if $\EE c^{r-1}<\frac n{2(n-1)}$. Let $\rho_r$ be the probability of $r$ runs. For $n=7$ a count of the words of five letters gives $7^5(\rho_0,\rho_1,\rho_2,\rho_3)=(32,8325,7950,500)$ and
\[
 \EE c^{r-1}=16\rho_0+\rho_1+\tfrac1{16}\rho_2+\tfrac1{256}\rho_3=0.5554\ldots<\tfrac7{12}.
\]
For $n\ge8$ we use
\[
 \rho_1=\sum_{j=0}^{n-3}(j+1)x^j(1-x)^{n-2-j}\le\frac{(1-x)^n}{(1-2x)^2},\qquad\EE c^{r-1}\le16x^{n-2}+\tfrac{15}{16}\rho_1+\tfrac1{16}.
\]
For $n=8$ the last bound is less than $0.45$. For $n\ge9$ we insert $(1-\frac2n)^n<e^{-2}$. The resulting bound decreases with $n$ and is less than $0.48$ for $n=9$. So $\EE c^{r-1}<\frac12$ for all $n\ge8$.

It remains to make the lines independent. We regard $\R^2$ as a subspace of $\R^n$, write $P_i=a_ia_i^*$ with unit vectors $a_i\in\R^2$, and let $b_1,\dots,b_n$ be an orthonormal basis of $\R^n$. The vectors $a_i+\delta b_i$ are linearly independent for all but finitely many $\delta$. As $\delta\to0$ the projections onto their lines tend to $P_i$. Both sides of \eqref{eq:power} are continuous, so $z$ violates it for small $\delta>0$ after normalizing the perturbed vectors.
\end{proof}

These examples do not affect Corollary~\ref{cor:ind}, which compares the rates of the two methods for each matrix. Theorem~\ref{thm:cd} determines the worst rate over all dimensions. For a fixed dimension one can ask for the worst matrix. All local maxima of $R(\cG)$ that we found numerically for $n\le6$ and prescribed $\lmin(\cG)$ were equicorrelation matrices.

\begin{question}\label{q:equi}
Let $n\ge2$ and $0<\sigma<1$. Is
\[
 R(\cG)\le R\bigl(\sigma+(1-\sigma)J_n\bigr)
\]
for every positive definite $n\times n$ matrix $\cG$ with diagonal entries $1$ and $\lmin(\cG)=\sigma$?
\end{question}

\appendix
\section{The program for Proposition~\ref{prop:band}}\label{app:program}

The source includes \texttt{check\_band.py}, reproduced below. Run it with Python~3. The five lines of output give the numbers $1,2,1,1,4$ of Bernstein intervals and the comparison indices in Table~\ref{tab:band}, in table order. No floating point arithmetic enters the test.

Use the unnormalized bases of \eqref{eq:legendre}. The functions \texttt{column}, \texttt{volt} and \texttt{boundary} give respectively the local terms including reflection, the integral terms and the remaining products of linear functionals. The latter include the squares added in \eqref{eq:plus}. The function \texttt{positive} eliminates positive pivots by congruence. In \texttt{final} we round each entry to a nearest multiple of $2^{-84}$ and add or subtract the block dimension times $2^{-84}$ on the diagonal. This dominates the rounding error in operator norm by the row sum bound.
\medskip
{\footnotesize
\begin{Verbatim}
"""Rational verification of the five forms. Run python3 check_band.py.
All polynomials below have degree at most three. Matrices are unscaled.
"""
from fractions import Fraction as Q
from functools import lru_cache
from math import comb

def require(ok):
    if not ok:
        raise ArithmeticError("certificate failed")

def positive(A, B=None):
    # LDL by congruence. If given B, eliminate A in the joint matrix.
    if B is not None:
        C, D = B
        A = [a+c for a,c in zip(A,C)]+[list(c)+d for c,d in zip(zip(*C),D)]
    steps = len(A) if B is None else len(C)
    for _ in range(steps):
        if A[0][0] <= 0:
            return False
        v = [x/A[0][0] for x in A[0][1:]]
        A = [[x-u*r[0] for u,x in zip(v,r[1:])] for r in A[1:]]
    return True if B is None else A

def basis(k):
    return {k: Q(1)}

def linear(*pairs):
    out = {}
    for a, f in pairs:
        for k,x in f.items():
            out[k] = out.get(k,0) + a*x
    return {k:x for k,x in out.items() if x}

def shift(f, t=0):
    terms = [(Q(1,2),f)]
    for i,x in f.items():
        v = x/(4*i+2+4*t)
        terms.append(((i+1)*v,basis(i+1)))
        if i:
            terms.append(((i+2*t)*v,basis(i-1)))
    return linear(*terms)

def integral(f):
    terms = []
    for i,x in f.items():
        terms += [(x/(4*i+2),basis(i+1)),
                  ((-1 if i else 1)*x/(4*i+2),basis(abs(i-1) if i else 0))]
    return linear(*terms)

def dot(a,b):
    return sum((x*b.get(j,0)/(2*j+1) for j,x in a.items()),Q(0))

def mul(poly,f,t=0):
    out = {}
    for v in poly[::-1]:
        out = linear((v,f),(1,shift(out,t)))
    return out

def val(poly,s):
    return sum(x*s**i for i,x in enumerate(poly))

def lin(*parts):
    return [sum(a*p[i] for a,p in parts if i<len(p)) for i in range(4)]

def pol(*numbers):
    return list(map(Q,numbers))

r = [pol('.12','2.3','-.57'),pol('.75','-1.30','1.20')]
a = pol('.725','-.475','.6')
b = pol('.9','-.15')
w = pol(0,1,-1)
mu, nu, t = pol('2.05','-1.2','.75')
def between(p,q):  # -[s p + (1-s) q]/2
    return lin((Q(-1,2),[0]+p),(Q(-1,2),q),(Q(1,2),[0]+q))

# A11, A12, A22, reflection of the last variable
forms = {
 '0': (pol('.45','.83'),None,None,[-t]),
 'K': (r[1],None,None,[Q(0)]),
 '1': (r[0],lin((Q(-1,2),r[0]),(Q(-1,2),r[1])),pol('2.85'),[t]),
 '2': (lin((Q(1,2),r[1])),between(r[1],a),
       pol('.3625','2.05','-1.3875','-.60'),lin((-t,w))),
 '3': (lin((Q(1,3),a)),between(a,b),
       pol('.9','-.075','-.075'),lin((t,w)))
}

def lower_bound(label, margin):
    u,v,z,h = forms[label]
    def matrix(x):
        A,B = val(u,x)-margin,val(u,1-x)-margin
        y = val(h,x)
        if v is None:
            return [[A,y],[y,B]]
        m,n = val(v,x),val(v,1-x)
        return [[A,m,0,0],[m,val(z,x)-margin,0,y],
                [0,0,B,n],[0,y,n,val(z,1-x)-margin]]
    # Cubic Bernstein matrices recovered at 0,1/3,2/3,1.
    def test(left,right,depth):
        mats = [matrix(left+(right-left)*j/3) for j in range(4)]
        for coeff in [(1,0,0,0),(-5,18,-9,2),(2,-9,18,-5),(0,0,0,1)]:
            M = [[sum(q*x for q,x in zip(coeff,p)) for p in zip(*rows)]
                 for rows in zip(*mats)]
            if not positive(M):
                require(depth < 16)
                mid = (left+right)/2
                return test(left,mid,depth+1)+test(mid,right,depth+1)
        return 1
    return test(Q(0),Q(1),0)

# Upper triangle c + d*t + e*s. Lower triangle has the same convention.
tri = [(pol('2.7','-2.14','-2.2'),pol('1.1','-3.8','-.8')),
       (pol('4.4','-6','2.4'),pol('2.2','-2.4','-2.4'))]
def V(i,f):
    (c,d,e),(u,v,x) = tri[i]
    return linear((1,integral(mul([u-c,v-d],f))),
                  (x-e,shift(integral(f))),
                  (1,mul([dot(mul([c,d],f),basis(0)),e*f.get(0,0)],basis(0))))

def h(k):
    return Q((k+1)*(k+2),4*(2*k+3))

def weighted(k):
    return {k:h(k),k+2:-h(k)}

@lru_cache(64)
def primitive(k,n):
    # Integrate t^n q_k by parts, in ordinary shifted Legendre coordinates.
    f = basis(k+1)
    if n==2:
        f = shift(f)
    return linear((Q(1,2),shift(f)),(Q(-n,2),integral(f)))

@lru_cache(128)
def op(label,j,k):
    f = basis(k)
    if label=='K':
        return V(1,f)
    if label=='1':
        return V(0,f) if not j else linear((-1,V(0,f)),(-1,V(1,f)))
    if not j:
        return linear((Q(1,2),V(1,f)))
    g = shift(f)
    y = linear((1,f),(-1,g))
    q = integral(g)
    return linear((-1,V(1,g)),(-mu*y.get(0,0),basis(0)),(mu,integral(y)),
                  (-nu,q),(nu,shift(q)))

def volt(label,i,l,j,k):
    if i or label=='0':
        return Q(0)
    if label!='3':
        return op(label,j,k).get(l,Q(0))/(2*l+1)
    g = primitive(l,1)
    if j:
        return -mu*dot(g,weighted(k))-nu*dot(weighted(l),primitive(k,2))
    # Divide the primitive by s^2. Only the leading coefficient contributes.
    diag = g.get(l,Q(0))/(l+2) if l==k else Q(0)
    return (mu*diag+nu*dot(g,primitive(k,1)))/6

@lru_cache(128)
def column(label,i,j,k):
    u,v,z,tau = forms[label]
    poly = (u,v,z)[i+j]
    if i==j==int(v is not None):
        poly = lin((1,poly),((-1)**k,tau))
    return mul(poly,basis(k),int(label=='3'))

def moments(p,k):
    return mul(p,basis(0)).get(k,Q(0))/(2*k+1)

def low(label,i,k):
    # Coordinates of the linear functionals occurring in the boundary terms.
    X,Y = int(i==-1),int(i==-2)
    g = int(i==k==0)
    q = moments(pol('1.285','-.70','.195'),k)
    if label=='0':
        return [X,Y,g,X-q,moments(pol('.3','-3.8'),k),
                moments(pol('2.7','-2.14'),k)]
    if label=='1':
        return [X,g,q if i==0 else -q,
                moments(pol('-.2','-2.4'),k) if i==1 else 0]
    if label=='2':
        return [g,moments(pol(0,1),k) if i==1 else 0]
    return []

def boundary(label,p,q):
    terms = {
       '0': [(0,0,'1.94'),(1,1,'.925'),(0,1,'-.25'),(2,2,'1.5'),
             (3,3,'-10/11'),(1,4,1),(0,5,-1)],
       '1': [(0,0,'.325'),(1,1,1),(2,2,-1),(0,3,1)],
       '2': [(0,0,1),(1,1,'-.6')]
    }
    return sum((Q(c)*(p[i]*q[j]+p[j]*q[i])/2
                for i,j,c in terms.get(label,[])),Q(0))

def check(label,K,eps,extra,m):
    cells = lower_bound(label,eps+extra+m)
    dim = 1 if label in ('0','K') else 2
    def weight(l):
        return h(l) if label=='3' else Q(1,2*l+1)
    def entry(x,y,upper):
        i,l = x
        j,k = y
        value = Q(0)
        if not upper and max(l,k)<=2:
            value += boundary(label,low(label,i,l),low(label,j,k))
        if min(i,j)<0 or abs(k-l)>3:
            return value
        value += weight(l)*column(label,i,j,k).get(l,0)
        if not upper and max(k,l)<K:
            value += (volt(label,i,l,j,k)+volt(label,j,k,i,l))/2
        if x==y:
            value -= weight(l)*(m+(eps+extra if upper else eps*(k>=K-4)))
        return value

    def final(upper):
        for b0 in range(0,K+5,4):
            I = [(i,k) for k in range(b0,b0+4) for i in range(dim)]
            if not b0 and not upper:
                I += [(-j-1,-1) for j in range({'0':2,'1':1}.get(label,0))]
            D = [[entry(x,y,upper) for y in I] for x in I]
            require(D==list(map(list,zip(*D))))
            if b0:
                C = [[entry(x,y,upper) for y in I] for x in old]
                D = positive(S,(C,D))
                require(D is not False)
            scale = 2**84
            S = [[Q(round(x*scale)+(i==j)*(1 if upper else -1)*len(I),scale)
                  for j,x in enumerate(row)] for i,row in enumerate(D)]
            old = I
        require(positive(S))
        return S
    left,right = final(False),final(True)
    require(positive([[x-y for x,y in zip(a,b)] for a,b in zip(left,right)]))
    print(label,'Bernstein intervals',cells,'comparison mode',K+4,flush=True)

if __name__=='__main__':
    for label,K,cost,delta,target in [
        ('0',8,'0','.005','0'), ('K',100,'.06741','.05','.2'),
        ('1',420,'.02835','.01','.0005'), ('2',2000,'.00325','.0015','.0005'),
        ('3',1000,'.00184','.002','.0005')]:
        check(label,K,Q(cost),Q(delta),Q(target))
\end{Verbatim}}

\section*{Acknowledgment}
AI assistance contributed to the mathematical analysis, drafting and revision of this paper.

\end{document}

%% file: fig_worst.tex
\begin{tikzpicture}
\node[anchor=south west,inner sep=0] (im) at (0,0) {\includegraphics[width=\textwidth]{worst.pdf}};
\begin{scope}[x={(im.south east)},y={(im.north west)},every node/.style={font=\small,inner sep=1pt}]
\node[anchor=north,font=\footnotesize] at (0.0450,0.0820) {$0$};
\node[anchor=north,font=\footnotesize] at (0.2675,0.0820) {$\frac12$};
\node[anchor=north,font=\footnotesize] at (0.4900,0.0820) {$1$};
\node[anchor=north,font=\footnotesize] at (0.4010,0.0790) {$\sigma$};
\node[anchor=north,font=\footnotesize] at (0.5550,0.0820) {$0$};
\node[anchor=north,font=\footnotesize] at (0.7725,0.0820) {$\frac12$};
\node[anchor=north,font=\footnotesize] at (0.9900,0.0820) {$1$};
\node[anchor=north,font=\footnotesize] at (0.9030,0.0790) {$\sigma$};
\node[anchor=east,font=\footnotesize] at (0.0370,0.1050) {$0$};
\node[anchor=east,font=\footnotesize] at (0.0370,0.5094) {$\frac12$};
\node[anchor=east,font=\footnotesize] at (0.0370,0.9138) {$1$};
\node[anchor=east,font=\footnotesize] at (0.5470,0.2196) {$0.4$};
\node[anchor=east,font=\footnotesize] at (0.5470,0.4487) {$0.6$};
\node[anchor=east,font=\footnotesize] at (0.5470,0.6779) {$0.8$};
\node[anchor=east,font=\footnotesize] at (0.5470,0.9071) {$1$};
\node[anchor=south,font=\small] at (0.2675,0.9420) {\textbf{coordinate descent}: $R(\mathcal G)$};
\node[anchor=south,font=\small] at (0.7725,0.9420) {\textbf{ADMM}: $\rho(M)$};
\node[anchor=east,font=\small,fill=white,inner sep=2pt] at (0.1941,0.3476) {$\dfrac{1-\sigma}{1+\sigma}$};
\draw[color={rgb,255:red,11;green,47;blue,92},line width=.5pt] (0.1981,0.3719) -- (0.2439,0.4164);
\node[anchor=north east,font=\footnotesize] at (0.4833,0.5014) {$1-\min\{\sigma,\frac12\}$ \cite{LiSun}};
\node[anchor=south west,font=\footnotesize] at (0.4010,0.2930) {{\color[HTML]{C2500F}$e^{-2\sigma}$}};
\node[anchor=east,font=\footnotesize,fill={rgb,255:red,227;green,230;blue,234}] at (0.4766,0.7844) {excluded by Theorem~\ref{thm:cd}(c)};
\node[anchor=north east,font=\scriptsize,fill=white,inner sep=.6pt] at (0.1006,0.5256) {{\color[HTML]{1B5FB0}$n=2$}};
\node[anchor=south east,font=\footnotesize] at (0.9835,0.8285) {$\rho_*=0.9209\ldots$};
\node[anchor=south,font=\footnotesize,fill=white] at (0.9400,0.4396) {$1-\frac\sigma2$};
\node[anchor=south,font=\scriptsize] at (0.8399,0.5702) {{\color[HTML]{1B5FB0}$n=4$}};
\node[anchor=south east,font=\scriptsize] at (0.8834,0.6722) {{\color[HTML]{1B5FB0}$n=10$}};
\node[anchor=east,font=\scriptsize] at (0.9704,0.7490) {{\color[HTML]{1B5FB0}$n=100$}};
\end{scope}
\end{tikzpicture}

%% file: fig_spectrum.tex
\begin{tikzpicture}
\node[anchor=south west,inner sep=0] (im) at (0,0) {\includegraphics[width=\textwidth]{spectrum.pdf}};
\begin{scope}[x={(im.south east)},y={(im.north west)},every node/.style={font=\small,inner sep=1pt}]
\node[anchor=north,font=\footnotesize] at (0.0620,0.0850) {$0$};
\node[anchor=north,font=\footnotesize] at (0.2162,0.0850) {$1$};
\node[anchor=north,font=\footnotesize] at (0.3703,0.0850) {$2$};
\node[anchor=north,font=\footnotesize] at (0.5245,0.0850) {$3$};
\node[anchor=north,font=\footnotesize] at (0.6787,0.0850) {$4$};
\node[anchor=north,font=\footnotesize] at (0.8328,0.0850) {$5$};
\node[anchor=east,font=\footnotesize] at (0.0540,0.3798) {$0$};
\node[anchor=east,font=\footnotesize] at (0.0540,0.6774) {$\frac12$};
\node[anchor=east,font=\footnotesize] at (0.0540,0.9750) {$1$};
\node[anchor=north east,font=\footnotesize] at (0.9870,0.0820) {$f$};
\node[anchor=south west,font=\footnotesize] at (0.6201,0.5494) {$\dfrac{10+f}{10+11f}$};
\node[anchor=center,font=\footnotesize,fill={rgb,255:red,227;green,230;blue,234}] at (0.4813,0.1387) {$(1+\mu_*,-s_*)$};
\node[anchor=center,font=\footnotesize,fill={rgb,255:red,227;green,230;blue,234}] at (0.1391,0.3917) {$e(f)$};
\node[anchor=east,font=\footnotesize,fill={rgb,255:red,227;green,230;blue,234}] at (0.9793,0.1387) {{\color[HTML]{C2500F}$-\frac13$ \cite{SLY}}};
\node[anchor=center,font=\scriptsize] at (0.4906,0.3054) {{\color[HTML]{C2500F}$n=3$}};
\node[anchor=center,font=\scriptsize] at (0.9022,0.3095) {{\color[HTML]{C2500F}$n=6$}};
\node[anchor=center,font=\scriptsize] at (0.9022,0.2399) {{\color[HTML]{C2500F}$n=20$}};
\end{scope}
\end{tikzpicture}

%% file: fig_levels.tex
\begin{tikzpicture}[x=1cm,y=1cm,>={Stealth[length=4.5pt]},every node/.style={font=\small}]
\definecolor{lvB}{HTML}{257DE0}\definecolor{lvO}{HTML}{C2500F}\definecolor{lvD}{HTML}{0B2F5C}
\foreach \x/\t/\n in {0/$v$/a,4.1/$\varphi_i$/b,8.2/$\varphi_{ij}$/c,12.3/$\varphi_{ijk}$/d}{\node[circle,draw=lvD,line width=.7pt,minimum size=.98cm,inner sep=0pt,fill=lvB!7] (\n) at (\x,0) {\t};}
\foreach \p/\q/\u in {a/b/$P_i$,b/c/$P_j$,c/d/$P_k$}{\draw[->,lvB,line width=.9pt] (\p) to[bend left=16] node[above,inner sep=2pt] {\u} (\q); \draw[->,lvO,line width=.9pt] (\q) to[bend left=16] node[below,inner sep=2pt] {$-$\,\u} (\p);}
\node at (13.35,0) {$\cdots$};
\node[anchor=east,font=\footnotesize] at (-.95,-1.0) {sign in \eqref{eq:alternating}};
\foreach \x/\u in {0/$+$,4.1/$-$,8.2/$+$,12.3/$-$}{\node at (\x,-1.0) {\u};}
\foreach \x in {0,4.1,8.2,12.3}{\draw[black!55,line width=.6pt] (\x-1.35,-1.95) -- (\x+1.35,-1.95);\draw[black!55,line width=.6pt] (\x-1.35,-2.04) -- (\x-1.35,-1.86) (\x+1.35,-2.04) -- (\x+1.35,-1.86);\node[font=\scriptsize,below=1pt] at (\x-1.35,-2.03) {$0$};\node[font=\scriptsize,below=1pt] at (\x+1.35,-2.03) {$s$};}
\foreach \x in {-1.0,-.45,-.2,.5,.95}{\draw[black,line width=1.1pt] (\x,-2.09) -- (\x,-1.81);}
\foreach \x in {-1.0,-.45,.5,.95}{\draw[black,line width=1.1pt] (4.1+\x,-2.09) -- (4.1+\x,-1.81);}
\foreach \x in {-1.0,.5,.95}{\draw[black,line width=1.1pt] (8.2+\x,-2.09) -- (8.2+\x,-1.81);}
\foreach \x in {-1.0,.95}{\draw[black,line width=1.1pt] (12.3+\x,-2.09) -- (12.3+\x,-1.81);}
\foreach \x/\t in {3.9/$P_i$,8.0/$P_i$,7.75/$P_j$,12.1/$P_i$,11.85/$P_j$,12.8/$P_k$}{\draw[lvB,line width=1.8pt] (\x,-2.15) -- (\x,-1.75);}
\node[lvB,font=\footnotesize,above] at (3.9,-1.78) {$P_i$};
\node[lvB,font=\footnotesize,above] at (7.62,-1.78) {$P_j$};\node[lvB,font=\footnotesize,above] at (8.08,-1.78) {$P_i$};
\node[lvB,font=\footnotesize,above] at (11.72,-1.78) {$P_j$};\node[lvB,font=\footnotesize,above] at (12.18,-1.78) {$P_i$};\node[lvB,font=\footnotesize,above] at (12.8,-1.78) {$P_k$};
\end{tikzpicture}

%% file: fig_blocks.tex
\begin{tikzpicture}[x=1cm,y=1cm,>={Stealth[length=4.5pt]},every node/.style={font=\small}]
\definecolor{bB}{HTML}{257DE0}\definecolor{bO}{HTML}{C2500F}\definecolor{bD}{HTML}{0B2F5C}
\fill[bB!22] (0,1.7) rectangle (3.9,5.6);
\fill[bB!9] (3.9,1.7) rectangle (6.1,5.6);\fill[bB!9] (0,0) rectangle (3.9,1.7);
\fill[bO!26] (3.9,0) rectangle (6.1,1.7);
\draw[bD,line width=.8pt] (0,0) rectangle (6.1,5.6);\draw[bD,line width=.5pt] (3.9,0) -- (3.9,5.6) (0,1.7) -- (6.1,1.7);
\node[align=center] at (1.95,3.65) {$\mu_{kl}\ge\frac1{12}G_kG_l\bigl((f_k-\sigma)$\\[2pt]$\qquad\qquad{}+(f_l-\sigma)\bigr)$};
\node[align=center] at (5.0,3.65) {$\mu_{kl}\ge\dfrac{\sigma}{4c}$};\node at (1.95,.85) {$\mu_{kl}\ge\dfrac{\sigma}{4c}$};
\node[bO] at (5.0,.85) {$\mu_{kl}\ge-2\sigma$};
\draw[->,black!60,line width=.6pt] (0,5.95) -- (6.25,5.95);\node[anchor=south,font=\footnotesize] at (0.05,5.98) {$\sigma$};\node[anchor=south,font=\footnotesize] at (3.9,5.98) {$\Lambda=c/\sigma$};\node[anchor=west,font=\footnotesize] at (6.25,5.95) {$f_l$};
\draw[black!60,line width=.6pt] (3.9,5.86) -- (3.9,6.04);
\draw[->,black!60,line width=.6pt] (-.35,5.6) -- (-.35,-.15);\node[anchor=north,font=\footnotesize] at (-.35,-.15) {$f_k$};\draw[black!60,line width=.6pt] (-.44,1.7) -- (-.26,1.7);\node[anchor=east,font=\footnotesize] at (-.45,1.7) {$\Lambda$};
\node[anchor=west,align=left] (t0) at (7.05,5.05) {$\abs{\Pi X\Pi}^2\le C_1\bigl(\,\cdot\,\bigr)$ with three terms, \eqref{eq:compare}:};
\node[anchor=west,draw=bB!70,fill=bB!9,rounded corners=2pt,inner sep=5pt,align=left] (t1) at (7.25,3.95) {$\abs{(1-\Pi)X\Pi}^2$\\[1pt]{\footnotesize controlled by the mixed blocks}};
\node[anchor=west,draw=bB!70,fill=bB!22,rounded corners=2pt,inner sep=5pt,align=left] (t2) at (7.25,2.5) {$\tr(XG\,\mathfrak L\,GX)$\\[1pt]{\footnotesize controlled by the stronger bound \eqref{eq:strong} for $E$}};
\node[anchor=west,draw=black!45,rounded corners=2pt,inner sep=5pt,align=left] (t3) at (7.25,1.05) {$\EE\bigl|[DXD,U_\pi]\bigr|^2$\\[1pt]{\footnotesize the positive term in the identity \eqref{eq:HSav}}};
\draw[->,bO,line width=.8pt] (6.1,.95) .. controls (6.8,1.3) and (6.35,4.6) .. (t0.west);
\end{tikzpicture}

%% file: fig_octa.tex
\begin{tikzpicture}
\node[anchor=south west,inner sep=0] (im) at (0,0) {\includegraphics[width=.88\textwidth]{octa.pdf}};
\begin{scope}[x={(im.south east)},y={(im.north west)},every node/.style={font=\small,inner sep=1pt}]
\node[anchor=center,font=\footnotesize] at (0.1379,0.3624) {$u_1$};
\node[anchor=center,font=\footnotesize] at (0.7873,0.4481) {$u_1$};
\node[anchor=center,font=\footnotesize] at (0.3950,0.4184) {$u_2$};
\node[anchor=center,font=\footnotesize] at (0.7550,0.8495) {$u_2$};
\node[anchor=center,font=\footnotesize] at (0.2400,0.8793) {$u_3$};
\node[anchor=center,font=\footnotesize] at (0.7227,0.4481) {$u_3$};
\node[anchor=center,font=\footnotesize] at (0.3421,0.6376) {{\color{black!55}$u_4$}};
\node[anchor=center,font=\footnotesize] at (0.5847,0.1844) {$u_4$};
\node[anchor=center,font=\footnotesize] at (0.0850,0.5816) {{\color{black!55}$u_5$}};
\node[anchor=center,font=\footnotesize] at (0.7550,0.3221) {$u_5$};
\node[anchor=center,font=\footnotesize] at (0.2400,0.1207) {{\color{black!55}$u_6$}};
\node[anchor=center,font=\footnotesize] at (0.9253,0.1844) {$u_6$};
\end{scope}
\end{tikzpicture}

%% file: main.bbl
\begin{thebibliography}{99}\small
\setlength{\itemsep}{0pt}\setlength{\parskip}{0.5pt}
\bibitem{CHYY} C. Chen, B. He, Y. Ye and X. Yuan, The direct extension of ADMM for multi-block convex minimization problems is not necessarily convergent, \emph{Math. Program.} \textbf{155} (2016), 57--79.
\bibitem{CLLY} C. Chen, M. Li, X. Liu and Y. Ye, Extended ADMM and BCD for nonseparable convex minimization models with quadratic coupling terms: convergence analysis and insights, \emph{Math. Program.} \textbf{173} (2019), 37--77. \href{https://arxiv.org/abs/1508.00193}{arXiv:1508.00193}.
\bibitem{DeSa} C. De Sa, Random reshuffling is not always better, in \emph{Advances in Neural Information Processing Systems} \textbf{33}, 2020.
\bibitem{ES} B. Efron and C. Stein, The jackknife estimate of variance, \emph{Ann. Statist.} \textbf{9} (1981), 586--596.
\bibitem{Growth} E. Ercan, Sharp growth in the noncommutative arithmetic-geometric mean inequality of Recht and R\'e, \href{https://doi.org/10.5281/zenodo.25657713}{doi:10.5281/zenodo.25657713}.
\bibitem{FG} M. Fortin and R. Glowinski, On decomposition-coordination methods using an augmented Lagrangian, in \emph{Augmented Lagrangian Methods: Applications to the Numerical Solution of Boundary-Value Problems}, North-Holland, 1983, 97--146.
\bibitem{GOVW} M. G\"urb\"uzbalaban, A. Ozdaglar, N. D. Vanli and S. J. Wright, Randomness and permutations in coordinate descent methods, \emph{Math. Program.} \textbf{181} (2020), 349--376. \href{https://arxiv.org/abs/1803.08200}{arXiv:1803.08200}.
\bibitem{HL} M. Hong and Z.-Q. Luo, On the linear convergence of the alternating direction method of multipliers, \emph{Math. Program.} \textbf{162} (2017), 165--199. \href{https://arxiv.org/abs/1208.3922}{arXiv:1208.3922}.
\bibitem{KLY} D. Kim, J. Lee and C. Yun, Provable benefit of random permutations over uniform sampling in stochastic coordinate descent, in \emph{Proc. 42nd Internat. Conf. on Machine Learning}, PMLR \textbf{267}, 2025, 30480--30547. \href{https://arxiv.org/abs/2505.23152}{arXiv:2505.23152}.
\bibitem{LaiLim} Z. Lai and L.-H. Lim, Recht--R\'e noncommutative arithmetic-geometric mean conjecture is false, in \emph{Proc. 37th Internat. Conf. on Machine Learning}, PMLR \textbf{119}, 2020, 5608--5617. \href{https://arxiv.org/abs/2006.01510}{arXiv:2006.01510}.
\bibitem{LeeWright} C.-P. Lee and S. J. Wright, Random permutations fix a worst case for cyclic coordinate descent, \emph{IMA J. Numer. Anal.} \textbf{39} (2019), 1246--1275. \href{https://arxiv.org/abs/1607.08320}{arXiv:1607.08320}.
\bibitem{LevLew} D. Leventhal and A. S. Lewis, Randomized methods for linear constraints: convergence rates and conditioning, \emph{Math. Oper. Res.} \textbf{35} (2010), 641--654.
\bibitem{LiSun} X. Li and R. Sun, Tight complexity of randomly permuted coordinate descent, preprint, 2026. \href{https://arxiv.org/abs/2612.09654}{arXiv:2612.09654}.
\bibitem{LDW} B. Liu, Q. Dai and Z. Wen, The multiplier step size in classical two-block ADMM: convergence and counterexamples, preprint, 2026. \href{https://arxiv.org/abs/2611.09169}{arXiv:2611.09169}.
\bibitem{MZY} K. Mihi\'c, M. Zhu and Y. Ye, Managing randomization in the multi-block alternating direction method of multipliers for quadratic optimization, \emph{Math. Program. Comput.} \textbf{13} (2021), 339--413. \href{https://arxiv.org/abs/1903.01786}{arXiv:1903.01786}.
\bibitem{Nesterov} Yu. Nesterov, Efficiency of coordinate descent methods on huge-scale optimization problems, \emph{SIAM J. Optim.} \textbf{22} (2012), 341--362.
\bibitem{OZ} P. Oswald and W. Zhou, Random reordering in SOR-type methods, \emph{Numer. Math.} \textbf{135} (2017), 1207--1220. \href{https://arxiv.org/abs/1510.04727}{arXiv:1510.04727}.
\bibitem{RR} B. Recht and C. R\'e, Toward a noncommutative arithmetic-geometric mean inequality: conjectures, case-studies, and consequences, in \emph{Proc. 25th Annual Conf. on Learning Theory}, JMLR W\&CP \textbf{23}, 2012, 11.1--11.24.
\bibitem{SV} T. Strohmer and R. Vershynin, A randomized Kaczmarz algorithm with exponential convergence, \emph{J. Fourier Anal. Appl.} \textbf{15} (2009), 262--278.
\bibitem{SLY} R. Sun, Z.-Q. Luo and Y. Ye, On the efficiency of random permutation for ADMM and coordinate descent, \emph{Math. Oper. Res.} \textbf{45} (2020), 233--271. \href{https://arxiv.org/abs/1503.06387}{arXiv:1503.06387}.
\bibitem{SunYe} R. Sun and Y. Ye, Worst-case complexity of cyclic coordinate descent: $O(n^2)$ gap with randomized version, \emph{Math. Program.} \textbf{185} (2021), 487--520. \href{https://arxiv.org/abs/1604.07130}{arXiv:1604.07130}.
\bibitem{TY} M. Tao and X. Yuan, On Glowinski's open question on the alternating direction method of multipliers, \emph{J. Optim. Theory Appl.} \textbf{179} (2018), 163--196.
\bibitem{TR} The trureturing project, Refutations of the matrix AM--GM conjecture for projection matrices, issues 15647 and 17674, 2026, \href{https://github.com/the-omega-institute/trureturing}{github.com/the-omega-institute/trureturing}.
\bibitem{WrightLee} S. J. Wright and C.-P. Lee, Analyzing random permutations for cyclic coordinate descent, \emph{Math. Comp.} \textbf{89} (2020), 2217--2248. \href{https://arxiv.org/abs/1706.00908}{arXiv:1706.00908}.
\end{thebibliography}
